\documentclass[a4paper,reqno,10pt]{amsart}
\usepackage{a4wide,amssymb,amsmath,enumitem,tikz-cd}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfusetitle]{hyperref}

\setlist[enumerate,1]{label={\upshape(\arabic*)}}
\setlist[enumerate,2]{label={\upshape(\alph*)}}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}[introthm]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{setting}[theorem]{Setting}

\newtheorem*{organization}{Organization}
\newtheorem*{conventions}{Conventions and notation}

\newcommand{\C}{\mathcal{C}}
\newcommand{\Dcat}{\mathcal{D}}
\newcommand{\Ecal}{\mathcal{E}}
\newcommand{\Hcal}{\mathcal{H}}
\newcommand{\Kcal}{\mathcal{K}}
\newcommand{\Rcal}{\mathcal{R}}
\newcommand{\Tcal}{\mathcal{T}}
\newcommand{\Ucal}{\mathcal{U}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\injdim}{\operatorname{id}}
\newcommand{\findim}{\operatorname{findim}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\RHom}{\mathbf{R}\!\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Cone}{\operatorname{cone}}
\newcommand{\Fib}{\operatorname{fib}}
\newcommand{\hocolim}{\operatorname{hocolim}}
\newcommand{\holim}{\operatorname{holim}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Mod}{\mathsf{Mod}}
\newcommand{\modu}{\mathsf{mod}}
\newcommand{\proj}{\mathsf{proj}}
\newcommand{\D}{\mathsf{D}}
\newcommand{\per}{\mathsf{per}}
\newcommand{\add}{\mathsf{add}}
\newcommand{\thick}{\mathsf{thick}}

\newcommand{\pr}{\operatorname{pr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\otimesL}{\otimes^{\mathbf{L}}}
\newcommand{\one}{\mathbf{1}}

\title[A counterexample to the Gorenstein symmetry conjecture]
{A counterexample to the Gorenstein symmetry conjecture}
\author[H.\ Enomoto]{Haruhisa Enomoto}
\address{Parakeet Inc., Japan}
\date{\today}

\begin{document}

\begin{abstract}
In this paper, we disprove the Gorenstein symmetry conjecture for Artin
algebras. More precisely, over any field we construct a finite-dimensional
algebra whose left regular module has finite injective dimension and whose
right regular module has infinite injective dimension.
Moreover, the little finitistic dimension of this algebra is finite on the
left and infinite on the right. To prove this, we construct a triangulated
category with a left Serre functor and no right Serre functor. By using
successive universal extensions, we obtain such a category with a tilting
object.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents
\setcounter{tocdepth}{2}

\noindent\textbf{A note from the author}
(see \hyperref[sec:history]{Section~\ref*{sec:history} on the role of AI}).
\begin{quotation}
I make no claim to priority for the counterexample to the Gorenstein
symmetry conjecture or for any of the mathematical ideas in this paper.
I suspect that there is much more mathematics behind the arguments
found by AI than is apparent from the present proof. I would be very
happy to see other mathematicians write their own papers on the
Gorenstein symmetry conjecture, even if their main result is the same
as that of this paper. I hope to do so myself one day.

For now, I would like to understand the proof and the general theory
that may lie behind it. As my understanding improves, I may revise
this paper from time to time. We are also trying to formalize the proof of
Theorem~\ref{thm:intro-main} in Lean~4.
\end{quotation}

\section{Introduction}

Let $R$ be an Artin algebra, and denote by ${}_R R$ and $R_R$ its left and
right regular modules, respectively. An Artin algebra $R$ is called
\emph{Gorenstein} (or \emph{Iwanaga--Gorenstein}) if both injective dimensions
$\injdim({}_R R)$ and $\injdim(R_R)$ are finite. In a lemma suggested by Auslander,
Zaks \cite[Appendix, Lemma~A]{Zaks69} proved that these dimensions are equal if both are finite. Moreover,
if the Jacobson radical of $R$ is square zero, then the finiteness of one
implies that of the other \cite[Theorem~11]{Zaks69}. For left and right artinian rings,
Hoshino \cite[Corollary to Theorem~A]{Hos94} proved that $\injdim({}_R R) \le 1$
if and only if $\injdim(R_R) \le 1$. For finite-dimensional algebras over an
algebraically closed field, this also follows from Bongartz's tilting theorem
\cite[\S2.1]{Bon81}. In their study of contravariantly finite subcategories and
Gorenstein Artin algebras, Auslander and Reiten \cite[p.~150]{AR91} raised the
question of whether finiteness of $\injdim({}_R R)$ always implies finiteness
of $\injdim(R_R)$. This question appears as Conjecture~(13) in the list of
homological conjectures of Auslander, Reiten, and Smal\o{}
\cite[p.~410]{ARS95}. The \emph{Gorenstein
symmetry conjecture} states that
\[
  \injdim({}_R R) < \infty
  \quad\Longleftrightarrow\quad
  \injdim(R_R) < \infty.
\]
Recently, Tang \cite[Theorem~1.1]{Tan26} reduced the Gorenstein
symmetry conjecture for Artin algebras to finite-dimensional algebras over
finite prime fields. Outside the Artin setting, Shaul \cite{Sha26} constructed
a two-sided noetherian ring with $\injdim({}_R R) = 1$ and
$\injdim(R_R) = \infty$.

In this paper, we disprove the Gorenstein symmetry conjecture for Artin algebras.
Our main result is the following.

\begin{introthm}[= Theorem~\ref{thm:main}]\label{thm:intro-main}
Let $k$ be an arbitrary field. Then there exists a finite-dimensional
$k$-algebra $R$ such that
\[
  \injdim({}_R R) < \infty
  \qquad\text{and}\qquad
  \injdim(R_R) = \infty.
\]
\end{introthm}

In particular, for any nonzero commutative Artinian ring $C$, there
exists an Artin $C$-algebra $R$ such that $\injdim({}_R R)<\infty$ and
$\injdim(R_R)=\infty$. In fact, take a maximal ideal $\mathfrak m$ of $C$
and put $k:=C/\mathfrak m$. Then the $k$-algebra $R$ in
Theorem~\ref{thm:intro-main} is finitely generated as a $C$-module.

Let us recall the relation between the Gorenstein symmetry conjecture
and the finitistic dimension conjecture. For an Artin algebra $R$, we denote
by $\findim(R_R)$ the little right finitistic dimension of $R$, that is,
the supremum of the finite projective dimensions of finitely generated
right $R$-modules. Similarly, we define $\findim({}_R R)$.
By Auslander and Reiten \cite[Proposition~6.10]{AR91}, if
$\injdim({}_R R)<\infty$, then
\[
  \injdim(R_R)<\infty \quad\Longleftrightarrow\quad \findim(R_R)<\infty.
\]
Thus the finitistic dimension conjecture implies the Gorenstein symmetry
conjecture. Since $\findim({}_R R)\le\injdim({}_R R)$ \cite[Appendix, p.~84]{Zaks69},
we obtain the following corollary.

\begin{introcor}[= Corollary~\ref{cor:findim}]\label{cor:intro-findim}
Let $k$ be an arbitrary field, and let $R$ be the finite-dimensional
$k$-algebra of Theorem~\ref{thm:intro-main}. Then
\[
  \findim({}_R R) \le \injdim({}_R R) < \infty
  \qquad\text{and}\qquad
  \findim(R_R) = \infty.
\]
\end{introcor}

Examples of finite-dimensional algebras with infinite little finitistic
dimension were constructed by OpenAI \cite{OAI26} over the complex numbers and
by Tang \cite{Tan26f} over arbitrary fields. By using Krause's version
\cite[Theorem~4]{Kra23} of Cummings' construction \cite{Cum24} and
Tang's example, we obtain a finite-dimensional algebra with zero left and infinite right
little finitistic dimension over any field.

\noindent\textbf{Idea of the proof.}
Let $R$ be a finite-dimensional $k$-algebra and $\per(R)$ the perfect
derived category of left $R$-modules. Then we have
\[
\begin{aligned}
  \injdim({}_R R)<\infty &\iff \per(R)\text{ has a left Serre functor},\\
  \injdim(R_R)<\infty &\iff \per(R)\text{ has a right Serre functor}.
\end{aligned}
\]
This is the formulation in terms of Serre functors of the
criterion of Happel \cite[\S\S1.1, 1.5, 3.4]{Hap91} for Auslander--Reiten
triangles (compare Reiten and Van den Bergh
\cite[\S I.1 and Proposition~I.2.3]{RVdB02} and the reformulation of Gorenstein
symmetry by Zheng and Huang \cite{ZH16}).

Let $\C$ be an idempotent-complete $k$-linear triangulated category
with a dg enhancement and a Serre functor $S$, and let
$\Ucal$ be a thick subcategory of $\C$. Suppose that
\[
  S^{-1}(\Ucal) \subsetneq \Ucal.
\]
Then the restriction of $S^{-1}$ to $\Ucal$ is a left Serre functor.
On the other hand, if $\Ucal$ has a right Serre functor, then it is a
quasi-inverse of this restriction, which is a contradiction.
Thus it suffices to construct such a pair $(\C,\Ucal)$ with $\C$
$\Hom$-finite and $\Ucal$ admitting a tilting object $T$.
In this case, we have $\Ucal\simeq\per(R)$ for $R:=\End_\C(T)^\op$
by Keller's dg Morita theorem \cite[Theorem~3.8(b)]{Kel06}.

First, we construct a pair $(\C,\Ucal)$ satisfying $S^{-1}(\Ucal)\subsetneq\Ucal$.
Here $\Ucal$ has a silting object $u$. Thus $\Hom_\C(u,u[i])=0$ for $i>0$.
However, $\Hom_\C(u,u[i])$ is not necessarily zero for $i<0$.
Suppose that $d\ge 1$ and $\Hom_\C(u,u[i])=0$ for $i<-d$.
By using a universal extension as in Tang \cite[Section~6]{Tan26},
we construct a new pair with the same strict inclusion and a silting
object $u'$ such that $\Hom(u',u'[i])=0$ for $i<1-d$.
Since $\bigoplus_i\Hom_\C(u,u[i])$ is finite-dimensional in our
construction, we obtain a tilting object by repeating this procedure.

To obtain the strict inclusion for the first pair $(\C,\Ucal)$,
we use a fully faithful endofunctor of a derived category whose
essential image contains no simple module.
First, we construct a directed algebra $A$ on seventeen vertices
and a fully faithful exact endofunctor $F$ of $\Mod(A)$ such that
every nonzero module in the essential image of $F$ is supported
at every vertex.
However, to obtain a fully faithful endofunctor of $\D(A)$ by applying
$F$ to complexes, we would also have to show that the maps
\[
  \Ext^i_A(X,Y)\longrightarrow\Ext^i_A(FX,FY)
\]
are isomorphisms for all $A$-modules $X,Y$ and all $i>0$.
By adjoining generators of negative degree to a presentation of $A$,
we can change the higher extensions between $A$-modules.
More precisely, we construct a connective differential graded algebra
$L$ with $H^0(L)=A$ and a fully faithful endofunctor $f$ of $\D(L)$
such that $H^i(fX)\cong F(H^i(X))$ for every $X\in\D(L)$ and $i\in\mathbb Z$.
In particular, no simple $A$-module belongs to the essential image of $f$.

\begin{organization}
This paper is organized as follows.
In Section~\ref{sec:criterion}, we give a criterion for Gorenstein
asymmetry in terms of an adjunction on the perfect derived category
of a smooth proper dg algebra $B$.
In Section~\ref{sec:window}, we construct such an adjunction from
$(L,f)$ under the hypotheses of Setting~\ref{set:window}.
Thus it suffices to prove Theorem~\ref{thm:existence} on the existence of
$(L,f)$.

In Sections~\ref{sec:diagonal} and~\ref{sec:extra-degrees}, we give
sufficient conditions on $(A,F)$ for the existence of such a lift.
In Section~\ref{sec:ordinary-algebra}, we construct $(A,F)$.
In Section~\ref{sec:verification}, we check these conditions and prove
Theorem~\ref{thm:intro-main} and Corollary~\ref{cor:intro-findim}.
The implications used in the proof are as follows.
\[
\begin{array}{c}
 \text{A directed algebra $A$ on seventeen vertices and an exact functor $F$
 (Sections~\ref{sec:ordinary-algebra} and~\ref{sec:verification})}\\
 \Downarrow\rlap{\quad\text{Theorems~\ref{thm:diagonal-splitting} and~\ref{thm:extra-degrees}}}\\
 \text{A smooth connective dg algebra $L$ and a fully faithful functor $f$
 (Theorem~\ref{thm:existence})}\\
 \Downarrow\rlap{\quad\text{Theorem~\ref{thm:window}}}\\
 \text{An adjunction on $\per(B)$ as in Setting~\ref{set:criterion}}\\
 \Downarrow\rlap{\quad\text{Proposition~\ref{prop:single-gluing}}}\\
 \text{A thick subcategory $\Ucal$ with $S^{-1}(\Ucal)\subsetneq\Ucal$
 and a silting object}\\
 \Downarrow\rlap{\quad\text{Proposition~\ref{prop:amplitude-step} and Lemma~\ref{lem:serre-asymmetry}}}\\
 \text{The finite-dimensional algebra $R$ of Theorem~\ref{thm:intro-main}}
\end{array}
\]
In Section~\ref{sec:history}, we explain how the counterexample was
found and how AI was used in this work.
\end{organization}

\begin{conventions}
Throughout this paper, we let $k$ be an arbitrary field, and we denote by
$D := \Hom_k(-,k)$ the $k$-linear dual. All rings and algebras are associative
and unital, and all tensor products without a subscript are taken over $k$.
Unless otherwise stated, modules are left modules, and products of paths and
morphisms are written in composition order: if $\alpha \colon a \to b$ and
$\beta \colon b \to c$, then their composite is written $\beta\alpha$. For an
algebra $A$, we denote by $A^\op$ its opposite algebra, by $A^e := A \otimes
A^\op$ its enveloping algebra, by $\Mod(A)$ the category of all left
$A$-modules, and by $\modu(A)$ the category of finite-dimensional left
$A$-modules.

We use cohomological grading for complexes and differential graded (dg)
algebras, so differentials have degree $+1$ and shifts satisfy
$(X[n])^i = X^{i+n}$ and $H^i(X[n]) = H^{i+n}(X)$. We refer to
\cite{Kel94,Kel06} for the derived theory of dg algebras and dg categories. For
a dg $k$-algebra $T$, we denote by $\D(T)$ the unbounded derived category of
left dg $T$-modules and by $\per(T) := \thick(T)$ the smallest full
triangulated subcategory of $\D(T)$ containing ${}_T T$ and closed under
direct summands. A dg $k$-algebra $T$ is called \emph{connective} if
$H^i(T) = 0$ for all $i > 0$, \emph{proper} if $\sum_{i \in \mathbb{Z}}
\dim_k H^i(T) < \infty$, and \emph{smooth} if $T$ belongs to $\per(T^e)$. We
identify a finite dg $k$-category (a dg $k$-category with finitely many
objects) with its total dg algebra of morphisms.

For objects $X,Y$ in an enhanced triangulated $k$-category, we denote by
$\RHom(X,Y)$ the derived morphism complex in $\D(k)$ and by
$\Hom(X,Y) := H^0(\RHom(X,Y))$ the morphism space in the homotopy category.
Orthogonality always includes all shifts: for a class $\mathcal{S}$ of objects,
we put
\[
  \mathcal{S}^\perp := \{ Y \mid \RHom(X,Y) \simeq 0 \text{ for all } X \in \mathcal{S} \},
  \qquad
  {}^\perp\mathcal{S} := \{ X \mid \RHom(X,Y) \simeq 0 \text{ for all } Y \in \mathcal{S} \}.
\]
For a morphism $f \colon X \to Y$, we denote by $\Cone(f)$ its mapping cone and
by $\Fib(f) := \Cone(f)[-1]$ its fibre, fitting into distinguished triangles
$X \xrightarrow{f} Y \to \Cone(f) \to X[1]$ and $\Fib(f) \to X \xrightarrow{f}
Y \to \Fib(f)[1]$. An object $M$ of a triangulated category is called
\emph{presilting} if $\Hom(M,M[i]) = 0$ for all $i > 0$. Following Aihara and
Iyama \cite[Definition~2.1]{AI12}, $M$ is called \emph{silting} if it is
presilting and $\thick(M)$ is the whole category, and \emph{tilting} if it is
silting and $\Hom(M,M[i]) = 0$ for all $i < 0$. Following Reiten and Van den
Bergh \cite[\S I.1]{RVdB02}, a \emph{right Serre functor} on a $\Hom$-finite
$k$-linear triangulated category $\Tcal$ is an endofunctor
$S \colon \Tcal \to \Tcal$ equipped with natural isomorphisms
$\Hom_\Tcal(X,Y) \cong D\Hom_\Tcal(Y,SX)$ for all $X,Y \in \Tcal$, and a
\emph{left Serre functor} is an endofunctor $\Lambda \colon \Tcal \to \Tcal$
with natural isomorphisms $\Hom_\Tcal(\Lambda X,Y) \cong D\Hom_\Tcal(Y,X)$. If
$S$ is an equivalence, it is a \emph{Serre functor} in the sense of Bondal and
Kapranov \cite[\S3]{BK89}, and its quasi-inverse $\Lambda = S^{-1}$ is a left
Serre functor.
For a dg $k$-algebra $B$ and a dg $k$-algebra $C$, we denote by
$M \boxtimes N := M \otimes_k N$ the exterior tensor product of a dg $B$-module
$M$ and a dg $C$-module $N$.
\end{conventions}

\section{A criterion for Gorenstein asymmetry}\label{sec:criterion}

In this section, we reduce Theorem~\ref{thm:intro-main} to the existence
of an adjunction $G\dashv F$ on $\per(B)$ for a smooth proper dg algebra
$B$. We require that $F$ restricts to a fully faithful endofunctor of
a certain thick subcategory of $\per(B)$ and that its essential image
is strictly smaller than this subcategory.

\subsection{Serre functors and Gorenstein symmetry}

Let $\Lambda$ be the inverse Serre functor of a $\Hom$-finite
triangulated category $\C$, and let $\Ucal$ be a thick subcategory
of $\C$ with $\Lambda(\Ucal)\subseteq\Ucal$.
By Serre duality, we have
\[
  {}^\perp\Ucal=\Lambda(\Ucal)^\perp.
\]
Thus $\Lambda(\Ucal)\subsetneq\Ucal$ if there exists an object
$Z\in{}^\perp\Ucal$ such that $Z\notin\Ucal^\perp$.
We use this condition on $Z$ in both constructions in this section.

\begin{lemma}\label{lem:serre-asymmetry}
Let $\Gamma$ be a smooth proper dg $k$-algebra, and let $\Lambda$ be
the inverse Serre functor of $\C:=\per(\Gamma)$.
Let $T,Z\in\C$ and put $\Ucal:=\thick(T)$.
Suppose that $T$ is a tilting object of $\Ucal$ and
\[
  \Lambda(\Ucal)\subseteq\Ucal,\qquad
  Z\in{}^\perp\Ucal,\qquad Z\notin\Ucal^\perp.
\]
Then $R:=\End_\C(T)^\op$ is a finite-dimensional $k$-algebra with
$\injdim({}_R R)<\infty$ and $\injdim(R_R)=\infty$.
\end{lemma}

\begin{proof}
Put $R := \End_{\C}(T)^\op$. Since $\C$ is proper, $R$
is an ordinary finite-dimensional $k$-algebra. Let
$E := \RHom_{\Gamma}(T, T)$ be the dg endomorphism algebra of a
K-projective representative of $T$. Because $H^i(E) = 0$ for all $i \neq 0$,
the good truncation $\tau_{\le 0} E \hookrightarrow E$ and the projection
$\tau_{\le 0} E \twoheadrightarrow H^0(E) = R^\op$ are quasi-isomorphisms of dg
algebras. By Keller's dg Morita theorem \cite[Theorem~3.8(b)]{Kel06}, the functor
$\RHom_{\Gamma}(T, -)$ identifies $\Ucal = \thick(T)$
with the category of perfect right dg $E$-modules, that is, with
$\per(E^\op) \simeq \per(R)$, sending $T$ to ${}_R R$.

The restriction of $\Lambda$ to $\Ucal$ gives a left
Serre functor on $\Ucal \simeq \per(R)$. For the passage below from
Serre representability to perfection of the dual, compare
\cite[proof of Lemma~6.2]{Tan26}. Let $Q \in \per(R)$ be the
object corresponding to $\Lambda(T)$, and put
$Q^\vee := \RHom_R(Q, R) \in \per(R^\op)$. For every $Y \in \per(R)$, writing
$Y^\vee := \RHom_R(Y, R) \in \per(R^\op)$, projective duality and the left
Serre property yield natural isomorphisms
\begin{align*}
  \Hom_{\D(R^\op)}(Y^\vee, Q^\vee)
  &\cong \Hom_{\D(R)}(Q, Y)
   \cong D\Hom_{\D(R)}(Y, R)\\
  &= D(H^0(Y^\vee))
   \cong \Hom_{\D(R^\op)}(Y^\vee, D({}_R R)),
\end{align*}
where the last isomorphism is the tensor-$\Hom$ adjunction
$\RHom_{R^\op}(Y^\vee, D({}_R R)) \simeq D(Y^\vee \otimesL_R {}_R R) = D(Y^\vee)$.
By the Yoneda lemma on $\per(R^\op)$, the morphism $Q^\vee \to D({}_R R)$
corresponding to $\id_{Q^\vee}$ induces an isomorphism on
$\Hom_{\D(R^\op)}(R_R[-n], -)$ for every $n \in \mathbb{Z}$, hence is a
quasi-isomorphism. Thus $D({}_R R) \in \per(R^\op)$, which means that the right
$R$-module $D({}_R R)_R$ has finite projective dimension. Dualizing a finite
projective resolution of $D({}_R R)_R$ over $k$ yields a finite injective
coresolution of ${}_R R$, hence $\injdim({}_R R) = \pd(D({}_R R)_R) < \infty$.

Finally, suppose that $\injdim(R_R) < \infty$. Taking a minimal injective
coresolution of $R_R$ (whose terms are finite-dimensional right $R$-modules)
and dualizing over $k$ gives a finite projective resolution of the left
$R$-module $D(R_R)$, hence $D(R_R) \in \per(R)$. Then $S_R := D(R_R) \otimesL_R -$
defines an endofunctor of $\per(R)$. For $X = {}_R R$ and any $Y \in \per(R)$,
we have
$\RHom_R(Y, D(R_R)) \simeq D(R_R \otimesL_R Y) = D(Y) \simeq D\RHom_R({}_R R, Y)$,
and by thick closure in $X$ this gives natural isomorphisms
$\Hom_{\D(R)}(Y, S_R X) \cong D\Hom_{\D(R)}(X, Y)$ for all $X,Y \in \per(R)$.
Thus $\Ucal$ admits a right Serre functor $S_{\Ucal}$. For all
$X,Y \in \Ucal$, we have natural isomorphisms
\[
  \Hom_{\Ucal}(Y, S_{\Ucal}\Lambda X)
  \cong D\Hom_{\Ucal}(\Lambda X, Y)
  \cong D^2\Hom_{\Ucal}(Y, X)
  \cong \Hom_{\Ucal}(Y, X),
\]
and similarly
$\Hom_{\Ucal}(\Lambda S_{\Ucal} X, Y) \cong
\Hom_{\Ucal}(X, Y)$. By the Yoneda lemma,
$\Lambda|_{\Ucal}$ is an equivalence, so
$\Lambda(\Ucal) = \Ucal$. For every
$X \in \Ucal$, writing $X \simeq \Lambda X'$ with
$X' \in \Ucal$, we obtain
\[
  \RHom_{\C}(X, Z)
  \simeq \RHom_{\C}(\Lambda X', Z)
  \simeq D\RHom_{\C}(Z, X')
  \simeq 0
\]
since $Z \in {}^\perp\Ucal$. Thus
$Z \in \Ucal^\perp$, which is a contradiction.
Therefore $\injdim(R_R) = \infty$.
\end{proof}

\subsection{The criterion}

To construct $\C$ and $\Ucal$ in Lemma~\ref{lem:serre-asymmetry},
we glue two copies of the perfect derived category of a smooth proper
dg algebra. We recall the results on smooth proper dg algebras
which we use for this purpose.

For the characterization of perfect modules and Serre duality, see
Shklyarov \cite[\S\S3--4]{Shk07}, and for smoothness of triangular dg
categories, see Lunts and Schn\"urer \cite{LS14}. For a dg $k$-algebra $B$, an \emph{enhanced functor}
$\D(B) \to \D(B)$ with perfect graph means a derived tensor functor
$M \otimesL_B -$ for some $M \in \per(B^e)$.

\begin{lemma}[{\cite[\S\S3--4]{Shk07}, \cite{LS14}}]\label{lem:smooth-proper-basics}
Let $B$ and $B'$ be smooth proper dg $k$-algebras. Then the following hold.
\begin{enumerate}
\item A dg left $B$-module $M \in \D(B)$ belongs to $\per(B)$ if and only if
$\sum_{i \in \mathbb{Z}} \dim_k H^i(M) < \infty$.
\item The bimodule $DB := \Hom_k(B,k)$ belongs to $\per(B^e)$, and the functor
$S := DB \otimesL_B -$ is a Serre functor on $\per(B)$ with quasi-inverse
$S^{-1} \simeq \RHom_B(DB,B) \otimesL_B -$. Both $S$ and $S^{-1}$ have perfect
graphs.
\item Let $M \in \per(B' \otimes B^\op)$ be a perfect $B'$-$B$-bimodule, and
let
\[
  \Gamma := \begin{pmatrix} B & 0 \\ M & B' \end{pmatrix}
\]
be the lower triangular dg $k$-algebra. Then $\Gamma$ is smooth and proper.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $B$ is proper, the class of dg $B$-modules with finite-dimensional
total cohomology is thick and contains $B$, thus it contains $\per(B)$.
Conversely, suppose that $M \in \D(B)$ has finite-dimensional total cohomology.
Since $B$ is smooth, $B$ belongs to $\per(B^e) = \thick(B \otimes B^\op)$.
Applying $- \otimesL_B M$ to the thick generation of $B$ from $B \otimes B^\op$
shows that $M \simeq B \otimesL_B M$ belongs to
$\thick((B \otimes B^\op) \otimesL_B M) = \thick(B \otimes M)$. Since $M$ has
finite-dimensional total cohomology over the field $k$, $M$ is quasi-isomorphic
to its cohomology as a complex of $k$-vector spaces, hence $B \otimes M$ is a
finite direct sum of shifts of $B$. Therefore $M \in \thick(B) = \per(B)$.

(2) Since $B$ is proper, $DB$ has finite-dimensional total cohomology as a
$B^e$-module. Because $B$ is smooth, $B^e$ is also smooth, hence
$DB \in \per(B^e)$ by (1). For every $X \in \per(B)$ and $Y \in \D(B)$, we have
natural quasi-isomorphisms
\[
  \RHom_B(Y, DB \otimesL_B X)
  \simeq D\RHom_B(X,Y)
\]
and
\[
  DB \otimesL_B X \simeq D\RHom_B(X,B).
\]
Indeed, both quasi-isomorphisms hold at $X = B$ by the tensor-$\Hom$ adjunction
$\RHom_B(Y, DB) \simeq D(B \otimesL_B Y) = D(Y) \simeq D\RHom_B(B,Y)$ and the
identification $DB \simeq D\RHom_B(B,B)$, and both sides are exact in $X$, thus
they hold on $\thick(B) = \per(B)$. In particular, $S = DB \otimesL_B -$ is a
right Serre functor on $\per(B)$ and coincides with the composite of projective
duality $\RHom_B(-,B) \colon \per(B)^\op \xrightarrow{\sim} \per(B^\op)$ and
field duality $D \colon \per(B^\op)^\op \xrightarrow{\sim} \per(B)$. The latter
is an equivalence by (1) because $D^2 \simeq \id$ on complexes with
finite-dimensional total cohomology. Therefore $S$ is an equivalence on
$\per(B)$. Since $DB \in \per(B)$, the right adjoint of $S$ is
$\RHom_B(DB,-) \simeq \RHom_B(DB,B) \otimesL_B -$, which is thus the
quasi-inverse $S^{-1}$. Finally, $\RHom_B(DB,B)$ has finite-dimensional total
cohomology, hence $\RHom_B(DB,B) \in \per(B^e)$ by (1).

(3) Since $B$ and $B'$ are proper and $M \in \per(B' \otimes B^\op)$ has
finite-dimensional total cohomology by (1), $\Gamma$ is proper. Replacing $M$
by a K-projective resolution $\widetilde{M} \xrightarrow{\sim} M$ over
$B' \otimes B^\op$ yields a quasi-isomorphic triangular dg algebra
$\widetilde{\Gamma} \xrightarrow{\sim} \Gamma$, so we may assume that $M$ is
K-projective over $B' \otimes B^\op$. Put $E := B \times B'$ with diagonal
idempotents $e_1, e_2$. Since $k$ is a field, every K-projective
$E^e$-module is K-projective on each side over $E$, hence $\Gamma = E \oplus M$
is K-projective on each side over $E$. Because $M = e_2 M e_1$ and
$e_1 e_2 = 0$, we have $M \otimes_E M = 0$. Therefore, as $E$-$E$-bimodules,
$\Gamma \otimes_E \Gamma = E \oplus (M \otimes_E E) \oplus (E \otimes_E M)$
and $\Gamma \otimes_E M \otimes_E \Gamma = M$, and the sequence of
$\Gamma$-$\Gamma$-bimodules
\[
  0 \longrightarrow \Gamma \otimes_E M \otimes_E \Gamma
  \xrightarrow{\ \psi\ } \Gamma \otimes_E \Gamma
  \xrightarrow{\ \mu\ } \Gamma \longrightarrow 0
\]
is short exact, where $\psi(\gamma_1 \otimes m \otimes \gamma_2) =
\gamma_1 m \otimes \gamma_2 - \gamma_1 \otimes m \gamma_2$ and $\mu$ is
multiplication. Since $\Gamma$ and $M$ are K-projective over $E$, these tensor
products agree with the derived tensor products over $E$. Moreover, $E$ and $M$
belong to $\per(E^e)$ because $B$ and $B'$ are smooth and
$M \in \per(B' \otimes B^\op)$. Applying
$\Gamma \otimesL_E (-) \otimesL_E \Gamma$ sends $\per(E^e)$ into
$\per(\Gamma^e)$. Thus both $\Gamma \otimesL_E \Gamma$ and
$\Gamma \otimesL_E M \otimesL_E \Gamma$ belong to $\per(\Gamma^e)$, hence
$\Gamma \in \per(\Gamma^e)$.
\end{proof}

Now we state the standing assumptions for the criterion of this section.

\begin{setting}\label{set:criterion}
Let $B$ be a smooth proper dg $k$-algebra, and put $\Dcat := \per(B)$. Let
$S \colon \Dcat \xrightarrow{\sim} \Dcat$ be the Serre functor of
Lemma~\ref{lem:smooth-proper-basics}(2), let $A_0 \in \Dcat$ be a silting
generator, and let $P \in \Dcat$ be a presilting object. Put
$\Kcal := \thick(P)$ and $\Rcal := \Kcal^\perp$ in $\Dcat$. Assume that
there exists an enhanced adjunction $G \dashv F$ on $\Dcat$ with perfect
bimodule graphs such that the following conditions hold:
\begin{enumerate}
\item $\Kcal = {}^\perp\Rcal$;
\item the essential image $F(\Rcal)$ is strictly contained in $\Rcal$;
\item the counit $GFY \to Y$ is an isomorphism for every $Y \in \Rcal$.
\end{enumerate}
\end{setting}

By condition~(3), the restriction of $F$ to $\Rcal$ is fully faithful.
Thus by condition~(2), it is not an equivalence.
We obtain the following criterion.

\begin{theorem}\label{thm:criterion}
Under the hypotheses of Setting~\ref{set:criterion}, there exists a
finite-dimensional $k$-algebra $R$ such that
\[
  \injdim({}_R R) < \infty
  \qquad\text{and}\qquad
  \injdim(R_R) = \infty.
\]
\end{theorem}

First, we construct $\Ucal$ with a silting object by using the adjunction
$G\dashv F$. Next, we construct a new category with a tilting object
by using successive universal extensions.

\subsection{Triangular gluing and silting objects}

To construct the gluing, we use a left adjoint of $G$.

Note that in Setting~\ref{set:criterion}, replacing $(G,F)$ by $(G[t],F[-t])$
for any integer $t$ preserves all three conditions because $\Rcal$ is closed
under shifts. Moreover, by Lemma~\ref{lem:smooth-proper-basics}(2), the functor
$G$ admits an enhanced left adjoint $H := S^{-1} F S$ with perfect bimodule
graph, since for all $X,Y \in \Dcat$ we have natural quasi-isomorphisms
\[
  \RHom_\Dcat(S^{-1}FSX, Y)
  \simeq D\RHom_\Dcat(Y, FSX)
  \simeq D\RHom_\Dcat(GY, SX)
  \simeq \RHom_\Dcat(X, GY).
\]
We obtain the following properties of the unit of $H\dashv G$ and
the subcategory $\Kcal$.

\begin{lemma}\label{lem:criterion-adjunction}
In Setting~\ref{set:criterion}, let $H = S^{-1}FS$ be the left adjoint of $G$.
Then $G(\Kcal) \subseteq \Kcal$, and for every $X \in \Dcat$, the cone of the
unit $\eta_X \colon X \to GHX$ belongs to $\Kcal$.
\end{lemma}

\begin{proof}
Let $K \in \Kcal$ and $Y \in \Rcal$. By adjunction and condition~(2) of
Setting~\ref{set:criterion}, we have
$\RHom_\Dcat(GK,Y) \simeq \RHom_\Dcat(K,FY) \simeq 0$, since $FY \in \Rcal =
\Kcal^\perp$. Thus $GK \in {}^\perp\Rcal = \Kcal$ by condition~(1).

Next, let $X \in \Dcat$ and $Y \in \Rcal$. Applying $\RHom_\Dcat(-,Y)$ to the
unit $\eta_X \colon X \to GHX$ yields a morphism
\[
  \eta_X^* \colon \RHom_\Dcat(GHX,Y) \longrightarrow \RHom_\Dcat(X,Y).
\]
Under the adjunction quasi-isomorphisms
\[
  \RHom_\Dcat(GHX,Y) \simeq \RHom_\Dcat(HX,FY) \simeq \RHom_\Dcat(X,GFY),
\]
a morphism $f \colon X \to GFY$ corresponds to
$\tilde{f} \colon HX \to FY$ satisfying $f = G(\tilde{f})\circ \eta_X$, and
then to $\hat{f} = \varepsilon_Y \circ G(\tilde{f}) \colon GHX \to Y$, where
$\varepsilon_Y \colon GFY \to Y$ is the counit of $G \dashv F$. Precomposing
with $\eta_X$ gives $\hat{f} \circ \eta_X = \varepsilon_Y \circ f$. Thus
$\eta_X^*$ corresponds to postcomposition with $\varepsilon_Y$. Since
$\varepsilon_Y$ is an isomorphism by condition~(3), $\eta_X^*$ is a
quasi-isomorphism. Thus $\RHom_\Dcat(\Cone(\eta_X),Y) \simeq 0$ for every
$Y \in \Rcal$, which implies that $\Cone(\eta_X) \in {}^\perp\Rcal = \Kcal$.
\end{proof}

Now we glue two copies of $\Dcat$ and construct a thick subcategory
$\Ucal$ satisfying the conditions on $\Lambda$ and $Z$ in
Lemma~\ref{lem:serre-asymmetry}.

\begin{proposition}\label{prop:single-gluing}
In Setting~\ref{set:criterion}, there exist a smooth proper dg $k$-algebra
$\Gamma$ with inverse Serre functor $\Lambda$ on $\C := \per(\Gamma)$, a
presilting object $u_0 \in \C$, and an object $Z \in \C$ such that the thick
subcategory $\Ucal := \thick(u_0) \subseteq \C$ satisfies
\[
  \Lambda(\Ucal) \subseteq \Ucal,
  \qquad
  Z \in {}^\perp\Ucal,
  \qquad
  Z \notin \Ucal^\perp.
\]
\end{proposition}

\begin{proof}
Let $M_G \in \per(B^e)$ and $M_{S^{-1}} \in \per(B^e)$ be the perfect
$B$-$B$-bimodules representing $G$ and $S^{-1}$, respectively, and put
$M := M_{S^{-1}} \oplus M_G$. After replacing $(G,F)$ by $(G[t],F[-t])$ for a
sufficiently negative integer $t$ to be fixed below, we form the lower
triangular dg $k$-algebra
\[
  \Gamma := \begin{pmatrix} B & 0 \\ M & B \end{pmatrix}.
\]
By Lemma~\ref{lem:smooth-proper-basics}(3), $\Gamma$ is smooth and proper, so
$\C := \per(\Gamma)$ admits a Serre functor and an inverse Serre functor
$\Lambda$ satisfying $\RHom_\C(\Lambda W, Z) \simeq D\RHom_\C(Z, W)$.

Replacing $M$ by a K-projective $B^e$-module resolution if necessary, a left dg
$\Gamma$-module is a triple $Z = (U, V, h)$ consisting of left dg $B$-modules
$U,V$ and a dg $B$-module morphism
$h = (u,b) \colon S^{-1}U \oplus GU \to V$, where we write $MU := M \otimes_B U
\simeq S^{-1}U \oplus GU$. By Lemma~\ref{lem:smooth-proper-basics}(1), an
object $Z = (U,V,h)$ lies in $\C = \per(\Gamma)$ if and only if
$U,V \in \Dcat = \per(B)$. We introduce four exact functors $\Dcat \to \C$:
\begin{gather*}
  s(X) := (X,0,0), \qquad t(X) := (0,X,0),\\
  i(X) := (X, S^{-1}X \oplus GX, \id), \qquad L_X := (X, S^{-1}X, (1,0)).
\end{gather*}
Let $e_1,e_2 \in \Gamma$ be the two diagonal idempotents. Then
$i(X) \simeq \Gamma e_1 \otimesL_B X$ and $t(X) \simeq \Gamma e_2 \otimesL_B X$,
so $\RHom_\C(i(X), Z) \simeq \RHom_\Dcat(X, U)$ and
$\RHom_\C(t(X), Z) \simeq \RHom_\Dcat(X, V)$ naturally for $Z = (U,V,h)$.
Every object $Z = (U,V,h)$ fits into a distinguished triangle
\[
  t(MU) \xrightarrow{\ (\iota, -h)\ } i(U) \oplus t(V) \longrightarrow Z
  \longrightarrow t(MU)[1],
\]
where $\iota \colon t(MU) \to i(U)$ is the inclusion on the second coordinate.
Applying $\RHom_\C(-, Z')$ for $Z' = (U',V',h')$ yields
\begin{equation}\label{eq:arrow-hom}
  \RHom_\C(Z, Z')
  \simeq \Fib\Bigl[
    \RHom_\Dcat(U, U') \oplus \RHom_\Dcat(V, V')
    \xrightarrow{\ (a,c) \mapsto h' M(a) - c h\ }
    \RHom_\Dcat(MU, V')
  \Bigr].
\end{equation}
First, we apply \eqref{eq:arrow-hom} to $Z=L_X$ and eliminate the
identity component on $\RHom_\Dcat(S^{-1}X,V')$. Similarly, for
$Z'=L_X$, we use the quasi-isomorphism
\[
  S^{-1} \colon \RHom_\Dcat(U, X) \xrightarrow{\ \sim\ }
  \RHom_\Dcat(S^{-1}U, S^{-1}X)
\]
to eliminate the corresponding component. Thus we obtain natural quasi-isomorphisms
\begin{align}
  \RHom_\C(L_X, Z)
  &\simeq \Fib\Bigl[\RHom_\Dcat(X, U) \xrightarrow{\ a \mapsto b \circ Ga\ }
    \RHom_\Dcat(GX, V)\Bigr], \label{eq:hom-LX-Z}\\
  \RHom_\C(Z, L_X)
  &\simeq \Fib\Bigl[\RHom_\Dcat(V, S^{-1}X) \xrightarrow{\ c \mapsto c \circ b\ }
    \RHom_\Dcat(GU, S^{-1}X)\Bigr], \label{eq:hom-Z-LX}
\end{align}
and also $\RHom_\C(Z, s(X)) \simeq \RHom_\Dcat(U, X)$ directly from
\eqref{eq:arrow-hom}.

Put $\Ucal := \thick(L_{A_0}, s(SP)) \subseteq \C$. We divide the remainder of
the proof into three steps.

\medskip
\noindent\textbf{Step 1: Construction of a silting generator of $\Ucal$.}
Since $A_0$ generates $\Dcat$ as a thick subcategory and $X \mapsto L_X$ is
exact, we have $L_X \in \Ucal$ for every $X \in \Dcat$. For any $X \in \Dcat$,
the canonical inclusion and projection yield a distinguished triangle
\begin{equation}\label{eq:tri-t-L-s}
  t(S^{-1}X) \longrightarrow L_X \longrightarrow s(X) \longrightarrow t(S^{-1}X)[1].
\end{equation}
Taking $X = SP$ gives $t(P) \in \Ucal$, hence $t(\Kcal) \subseteq \Ucal$.

Now we take integers $r$ and $t$ so that
$u_0 := L_{A_0} \oplus s(SP)[r]$ is presilting in $\C$. Since $P$ is presilting
and $S$ is an equivalence, we have
\[
  \RHom_\C(s(SP)[r],s(SP)[r])\simeq\RHom_\Dcat(P,P),
\]
which has zero cohomology in positive degrees. By \eqref{eq:hom-LX-Z}, we have
\[
  \RHom_\C(L_{A_0},s(SP)[r])\simeq\RHom_\Dcat(A_0,SP)[r].
\]
Since $\Dcat$ is proper, we can take $r$ such that
$H^n(\RHom_\Dcat(A_0,SP)[r])=0$ for all $n>0$.
Next, by \eqref{eq:hom-Z-LX} with $Z = s(SP)[r]$ and $X = A_0$, we have
\[
  \RHom_\C(s(SP)[r], L_{A_0}) \simeq \RHom_\Dcat(G(SP[r]), S^{-1}A_0)[-1].
\]
By \eqref{eq:hom-LX-Z} with $X = A_0$ and $Z = L_{A_0}$, we have a
distinguished triangle
\begin{multline*}
  \RHom_\Dcat(GA_0, S^{-1}A_0)[-1]
  \longrightarrow \RHom_\C(L_{A_0}, L_{A_0})\\
  \longrightarrow \RHom_\Dcat(A_0, A_0)
  \longrightarrow \RHom_\Dcat(GA_0, S^{-1}A_0).
\end{multline*}
If we replace $(G,F)$ by $(G[t],F[-t])$, then both complexes
\[
 \RHom_\Dcat(G(SP[r]),S^{-1}A_0)[-1],\qquad
 \RHom_\Dcat(GA_0,S^{-1}A_0)[-1]
\]
are shifted by $[-t]$. Since $\Dcat$ is proper, we can take $t$ sufficiently
negative so that both shifted complexes have zero cohomology in positive degrees.
Since $A_0$ is presilting, we have $\Hom_\C(u_0,u_0[n])=0$ for all $n>0$.
Thus
$u_0$ is a presilting object with $\thick(u_0) = \Ucal$.

\medskip
\noindent\textbf{Step 2: Stability of $\Ucal$ under the inverse Serre functor.}
We show that $\Lambda(\Ucal) \subseteq \Ucal$. It suffices to check that
$\Lambda(s(SP)) \in \Ucal$ and $\Lambda(L_X) \in \Ucal$ for every $X \in \Dcat$.
First, for any $Z = (U,V,h) \in \C$, we have
\begin{align*}
  \RHom_\C(\Lambda(s(SP)), Z)
  &\simeq D\RHom_\C(Z, s(SP))
   \simeq D\RHom_\Dcat(U, SP)\\
  &\simeq \RHom_\Dcat(P, U)
   \simeq \RHom_\C(i(P), Z),
\end{align*}
so $\Lambda(s(SP)) \simeq i(P)$ by the Yoneda lemma. Consider the distinguished
triangle
\[
  t(GP) \longrightarrow i(P) \longrightarrow L_P \longrightarrow t(GP)[1].
\]
By Lemma~\ref{lem:criterion-adjunction}, we have $GP \in \Kcal$, so
$t(GP) \in t(\Kcal) \subseteq \Ucal$. Since $L_P \in \Ucal$, we obtain
$\Lambda(s(SP)) \simeq i(P) \in \Ucal$.

Next, let $X\in\Dcat$ and put $W:=S^{-1}X$ and $X':=S^{-1}W$.
To compute $\Lambda(L_X)$, we use the right adjoint $r_2$ of the
functor $\C\to\Dcat$ sending $Z=(U,V,h)$ to $V$.
In fact, on the derived categories this right adjoint is given by
\[
  r_2(W)=\RHom_B(e_2\Gamma,W).
\]
Since $e_2\Gamma e_2=B$ and $e_2\Gamma e_1=M$, we have
\[
  e_2r_2(W)\simeq W,\qquad
  e_1r_2(W)\simeq\RHom_B(M,W)\simeq SW\oplus FW\simeq X\oplus FW
\]
by $S^{-1}\dashv S$ and $G\dashv F$. Thus $r_2(W)$ belongs to $\C$.
Under these identifications, the morphism $Z\to r_2(W)$ corresponding
to $c\colon V\to W$ has second component $c$. Its first component is
the adjunct of
\[
  S^{-1}U\oplus GU\xrightarrow{\ (u,b)\ }V\xrightarrow{\ c\ }W,
\]
by the tensor-$\Hom$ adjunction.

Let $\alpha\colon L_X\to r_2(W)$ correspond to $\id_W$, and let
$q\colon r_2(W)\to s(FW)$ correspond to the projection
$X\oplus FW\to FW$ on the first component.
Since the structure map of $L_X$ is $(1,0)$, the first component
of $\alpha$ is the inclusion of $X$ and the second is $\id_W$.
Thus $q\alpha=0$ by $\Hom_\C(L_X,s(FW))\cong\Hom_\Dcat(X,FW)$.
We obtain a distinguished triangle
\[
  L_X\xrightarrow{\ \alpha\ }r_2(W)\xrightarrow{\ q\ }s(FW)
  \longrightarrow L_X[1].
\]
In fact, $q$ factors through a morphism $\Cone(\alpha)\to s(FW)$.
On the first component this morphism induces the isomorphism
$\Cone(X\to X\oplus FW)\simeq FW$, and on the second component
both objects are zero. Thus it is an isomorphism in $\C$.

For $Z=(U,V,(u,b))$, we have natural isomorphisms
\begin{align*}
  \Hom_\C(\Lambda r_2(W),Z)
  &\cong D\Hom_\Dcat(V,W)
   \cong\Hom_\Dcat(X',V)
   \cong\Hom_\C(t(X'),Z),\\
  \Hom_\C(\Lambda s(FW),Z)
  &\cong D\Hom_\Dcat(U,FW)
   \cong\Hom_\Dcat(HX',U)
   \cong\Hom_\C(i(HX'),Z),
\end{align*}
where $HX'\simeq S^{-1}FW$. Thus by the Yoneda lemma, we have
$\Lambda r_2(W)\simeq t(X')$ and $\Lambda s(FW)\simeq i(HX')$.
Applying $\Lambda$ to the triangle, we obtain a distinguished triangle
\[
  \Lambda(L_X)\longrightarrow t(X')
  \xrightarrow{\ \phi\ }i(HX')\longrightarrow\Lambda(L_X)[1],
\]
where $\phi$ corresponds to $\Lambda(q)$.

Let $\eta_{X'}\colon X'\to GHX'$ be the unit of $H\dashv G$.
By the description of the first component of $Z\to r_2(W)$,
postcomposition with $q$ corresponds to the composite
\[
  \Hom_\Dcat(V,W)\xrightarrow{\ c\mapsto c\circ b\ }
  \Hom_\Dcat(GU,W)\xrightarrow{\sim}\Hom_\Dcat(U,FW),
\]
where the second map is given by adjunction. Thus by Serre duality and the definition
of the adjunction $H\dashv G$, precomposition with $\phi$ is given by
\[
  \begin{array}{ccccc}
   \Hom_\Dcat(HX',U)&\xrightarrow{\sim}&\Hom_\Dcat(X',GU)
   &\longrightarrow&\Hom_\Dcat(X',V)\\
   \psi&\longmapsto&G(\psi)\circ\eta_{X'}
   &\longmapsto&b\circ G(\psi)\circ\eta_{X'}.
  \end{array}
\]
Taking $Z=i(HX')$ and $\psi=\id_{HX'}$, we obtain
\[
  \phi\ \longleftrightarrow\ (0,\eta_{X'})
  \quad\text{in }\Hom_\Dcat(X',S^{-1}HX'\oplus GHX').
\]

Now $\phi \colon t(X') \to i(HX')$ factors as the composite
$t(X') \xrightarrow{t(\eta_{X'})} t(GHX') \xrightarrow{\iota_2} i(HX')$, where
$\iota_2$ is the inclusion of the second summand. We have
$\Cone(t(\eta_{X'})) \simeq t(\Cone(\eta_{X'})) \in t(\Kcal) \subseteq \Ucal$
by Lemma~\ref{lem:criterion-adjunction}, and $\Cone(\iota_2) \simeq L_{HX'} \in
\Ucal$. By the octahedral axiom, $\Cone(\phi) \in \Ucal$, hence
$\Lambda(L_X) \simeq \Cone(\phi)[-1] \in \Ucal$. Therefore
$\Lambda(\Ucal) \subseteq \Ucal$.

\medskip
\noindent\textbf{Step 3: The witness object $Z$.}
By condition~(2) of Setting~\ref{set:criterion}, we can take an object
$Y \in \Rcal$ that does not belong to the essential image of $F(\Rcal)$. Put
\[
  Z := (Y, GY, (0,1)) \in \C.
\]
Then $\RHom_\C(Z, s(SP)) \simeq \RHom_\Dcat(Y, SP) \simeq D\RHom_\Dcat(P, Y)
\simeq 0$ because $Y \in \Rcal = \Kcal^\perp$. Moreover, \eqref{eq:hom-Z-LX}
gives
\[
  \RHom_\C(Z, L_{A_0})
  \simeq \Fib\Bigl[\RHom_\Dcat(GY, S^{-1}A_0) \xrightarrow{\ \id\ }
    \RHom_\Dcat(GY, S^{-1}A_0)\Bigr]
  \simeq 0.
\]
Thus $Z\in{}^\perp\Ucal$. Suppose that $Z\in\Ucal^\perp$.
Since $t(P)\in\Ucal$, we have
\[
  \RHom_\Dcat(P,GY)\simeq\RHom_\C(t(P),Z)\simeq 0.
\]
Thus $GY\in\Kcal^\perp=\Rcal$. Moreover, for every $X\in\Dcat$ we have
$L_X\in\Ucal$. By \eqref{eq:hom-LX-Z}, we have
\[
  0 \simeq \RHom_\C(L_X, Z)
  \simeq \Fib\Bigl[\RHom_\Dcat(X, Y) \xrightarrow{\ G\ } \RHom_\Dcat(GX, GY)\Bigr].
\]
Thus $G \colon \RHom_\Dcat(X, Y) \to \RHom_\Dcat(GX, GY) \simeq
\RHom_\Dcat(X, FGY)$ is a quasi-isomorphism for every $X \in \Dcat$. Since this
map is induced by the unit $Y \to FGY$ of $G \dashv F$, the Yoneda lemma gives
$Y \simeq F(GY) \in F(\Rcal)$, which is a contradiction. Therefore
$Z \notin \Ucal^\perp$.
\end{proof}

\subsection{From silting objects to tilting objects}

Now we remove the negative self-extensions of the silting object in
Proposition~\ref{prop:single-gluing} one degree at a time. By shifting
the exceptional object in Tang's construction \cite[Theorem~6.1]{Tan26},
we can repeat the construction and preserve the two orthogonality
conditions on $Z$.

\begin{proposition}\label{prop:amplitude-step}
Let $\Gamma$ be a smooth proper dg $k$-algebra with inverse Serre functor
$\Lambda$ on $\C := \per(\Gamma)$. Let $u \in \C$ be a presilting object, put
$\Ucal := \thick(u)$, and let $Z \in \C$ satisfy
\[
  \Lambda(\Ucal) \subseteq \Ucal,
  \qquad
  Z \in {}^\perp\Ucal,
  \qquad
  Z \notin \Ucal^\perp.
\]
Suppose that $d \ge 1$ is an integer such that $\Hom_\C(u, u[i]) = 0$ for all
$i < -d$. Then there exist a smooth proper dg $k$-algebra $\Gamma'$ with
inverse Serre functor $\Lambda'$ on $\C' := \per(\Gamma')$, a presilting
object $u' \in \C'$, and an object $Z' \in \C'$ such that
$\Hom_{\C'}(u', u'[i]) = 0$ for all $i < 1-d$ and the thick subcategory
$\Ucal' := \thick(u') \subseteq \C'$ satisfies
\[
  \Lambda'(\Ucal') \subseteq \Ucal',
  \qquad
  Z' \in {}^\perp\Ucal',
  \qquad
  Z' \notin (\Ucal')^\perp.
\]
\end{proposition}

\begin{proof}
For simplicity, we put $(x,y)^i:=\Hom(x,y[i])$. Let
$N:=\RHom_\Gamma(\Lambda u,\Gamma)\in\per(\Gamma^\op)$.
We regard $N$ as a $k$-$\Gamma$-bimodule and consider the lower triangular
dg $k$-algebra
\[
  \Gamma' := \begin{pmatrix} \Gamma & 0 \\ N & k \end{pmatrix}.
\]
By Lemma~\ref{lem:smooth-proper-basics}(3), $\Gamma'$ is smooth and proper, so
$\C' := \per(\Gamma')$ has an inverse Serre functor $\Lambda'$. Let
$e_1,e_2 \in \Gamma'$ be the two diagonal idempotents. The functor
$\iota := \Gamma' e_1 \otimesL_\Gamma - \colon \C \to \C'$ is fully faithful
because $e_1 \Gamma' e_1 = \Gamma$; we identify $\C$ with its essential image
in $\C'$. Put $v := \Gamma' e_2 \in \C'$. Then $\C' = \thick(\C, v)$, and for
every $X \in \C$ we have natural quasi-isomorphisms
\begin{equation}\label{eq:v-crossings}
\begin{aligned}
  \RHom_{\C'}(v, v) &\simeq k,
  &\qquad
  \RHom_{\C'}(X, v) &\simeq 0,\\
  \RHom_{\C'}(v, X) &\simeq N \otimesL_\Gamma X
  \simeq \RHom_\C(\Lambda u, X)
  \simeq D\RHom_\C(X, u).
\end{aligned}
\end{equation}
Here the third isomorphism uses $e_2 \Gamma' e_1 = N$ and perfection of
$\Lambda u \in \C$.

Put $\Ucal' := \thick(\Ucal, v) \subseteq \C'$ and $Z' := \iota(Z) \in \C'$.
We check the three conditions on $\Ucal'$ and $Z'$, and then construct $u'$.

\medskip
\noindent\textbf{Step 1: Witness $Z'$ and stability under $\Lambda'$.}
By \eqref{eq:v-crossings}, we have $\RHom_{\C'}(Z', v) \simeq 0$, and since
$Z \in {}^\perp\Ucal$ we have $Z' \in {}^\perp\Ucal'$. On the other hand, since
$\Ucal \subseteq \Ucal'$ and $Z \notin \Ucal^\perp$, we have
$Z' \notin (\Ucal')^\perp$.

Next, let $v' := \Fib(v \to \Lambda u)$, where $v \to \Lambda u$ corresponds to
$\id_{\Lambda u}$ under $\RHom_{\C'}(v, \Lambda u) \simeq
\RHom_\C(\Lambda u, \Lambda u)$. Since $\Lambda u \in \Ucal \subseteq \Ucal'$
and $v \in \Ucal'$, we have $v' \in \Ucal'$. For every $X \in \C$, applying
$\RHom_{\C'}(-,X)$ to $v' \to v \to \Lambda u \to v'[1]$ shows that
$\RHom_{\C'}(v', X) \simeq \Cone(\id_{\RHom_\C(\Lambda u, X)}) \simeq 0$.
Applying $\RHom_{\C'}(-,v)$ gives $\RHom_{\C'}(v', v) \simeq k$ because
$\RHom_{\C'}(\Lambda u, v) \simeq 0$, and then applying $\RHom_{\C'}(v', -)$
gives $\RHom_{\C'}(v', v') \simeq k$. Moreover, $\C' = \thick(\C, v')$.

We claim that ${}^\perp\C = \thick(v')$ in $\C'$. Clearly
$\thick(v') \subseteq {}^\perp\C$. Conversely, let $Y \in {}^\perp\C$. Since
$\C'$ is proper, $E := \RHom_{\C'}(Y, v')$ has finite-dimensional total
cohomology, so $DE \otimes_k v' \in \thick(v')$. The canonical evaluation
morphism $Y \to \RHom_k(E, v') \simeq DE \otimes_k v'$ induces an isomorphism
on $\RHom_{\C'}(-, v')$ because $\RHom_{\C'}(v', v') \simeq k$. Its cone $C$
satisfies $\RHom_{\C'}(C, v') \simeq 0$, and also $\RHom_{\C'}(C, X) \simeq 0$
for every $X \in \C$ since both $Y$ and $v'$ lie in ${}^\perp\C$. Because
$\C' = \thick(\C, v')$, we obtain $C \simeq 0$, thus $Y \in \thick(v')$.

Now let $X \in \Ucal$. Since $\Lambda X \in \C$, we have
\[
  \RHom_{\C'}(\Lambda' X, \Lambda X)
  \simeq D\RHom_{\C'}(\Lambda X, X)
  \simeq D\RHom_\C(\Lambda X, X)
  \simeq \RHom_\C(\Lambda X, \Lambda X).
\]
Take the
morphism $\varphi \colon \Lambda' X \to \Lambda X$ corresponding to
$\id_{\Lambda X}$. For every $W \in \C$, precomposition with $\varphi$ is the
natural quasi-isomorphism
$\RHom_\C(\Lambda X, W) \xrightarrow{\sim} D\RHom_\C(W, X) \xrightarrow{\sim}
\RHom_{\C'}(\Lambda' X, W)$. Thus $\Cone(\varphi) \in {}^\perp\C =
\thick(v') \subseteq \Ucal'$. Since $\Lambda X \in \Ucal \subseteq \Ucal'$, we
obtain $\Lambda' X \in \Ucal'$. For $v$, we have
$\RHom_{\C'}(\Lambda' v, W) \simeq D\RHom_{\C'}(W, v) \simeq 0$ for every
$W \in \C$ by \eqref{eq:v-crossings}, so $\Lambda' v \in {}^\perp\C =
\thick(v') \subseteq \Ucal'$. Therefore $\Lambda'(\Ucal') \subseteq \Ucal'$.

\medskip
\noindent\textbf{Step 2: Shifted universal extension.}
Put $w := v[1-d]$ and $m := \dim_k (u, u)^{-d}$. By \eqref{eq:v-crossings},
for every $X \in \C$ and every $i \in \mathbb{Z}$, we have natural isomorphisms
\begin{equation}\label{eq:w-duality}
  \Phi_X \colon \Hom_{\C'}(w, X)
  = \Hom_{\C'}(v, X[d-1])
  \xrightarrow{\ \sim\ } D\Hom_\C(X[d-1], u)
  = D\Hom_\C(X, u[1-d]).
\end{equation}
In particular, $(w, u)^i = \Hom_{\C'}(w, u[i]) \cong D(u, u)^{1-d-i}$. Since
$(u, u)^j = 0$ for $j > 0$ and for $j < -d$, the space $(w, u)^i$ vanishes for
$i > 1$ and for $i < 1-d$, and $(w, u)^1 \cong D(u, u)^{-d}$ has dimension $m$.

Take a basis $\varepsilon_1, \dots, \varepsilon_m$ of
$(w, u)^1 = \Hom_{\C'}(w, u[1])$, let
$\varepsilon = (\varepsilon_1, \dots, \varepsilon_m) \colon w^m \to u[1]$, and
form the distinguished triangle
\begin{equation}\label{eq:univ-ext}
  u \xrightarrow{\ \alpha\ } W \longrightarrow w^m
  \xrightarrow{\ \varepsilon\ } u[1].
\end{equation}
Put $u' := W \oplus w$. Clearly $\thick(u') = \thick(u, v) = \Ucal'$. We
compute all four blocks of $(u', u')^i$:
\begin{itemize}
\item $(w, w)^0 = k$ and $(w, w)^i = 0$ for $i \neq 0$.
\item Since $(u, w)^i = 0$ for all $i \in \mathbb{Z}$ by \eqref{eq:v-crossings},
applying $(u, -)$ and $(-, w)$ to \eqref{eq:univ-ext} gives isomorphisms
$(u, u)^i \xrightarrow{\sim} (u, W)^i$ for all $i$ and
$(W, w)^0 \cong k^m$ with $(W, w)^i = 0$ for all $i \neq 0$.
\item Applying $(w, -)$ to \eqref{eq:univ-ext} yields the exact sequence
\[
  (w, w^m)^{i-1} \xrightarrow{\ \varepsilon_*^{i-1}\ } (w, u)^i
  \xrightarrow{\ \alpha_*\ } (w, W)^i
  \longrightarrow (w, w^m)^i \xrightarrow{\ \varepsilon_*^i\ } (w, u)^{i+1}.
\]
Because $(w, w^m)^j = 0$ for $j \neq 0$ and
$\varepsilon_*^0 \colon k^m \to (w, u)^1$ is the basis isomorphism, we
obtain $(w, W)^i = 0$ for all $i > 0$. On the other hand,
$\alpha_* \colon (w, u)^i \xrightarrow{\sim} (w, W)^i$ is an isomorphism for
all $i \le 0$. Since $(w, u)^i = 0$ for $i < 1-d$, it follows that
$(w, W)^i = 0$ for all $i \notin [1-d, 0]$.
\item Applying $(-, W)$ to \eqref{eq:univ-ext} yields the exact sequence
\[
  (w^m, W)^i \longrightarrow (W, W)^i \xrightarrow{\ \alpha^*\ } (u, W)^i
  \xrightarrow{\ \delta^i\ } (w^m, W)^{i+1}.
\]
Since $(w^m, W)^i = 0$ and $(u, W)^i \cong (u, u)^i = 0$ for $i > 0$ and for
$i < -d$, we have $(W, W)^i = 0$ for $i > 0$ and for $i < -d$. At $i = -d$, we
have $(w^m, W)^{-d} = 0$, so $(W, W)^{-d} = \ker(\delta^{-d})$. Under the
isomorphisms $\alpha_* \colon (u, u)^{-d} \xrightarrow{\sim} (u, W)^{-d}$ and
$\alpha_* \colon (w^m, u)^{1-d} \xrightarrow{\sim} (w^m, W)^{1-d}$, the
boundary map $\delta^{-d}$ corresponds up to a sign to precomposition with
$\varepsilon[-1] \colon w^m[-1] \to u$, which sends $f \in \Hom_\C(u, u[-d])$
to $(f \circ (\varepsilon_j[-1]))_{j=1}^m$ in
$\Hom_{\C'}(w[-1], u[-d])^m = \Hom_{\C'}(w, u[1-d])^m$. Shifting by $[1]$, the
$j$-th component vanishes if and only if $f[1] \circ \varepsilon_j = 0$ in
$\Hom_{\C'}(w, u[1-d])$. By naturality of $\Phi_X$ in \eqref{eq:w-duality}
applied to $f[1] \colon u[1] \to u[1-d]$, the linear functional
$\Phi_{u[1-d]}(f[1] \circ \varepsilon_j) \in D\Hom_\C(u[1-d], u[1-d])$ sends
$\id_{u[1-d]}$ to $\Phi_{u[1]}(\varepsilon_j)(f[1])$. Since
$\Phi_{u[1]}(\varepsilon_1), \dots, \Phi_{u[1]}(\varepsilon_m)$ form a basis of
$D\Hom_\C(u[1], u[1-d]) = D(u, u)^{-d}$, a nonzero $f \in (u, u)^{-d}$
satisfies $\Phi_{u[1]}(\varepsilon_j)(f[1]) \neq 0$ for some $j$, hence
$f[1] \circ \varepsilon_j \neq 0$. Thus $\delta^{-d}$ is injective, which
implies that $(W, W)^{-d} = 0$.
\end{itemize}
Combining the four blocks, we conclude that $(u', u')^i = 0$ for all $i > 0$
and all $i < 1-d$.
\end{proof}

\subsection{Proof of the criterion}

Since the total dimension of the graded endomorphism algebra of a
silting object in $\per(\Gamma)$ is finite for $\Gamma$ proper, we can
apply Proposition~\ref{prop:amplitude-step} successively.

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Applying Proposition~\ref{prop:single-gluing}, we obtain a smooth proper dg
$k$-algebra $\Gamma$ with inverse Serre functor $\Lambda$ on $\C = \per(\Gamma)$,
a presilting object $u_0 \in \C$, and a witness $Z \in \C$ such that
$\Ucal_0 := \thick(u_0)$ satisfies $\Lambda(\Ucal_0) \subseteq \Ucal_0$,
$Z \in {}^\perp\Ucal_0$, and $Z \notin \Ucal_0^\perp$. Since $\C$ is proper,
there exists an integer $d \ge 0$ such that $\Hom_\C(u_0, u_0[i]) = 0$ for all
$i < -d$. Applying Proposition~\ref{prop:amplitude-step} at most $d$ times, we
obtain a smooth proper dg $k$-algebra $\widetilde{\Gamma}$ with inverse Serre
functor $\widetilde{\Lambda}$ on $\widetilde{\C} := \per(\widetilde{\Gamma})$,
an object $T \in \widetilde{\C}$ with $\Hom_{\widetilde{\C}}(T, T[i]) = 0$ for
all $i \neq 0$, and an object $\widetilde{Z} \in \widetilde{\C}$ such that
$\widetilde{\Ucal} := \thick(T)$ satisfies
\[
  \widetilde{\Lambda}(\widetilde{\Ucal}) \subseteq \widetilde{\Ucal},
  \qquad
  \widetilde{Z} \in {}^\perp\widetilde{\Ucal},
  \qquad
  \widetilde{Z} \notin \widetilde{\Ucal}^\perp.
\]
Thus $T$ is a tilting object of $\widetilde{\Ucal}$.
By Lemma~\ref{lem:serre-asymmetry}, $R:=\End_{\widetilde{\C}}(T)^\op$
satisfies the desired condition.
\end{proof}

\section{From a fully faithful endofunctor to the criterion}\label{sec:window}

In this section, we construct an adjunction as in
Setting~\ref{set:criterion} from a fully faithful endofunctor
$f$ of $\D(L)$ for a connective dg algebra $L$.
Since $L$ is not necessarily proper, we construct a smooth proper dg
algebra $B$ together with a fully faithful functor
$j\colon\D(L)\to\D(B)$. We will show that we can take
$\Rcal=\per(B)\cap\im(j)$ and $F_0$ satisfying $F_0j\simeq jf$.

\subsection{The hypotheses on the dg algebra and its endofunctor}

We assume that $f$ is given by replacing each arrow by a matrix of
paths. The multiplicities of the vertices in this substitution will
imply that no simple module belongs to $\im(f)$.
To describe $\im(jf)$ by orthogonality to finitely many perfect
objects, we also impose a condition on the essential image on modules.

\begin{setting}\label{set:window}
Let $L$ be a connective dg $k$-algebra whose underlying graded $k$-algebra is
the free graded path algebra of a finite graded quiver over the product
$S = \prod_{v \in Q_0} k e_v$ of vertex fields, with generators in degrees
$0, -1, -2$ and with acyclic degree-$0$ quiver $\mathsf{Q}$ with vertex set $Q_0$. Put $A := H^0(L)$, and
assume that $d_L(L^{-1})$ is contained in the two-sided ideal of $L^0$
generated by the degree-$0$ arrows (equivalently, $e_v A e_v = k$ for every
$v \in Q_0$). Assume that $Q_0$ is partitioned into five ordered levels
\[
  \{p\} < \{o\} < Q_{\mathrm{line}} < \{q\} < \{t\},
\]
where $Q_{\mathrm{line}}$ is a nonempty finite set of vertices (called the
\emph{line}), and every degree-$0$ arrow goes from a vertex to a strictly
later vertex in a fixed linear order extending the level order. Assume further
that the following hold.
\begin{enumerate}
\item For each vertex $v \in Q_0$, we are given a positive integer $z_v$ with
$z_p = z_o = z_q = z_t = 1$, and a right $S$-module $V_v = \bigoplus_{i \in Q_0} V_{v,i}$
such that $\dim_k V_{v,i} = z_v + \delta_{vi}$ for $v \neq p$ and
$\dim_k V_{p,i} = 1$ for every $i \in Q_0$. Call the first $z_v$ basis vectors
of $V_{v,i}$ the \emph{common coordinates} and, when $v = i \neq p$, the last
basis vector the \emph{extra coordinate}. Let $T_0$ be the multiplicity matrix
with $(T_0)_{v,i} = \dim_k V_{v,i}$.
\item There is a dg matrix substitution on $L$ with multiplicity matrix $T_0$,
sending each vertex $v$ to the unshifted sum of copies of vertices prescribed
by $V_v$ and each generator of degree $-r$ ($r \in \{0,1,2\}$) to a matrix of
elements of $L$ of the same degree $-r$, and commuting with the differential.
Let $P_L$ be the $L$-$L$-bimodule with $e_vP_L=V_v\otimes_S L$ as a
right module and with left action given by these matrices.
Put $P_L^\vee:=\Hom_{L^\op}(P_L,L)$. Assume that the functor
$f := P_L \otimes_L - \colon \D(L) \to \D(L)$ (with left adjoint
$g := P_L^\vee \otimesL_L -$) is fully faithful. Denote by
$F \colon \Mod(A) \to \Mod(A)$ the induced exact functor on cohomology, given
on vertex spaces by $(FM)_v = V_v \otimes_S M$.
\item Let $K$ be the finite-dimensional directed category on $Q_0$ with
$K(v,w) = \Hom_S(V_v, V_w)$ for $v < w$ in the level order, $K(v,v) = k e_v$,
and $K(v,w) = 0$ otherwise, presented by one arrow per label-preserving matrix
unit between strictly increasing levels subject to the multiplication rules for pairs of matrix units.
There is an algebra map $K \to A$ (lifted by arrows of $\mathsf{Q}$ and degree-$-1$
relations in $L$) such that a left $A$-module $M \in \Mod(A)$ belongs to the essential image of $F$ if and
only if its restriction to $K$ is isomorphic to a \emph{matrix diagram}
$V \otimes_S U$ for some left $S$-module $U = \bigoplus_{i \in Q_0} U_i$.
Here $(V\otimes_S U)_v=V_v\otimes_S U$ and the action of a morphism
$h\in K(v,w)$ is $h\otimes_S\id_U$.
\end{enumerate}
\end{setting}

Since $\mathsf{Q}$ is finite and acyclic, every graded piece $L^{-r}$ ($r \ge 0$) is
finite-dimensional over $k$. In particular, $A = H^0(L)$ is finite-dimensional,
and since $e_v A e_v = k$ for every $v \in Q_0$, every simple $A$-module $S_v$
is one-dimensional and supported at a single vertex $v$. Since
$(T_0)_{v,i} \ge 1$ for all $v,i$ and $|Q_0| \ge 5$, for every nonzero
$N \in \Mod(A)$ the module $FN$ is supported at every vertex of $Q_0$, so no
simple $A$-module $S_v$ belongs to the essential image of $F$, thus no
$S_v$ belongs to the essential image of $f$ in $\D(L)$.

\subsection{A dg category with three layers}

Since the generators of $L$ have degrees $0,-1,-2$, we take three
copies of each vertex. We allow a generator of degree $-r$ to go
from the $i$-th copy of its source to the $j$-th copy of its target
if $j-i\ge r$. In particular, we can use every generator of $L$
between the first and the last layers.

Assign to every homogeneous word $w \in L$ its \emph{weight}
$\wt(w) := -\deg(w) \in \mathbb{Z}_{\ge 0}$. Since the differential $d_L$ has
cohomological degree $+1$, it decreases weight by $1$. For $d \ge 0$ and
$a,b \in Q_0$, we denote by $L_{\le d}(a,b) := \bigoplus_{r=0}^d e_b L^{-r} e_a$
the subcomplex of elements of weight at most $d$.
For $d<0$, we put $L_{\le d}(a,b):=0$.

For the use of distinguished arrows in a directed presentation, compare Neeman,
Ranicki, and Schofield \cite[\S1]{NRS04} and the three-vertex construction of
OpenAI \cite{OAI26}. For a dg localization by identity links in two layers,
compare Hu, Shende, and Wang \cite{HSW26}.

\begin{construction}\label{con:three-layer}
In Setting~\ref{set:window}, define the finite dg $k$-category $B$ on the
object set $Q_0 \times \{0,1,2\}$ by
\[
  B\bigl((a,i),(b,j)\bigr) :=
  \begin{cases}
    L_{\le j-i}(a,b) & \text{if } i \le j,\\
    0 & \text{if } i > j,
  \end{cases}
\]
with composition and differential inherited from $L$. Let $\varphi \colon B \to L$
be the dg functor sending $(a,i) \mapsto a$ and acting on morphisms by the
inclusions $L_{\le j-i}(a,b) \hookrightarrow e_b L e_a$. We denote by
\[
  j := \varphi_* \colon \D(L) \longrightarrow \D(B)
\]
the restriction functor along $\varphi$, and by
$\pi := L \otimesL_B - \colon \D(B) \to \D(L)$ its left adjoint. For each
$(a,i) \in Q_0 \times \{0,1,2\}$, we denote by $P_{a,i} := B e_{(a,i)}$ the
corresponding representable left dg $B$-module, and for $i \in \{0,1\}$ we put
\[
  K_{a,i} := \Cone\bigl(P_{a,i+1} \xrightarrow{\ \lambda_{a,i}\ } P_{a,i}\bigr),
\]
where $\lambda_{a,i}$ is right multiplication by the identity link
$e_a \in L_{\le 1}(a,a) = B((a,i),(a,i+1))$. Put
$P := \bigoplus_{a \in Q_0,\, i \in \{0,1\}} K_{a,i}[i] \in \per(B)$.
\end{construction}

We will prove the following theorem in
Subsection~\ref{subsec:lift-adjunction}.

\begin{theorem}\label{thm:window}
In Setting~\ref{set:window}, let $B$ and $P \in \per(B)$ be as in
Construction~\ref{con:three-layer}, and put $\Kcal := \thick(P)$ and
$\Rcal := \Kcal^\perp$ in $\per(B)$. Then there exists an enhanced adjunction
$G \dashv F_0$ on $\per(B)$ with perfect bimodule graphs such that
$(B, {}_B B, P, G, F_0)$ satisfies all hypotheses of Setting~\ref{set:criterion}.
\end{theorem}

Let $g$ be the left adjoint of $f$. By using the two adjunctions
$\pi\dashv j$ and $g\pi\dashv jf$, we construct an adjunction
$G\dashv F_0$ on $\D(B)$ such that the following diagrams commute
up to isomorphism.
\[
\begin{tikzcd}
  \D(B)\arrow[r,"G"]\arrow[d,"\pi"'] & \D(B)\arrow[d,"\pi"]\\
  \D(L)\arrow[r,"g"'] & \D(L)
\end{tikzcd}
\qquad\qquad
\begin{tikzcd}
  \D(L)\arrow[r,"f"]\arrow[d,"j"'] & \D(L)\arrow[d,"j"]\\
  \D(B)\arrow[r,"F_0"'] & \D(B)
\end{tikzcd}
\]
Here we obtain the second diagram from the first by taking right
adjoints. Since $j$ is fully faithful and $S_p\notin\im(f)$,
we have $j(S_p)\notin F_0(\im(j))$. We will show that $j(S_p)$
belongs to $\per(B)$, which implies the strict inclusion in
Setting~\ref{set:criterion}(2).

\subsection{The first localization}

First, we show that $j$ is fully faithful and describe the kernel of
$\pi$ on perfect objects. For this, we recall the following result
of Neeman, including the case of an arbitrary target in (2).

\begin{lemma}[{\cite[Lemmas~1.7, 2.2, 2.3 and proof of Lemma~2.5]{Nee92}}]\label{lem:roofs}
Let $\Tcal$ be a compactly generated triangulated category with arbitrary
coproducts (such as $\D(B)$ for a dg algebra $B$), and let
$\ell \dashv r \colon \mathcal{S} \leftrightarrows \Tcal$ be an adjunction
between triangulated categories such that $r$ is fully faithful and its
essential image equals
$\Ecal^\perp := \{ Y \in \Tcal \mid \Hom_\Tcal(E, Y[n]) = 0 \text{ for all } E \in \Ecal,\, n \in \mathbb{Z} \}$
for a set $\Ecal$ of compact objects of $\Tcal$. Then the following hold.
\begin{enumerate}
\item Every compact object $X \in \Tcal$ with $\ell(X) \simeq 0$ belongs to
$\thick(\Ecal)$.
\item For every compact object $X \in \Tcal$, every object $Y \in \Tcal$, and
every morphism $\varphi \colon \ell(X) \to \ell(Y)$, there exists a roof
$X \xleftarrow{s} X' \xrightarrow{t} Y$ in $\Tcal$ with $X'$ compact and
$\Cone(s) \in \thick(\Ecal)$ such that $\varphi = \ell(t) \circ \ell(s)^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct an $\Ecal^\perp$-localization of $Y$ by a countable tower. Put
$Y_0 := Y$. Inductively, for $n \ge 0$, let $A_n$ be the coproduct of one copy
of $E[m]$ for each $E \in \Ecal$, $m \in \mathbb{Z}$, and
$\alpha \in \Hom_\Tcal(E[m], Y_n)$, and form a distinguished triangle
\[
  A_n \xrightarrow{\ \ev_n\ } Y_n \xrightarrow{\ u_n\ } Y_{n+1}
  \longrightarrow A_n[1],
\]
where $\ev_n$ is $\alpha$ on the summand indexed by $\alpha$. Let
$Y_\infty := \hocolim_n Y_n$, defined by the distinguished triangle
\[
  \bigoplus_{n \ge 0} Y_n \xrightarrow{\ 1 - \text{shift}\ }
  \bigoplus_{n \ge 0} Y_n \longrightarrow Y_\infty \longrightarrow
  \bigoplus_{n \ge 0} Y_n[1].
\]
For every compact object $C \in \Tcal$, applying $\Hom_\Tcal(C, -)$ to this
triangle gives $\Hom_\Tcal(C, Y_\infty) \cong \varinjlim_n \Hom_\Tcal(C, Y_n)$
because $C$ is compact and the transition map on $\bigoplus_n \Hom_\Tcal(C, Y_n)$
is injective. In particular, every morphism $E[m] \to Y_\infty$ with
$E \in \Ecal$ factors through some $Y_n$, hence factors through $\ev_n$ and
therefore vanishes in $Y_{n+1}$. Thus $Y_\infty \in \Ecal^\perp$, so
$Y_\infty \simeq r(Z)$ for some $Z \in \mathcal{S}$. On the other hand, for
every $E \in \Ecal$, $W \in \mathcal{S}$, and $n \in \mathbb{Z}$, we have
$\Hom_{\mathcal{S}}(\ell(E), W[n]) \cong \Hom_\Tcal(E, r(W)[n]) = 0$, so
$\ell(E) \simeq 0$. Since $\ell$ is a left adjoint, it preserves coproducts and
homotopy colimits, hence $\ell(A_n) \simeq 0$ for all $n$ and the canonical
morphism $Y = Y_0 \to Y_\infty$ becomes an isomorphism under $\ell$.

(1) Suppose that $X$ is compact and $\ell(X) \simeq 0$. Run the tower
construction at $Y = X$. Since $\ell(X) \simeq 0$, the canonical map
$X \to Y_\infty$ is zero, so the composite $X \to Y_n$ is zero for some
$n \ge 0$. If $n \ge 1$, then $X \to Y_{n-1}$ factors through $\ev_{n-1} \colon
A_{n-1} \to Y_{n-1}$, hence through a finite subsum $F \subseteq A_{n-1}$
because $X$ is compact. Putting $X_1 := \Fib(X \to F)$ gives a morphism
$s_1 \colon X_1 \to X$ with $\Cone(s_1) = F \in \thick(\Ecal)$ such that the
composite $X_1 \to X \to Y_{n-1}$ vanishes. Repeating $n$ times gives a
morphism $s \colon X' \to X$ with $\Cone(s) \in \thick(\Ecal)$ such that
$s = 0$ (since $Y_0 = X$). Thus $X$ is a direct summand of
$\Cone(s) \in \thick(\Ecal)$, hence $X \in \thick(\Ecal)$.

(2) Since $Y_\infty \simeq r(Z)$ and $\ell(Y) \xrightarrow{\sim} \ell(Y_\infty)$,
by adjunction and full faithfulness of $r$ we have
\[
 \Hom_{\mathcal S}(\ell(X),\ell(Y))\cong
 \Hom_{\mathcal S}(\ell(X),\ell(Y_\infty))\cong\Hom_\Tcal(X,Y_\infty).
\]
Thus $\varphi$ corresponds to a morphism
$f \colon X \to Y_\infty$. Since $X$ is compact, $f$ factors as
$X \xrightarrow{f_n} Y_n \to Y_\infty$ for some $n \ge 0$. We show by downward
induction on $n$ that any morphism $X \to Y_n$ with $X$ compact fits into a
roof $X \xleftarrow{s} X' \xrightarrow{t} Y_0$ with $X'$ compact and
$\Cone(s) \in \thick(\Ecal)$ representing the same morphism under $\ell$. For
$n = 0$ we take $s = \id_X$. For $n \ge 1$, the composite
$X \xrightarrow{f_n} Y_n \to A_{n-1}[1]$ factors through a finite subsum
$F[1] \subseteq A_{n-1}[1]$ because $X$ is compact. Put
$X_1 := \Fib(X \to F[1])$, so we have a distinguished triangle
$X_1 \xrightarrow{s_1} X \to F[1] \to X_1[1]$ with $X_1$ compact and
$\Cone(s_1) = F[1] \in \thick(\Ecal)$. The composite
$X_1 \xrightarrow{s_1} X \xrightarrow{f_n} Y_n \to A_{n-1}[1]$ vanishes, so
$f_n \circ s_1$ lifts to a morphism $X_1 \to Y_{n-1}$. Repeating this step $n$
times yields a roof $X \xleftarrow{s} X' \xrightarrow{t} Y_0$ whose backward
arrow $s$ is a composite of arrows with cones in $\thick(\Ecal)$, hence
$\Cone(s) \in \thick(\Ecal)$ by the octahedral axiom.
\end{proof}

Now we apply this result to the cones of the identity links in
Construction~\ref{con:three-layer}.

\begin{proposition}\label{prop:first-localization}
In Setting~\ref{set:window} and Construction~\ref{con:three-layer}, the
following hold.
\begin{enumerate}
\item The dg algebra $B$ is connective, proper, and smooth, and ${}_B B$ is a
silting generator of $\per(B)$.
\item The counit $\pi j \to \id_{\D(L)}$ is an isomorphism, so $j$ is fully
faithful.
\item The essential image of $j$ in $\D(B)$ equals $\{K_{a,i}\}^\perp$, and
the compact kernel of $\pi$ equals $\Kcal := \thick(P) \subseteq \per(B)$.
\item The object $P$ is tilting in $\Kcal$, that is, $\Hom_{\D(B)}(P,P[n]) = 0$
for all $n \neq 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Each space $L_{\le d}(a,b)$ is finite-dimensional and concentrated in
degrees $[-d, 0]$, so $B$ is finite-dimensional (hence proper) and connective.
In particular, $\Hom_{\D(B)}(B, B[n]) = H^n(B) = 0$ for all $n > 0$, so ${}_B B$
is a silting generator of $\per(B)$. Ordering the vertices $(a,i)$
lexicographically first by layer $i$ and then by the acyclic order on $Q_0$, we
have $B((a,i),(a,i)) = k e_{(a,i)}$ and $B((a,i),(b,j)) = 0$ if
$(a,i) > (b,j)$. Put
\[
  S_B:=\prod_{(a,i)}k e_{(a,i)},\qquad
  J_B:=\bigoplus_{(a,i)<(b,j)}B((a,i),(b,j)).
\]
Since we take tensor products over $S_B$, each nonzero summand of
$J_B^{\otimes_{S_B} n}$ corresponds to a strictly increasing chain
of $n+1$ vertices. Thus $J_B^{\otimes_{S_B} n}=0$ for $n\ge 3|Q_0|$.
In particular, the normalized relative bar resolution of $B$ over
$S_B$ has only finitely many nonzero terms. Since
$J_B$ is finite-dimensional and concentrated in bounded degrees, each term
$B \otimes_{S_B} J_B^{\otimes_{S_B} n} \otimes_{S_B} B$ admits a finite
filtration by the cohomological degree of $J_B^{\otimes_{S_B} n}$ whose
associated graded quotients are finite direct sums of shifts of projective
$B^e$-modules $B e_{(b,j)} \otimes e_{(a,i)} B$, hence lies in $\per(B^e)$.
Thus $B \in \per(B^e)$, so $B$ is smooth.

(2) Let $M$ be any dg left $L$-module. Denote by $\mathcal{G}$ the finite set
of homogeneous quiver generators of $L$ over $S$. We use the small diagonal
resolution for a tensor dg category (see Keller \cite[\S3]{Kel11}). Consider
the multiplication kernel $K_\mu := \ker(L \otimes_S L \to L)$, which is free
as a graded
$L$-$L$-bimodule on the symbols $\delta x := x \otimes 1 - 1 \otimes x$ for
$x \in \mathcal{G}$, where $\delta x$ has degree $\deg(x)$ and differential
$d(\delta x) = \delta(d_L x)$, with $\delta$ extended to a degree-$0$
derivation on $L$ by $\delta(uv) = \delta(u)v + u\delta(v)$. Tensoring with $M$
over $L$ yields the short exact sequence of dg left $L$-modules
\[
  0 \longrightarrow K_\mu \otimes_L M
  \xrightarrow{\ \iota\ } L \otimes_S M
  \longrightarrow M \longrightarrow 0,
\]
where $\iota(a \otimes \delta x \otimes m) = ax \otimes m - a \otimes xm$. We
define dg $B$-submodules $F_\bullet(K_\mu \otimes_L M) \subseteq j(K_\mu \otimes_L M)$
and $F_\bullet(L \otimes_S M) \subseteq j(L \otimes_S M)$ by setting at vertex
$(b,h)$ ($h \in \{0,1,2\}$)
\begin{align*}
  F_h(L \otimes_S M)_b &:= \bigoplus_{a \in Q_0} L_{\le h}(a,b) \otimes M_a,\\
  F_h(K_\mu \otimes_L M)_b &:= \bigoplus_{x \in \mathcal{G}}
    L_{\le h - \wt(x)}(t(x),b) \otimes \delta x \otimes M_{s(x)},
\end{align*}
where $s(x), t(x) \in Q_0$ denote the source and target of $x$. Since $d_L$
decreases weight and, for any word $y_r \cdots y_1$ in $d_L(x)$ of weight
$\wt(x) - 1$, each term $(a y_r \cdots y_{s+1}) \otimes \delta y_s \otimes
(y_{s-1}\cdots y_1 m)$ in $a \cdot \delta(d_L x) \otimes m$ satisfies
$\wt(a y_r \cdots y_{s+1}) + \wt(y_s) \le \wt(a) + \wt(x) - 1 < h$ and
$\wt(y_s) < \wt(x)$, both $F_\bullet(L \otimes_S M)$ and
$F_\bullet(K_\mu \otimes_L M)$ are dg left $B$-modules, and $\iota$ restricts
to a morphism between them.

At every vertex $(b,h)$, the sequence
\[
  0 \longrightarrow F_h(K_\mu \otimes_L M)_b
  \xrightarrow{\ \iota\ } F_h(L \otimes_S M)_b
  \longrightarrow M_b \longrightarrow 0
\]
is exact: surjectivity follows from $e_b \otimes m \mapsto m$, every word
$w = u x$ of weight at most $h$ satisfies
$w \otimes m - u \otimes xm = \iota(u \otimes \delta x \otimes m)$ so
induction on word length gives $\ker = \im(\iota)$, and $\iota$ is injective
because in any nonzero element of $F_h(K_\mu \otimes_L M)_b$ the terms $ax \otimes m$
of maximal word length in $a$ are linearly independent by uniqueness of the
last generator in the free graded path algebra $L$.

As a dg left $B$-module, $F_\bullet(L \otimes_S M) \cong \bigoplus_{a \in Q_0}
P_{a,0} \otimes M_a$, which is K-projective over $B$ since every complex of
$k$-vector spaces is K-projective over $k$. Filtering
$F_\bullet(K_\mu \otimes_L M)$ by $\wt(x) \le r$ ($r = 0,1,2$) yields a
three-step dg $B$-module filtration whose subquotients are
$\bigoplus_{\wt(x) = r} P_{t(x),r} \otimes (M_{s(x)}[r])$, because every term in
$d(\delta x)$ has $\wt(y_s) < \wt(x)$. Thus $F_\bullet(K_\mu \otimes_L M)$ is
also K-projective over $B$. Thus
$\Cone(\iota \colon F_\bullet(K_\mu \otimes_L M) \to F_\bullet(L \otimes_S M))$
is a K-projective resolution of $jM$ over $B$. Applying $L \otimes_B -$ sends
each $P_{a,r}$ to $L e_a$ and restores
$\Cone(\iota \colon K_\mu \otimes_L M \to L \otimes_S M) \xrightarrow{\sim} M$.
Therefore the counit $\pi(jM) \to M$ is a quasi-isomorphism.

(3) For any $M \in \D(B)$, we have
$\RHom_B(K_{a,i}, M) \simeq \Fib(M_{(a,i)} \xrightarrow{\lambda_{a,i}^*} M_{(a,i+1)})$.
Thus $M \in \{K_{a,i}\}^\perp$ if and only if every link map
$M_{(a,i)} \to M_{(a,i+1)}$ is a quasi-isomorphism. Clearly
$\im(j) \subseteq \{K_{a,i}\}^\perp$. Conversely, let
$M \in \{K_{a,i}\}^\perp$. First suppose that $M$ is concentrated in
cohomology degree $0$, so $M \in \Mod(H^0 B)$. Then the link maps identify
$M_{(a,0)} \cong M_{(a,1)} \cong M_{(a,2)} =: N_a$ for each $a \in Q_0$. Since
the links commute with all degree-$0$ arrows in $B$, the actions of degree-$0$
arrows on the three layers agree on $N = \bigoplus_a N_a$. Moreover, for
$i < j$ we have $H^0(B((a,i),(b,j))) = H^0(L_{\le j-i}(a,b)) = e_b A e_a$
because $L_{\le 1}$ contains all degree-$-1$ generators of $L$, so every
relation in $d_L(L^{-1})$ vanishes on $N$. Thus $N \in \Mod(A)$ and
$M \simeq j(N)$ in $\D(B)$.

For an arbitrary $M \in \{K_{a,i}\}^\perp$, each cohomology module $H^n(M)$
still has invertible link maps and therefore belongs to $\im(j)$. Because $j$
is fully faithful and preserves arbitrary direct sums and products (acting
vertexwise by repetition on the three layers), the essential image $\im(j)$ is
closed under distinguished triangles, arbitrary direct sums, and arbitrary
direct products in $\D(B)$. Using the standard $t$-structure on $\D(B)$ (which
exists because $B$ is connective), finite truncation triangles show that every
bounded complex with cohomology in $\im(j)$ belongs to $\im(j)$. For any
bounded-above complex $X$ with cohomology in $\im(j)$, the canonical map
$X \to \holim_n \tau_{\ge -n} X$ is a quasi-isomorphism because cohomology
stabilizes degreewise and countable products are exact on complexes of
$k$-vector spaces, hence $X \in \im(j)$. Finally, for our arbitrary $M$, we
have $M \simeq \hocolim_n \tau_{\le n} M$ with each $\tau_{\le n} M$ bounded
above, thus in $\im(j)$, which implies $M \in \im(j)$. Applying
Lemma~\ref{lem:roofs}(1) to $\pi \dashv j$ with $\Ecal = \{K_{a,i}\}$ gives
$\ker(\pi) \cap \per(B) = \thick(P)$.

(4) For all $a,b \in Q_0$ and $h \in \{0,1,2\}$, $i \in \{0,1\}$, we have
\[
  \RHom_B(P_{b,h}, K_{a,i})
  \simeq \Cone\bigl(B((a,i+1),(b,h)) \hookrightarrow B((a,i),(b,h))\bigr)
  \simeq L_{\le h-i}(a,b) / L_{\le h-i-1}(a,b),
\]
which equals $e_b L^{-(h-i)} e_a$ if $h \ge i$ and $0$ if $h < i$, hence is
concentrated in cohomology degree $i - h$.
Now let $h\in\{0,1\}$. Applying $\RHom_B(-, K_{a,i})$ to
$P_{b,h+1} \to P_{b,h} \to K_{b,h} \to P_{b,h+1}[1]$ yields the distinguished
triangle
\begin{multline*}
  \RHom_B(P_{b,h+1}, K_{a,i})[-1]
  \longrightarrow \RHom_B(K_{b,h}, K_{a,i})\\
  \longrightarrow \RHom_B(P_{b,h}, K_{a,i})
  \longrightarrow \RHom_B(P_{b,h+1}, K_{a,i}).
\end{multline*}
The first term has cohomology only in degree $(i - (h+1)) + 1 = i - h$, and the
third term has cohomology only in degree $i - h$. Therefore
$\RHom_B(K_{b,h}, K_{a,i})$ has cohomology concentrated in degree $i - h$, which
implies that $\RHom_B(K_{b,h}[h], K_{a,i}[i]) \simeq
\RHom_B(K_{b,h}, K_{a,i})[i-h]$ has cohomology concentrated in degree $0$. Thus
$\Hom_{\D(B)}(P, P[n]) = 0$ for all $n \neq 0$.
\end{proof}

\subsection{Matrix diagrams and the second localization}

To show that the composite localization $g\pi \dashv jf$ also has a compactly
generated kernel, we first characterize $K$-matrix diagrams by finitely many
injections and surjections, and then realize each condition by a compact
three-term twisted complex over $B$.

Recall from Setting~\ref{set:window}(3) the five-level matrix category $K$ on
$Q_0$ with levels $\{p\} < \{o\} < Q_{\mathrm{line}} < \{q\} < \{t\}$. Call a
vertex $v \in Q_0 \setminus \{p,t\}$ a \emph{middle vertex}. For any left
$K$-module $X \in \Mod(K)$, we define the following $k$-linear maps built from
arrows of $K$:
\begin{itemize}
\item For each $i \in Q_0$, let $J_i \colon X_p \to X_t$ be the matrix unit
from label $i$ at $p$ to the common coordinate of label $i$ at $t$, and put
$J := \sum_{i \in Q_0} J_i \colon X_p \to X_t$. Let $J' \colon X_p \to X_t$ be
the matrix unit from label $t$ at $p$ to the extra coordinate of label $t$ at
$t$.
\item For each middle vertex $v$ and each $h \in \{1,\dots,z_v\}$, let
$c_{v,h} \colon X_p \to X_v$ be the sum over all labels $i \in Q_0$ of the
matrix units from label $i$ at $p$ to common coordinate $h$ of label $i$ at
$v$, and let $c_{v,\star} \colon X_p \to X_v$ be the matrix unit from label $v$
at $p$ to the extra coordinate of label $v$ at $v$.
\item For each middle vertex $v$ and each $h \in \{1,\dots,z_v\}$, let
$d_{v,h} \colon X_v \to X_t$ be the sum over all labels $i \in Q_0$ of the
matrix units from common coordinate $h$ of label $i$ at $v$ to the common
coordinate of label $i$ at $t$, and let $d_{v,\star} \colon X_v \to X_t$ be the
matrix unit from the extra coordinate of label $v$ at $v$ to the common
coordinate of label $v$ at $t$.
\end{itemize}

\begin{lemma}\label{lem:K-recognition}
In Setting~\ref{set:window}, an arbitrary left $K$-module $X \in \Mod(K)$ is
isomorphic to a matrix diagram $V \otimes_S U$ for some left $S$-module $U$ if
and only if the following two conditions hold:
\begin{enumerate}
\item the row $(J, J') \colon X_p^2 \to X_t$ is surjective, and for every
middle vertex $v$, the row
\[
  (c_{v,1}, \dots, c_{v,z_v}, c_{v,\star}) \colon X_p^{z_v+1} \longrightarrow X_v
\]
is surjective;
\item for every middle vertex $v$, the column
\[
  (d_{v,1}, \dots, d_{v,z_v}, d_{v,\star})^{\mathrm{tr}}
  \colon X_v \longrightarrow X_t^{z_v+1}
\]
is injective, and the map
\begin{equation}\label{eq:phi-inj}
  \Psi \colon X_p^2 \longrightarrow X_t^2,
  \qquad
  (x,y) \longmapsto \bigl(Jx + J'y,\; (J - J_t)y\bigr)
\end{equation}
is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
Necessity holds directly on each label summand $U_i$ of a matrix diagram
$V \otimes_S U$: on label $i \neq t$, the map $\Psi$ acts as the identity on
$U_i^2$. On label $t$, it acts by $(x,y) \mapsto ((x,y), 0) \in
(U_t \oplus U_t) \oplus (U_t \oplus U_t)$.

Conversely, suppose that (1) and (2) hold for $X \in \Mod(K)$. First, if
$x \in X_p$ satisfies $Jx = 0$, then $\Psi(x,0) = (0,0)$, hence $x = 0$ by
injectivity of $\Psi$. Thus $J$ is injective.

Next, for each label $i \in Q_0$, let $e_{o,i} \colon X_p \to X_o$ be the
individual matrix unit from label $i$ at $p$ to the single common coordinate
($z_o = 1$) of label $i$ at $o$. Since $(c_{o,1}, c_{o,\star}) \colon X_p^2 \to X_o$
is surjective over the field $k$, it admits a $k$-linear section, giving linear
maps $\pi_i, \sigma_i \colon X_p \to X_p$ such that
$e_{o,i} = c_{o,1} \pi_i + c_{o,\star} \sigma_i$. Postcomposing with $d_{o,1}$,
with the individual unit $d_{o,1,\ell} \colon X_o \to X_t$ from common label
$\ell$ at $o$ to common label $\ell$ at $t$, and with the individual unit
$d'_{o,1,t} \colon X_o \to X_t$ from common label $t$ at $o$ to extra label $t$
at $t$, the product relations of $K$ give
\[
  J \pi_i = J_i,
  \qquad
  J_\ell \pi_i = \delta_{\ell i} J_\ell,
  \qquad
  J' \pi_i = \delta_{t i} J'.
\]
Since $J(\sum_i \pi_i) = \sum_i J_i = J$ and
$J(\pi_\ell \pi_i) = J_\ell \pi_i = \delta_{\ell i} J_i = \delta_{\ell i} J \pi_i$,
injectivity of $J$ implies that $\sum_i \pi_i = \id_{X_p}$ and
$\pi_\ell \pi_i = \delta_{\ell i} \pi_i$. Put $U_i := \im(\pi_i) \subseteq X_p$,
so $X_p = \bigoplus_{i \in Q_0} U_i$. Note that $J_\ell$ vanishes on $U_j$ for
$j \neq \ell$ and agrees with $J$ on $U_\ell$, and $J'$ vanishes on $U_j$ for
$j \neq t$.

For $X_t$, since $J'$ vanishes on $\bigoplus_{j \neq t} U_j$, condition~(1)
shows that $(J, J'|_{U_t}) \colon X_p \oplus U_t \to X_t$ is surjective. If
$x \in X_p$ and $y \in U_t$ satisfy $Jx + J'y = 0$, then $(J - J_t)y = 0$, so
$\Psi(x,y) = (0,0)$ and thus $x = 0$ and $y = 0$ by condition~(2). Thus
$(J, J'|_{U_t}) \colon X_p \oplus U_t \xrightarrow{\sim} X_t$ is an isomorphism.

For any middle vertex $v$, the product relations of $K$ give
$d_{v,h} c_{v,\ell} = \delta_{h\ell} J$, $d_{v,h} c_{v,\star} = 0$,
$d_{v,\star} c_{v,\ell} = 0$, and $d_{v,\star} c_{v,\star} = J_v$. If
$y \in U_j$ with $j \neq v$, then $d_{v,h} c_{v,\star} y = 0$ for all $h$ and
$d_{v,\star} c_{v,\star} y = J_v y = 0$, so $c_{v,\star} y = 0$ by column
injectivity in condition~(2). Thus
$(c_{v,1}, \dots, c_{v,z_v}, c_{v,\star}|_{U_v}) \colon X_p^{z_v} \oplus U_v \to X_v$
is surjective by condition~(1). If
$\sum_h c_{v,h} x_h + c_{v,\star} y = 0$ with $x_h \in X_p$ and $y \in U_v$,
applying $d_{v,h}$ yields $J x_h = 0$ (hence $x_h = 0$) and applying
$d_{v,\star}$ yields $J_v y = J y = 0$ (hence $y = 0$). Therefore
$X_v \cong X_p^{z_v} \oplus U_v = V_v \otimes_S U$.

Finally, every individual matrix unit $u \colon X_v \to X_w$ ($v < w$ in level
order) has its prescribed matrix in these identifications: we already know this
for $v = p, w = t$, and in the remaining cases it follows immediately by
precomposing with the surjective row of $c$'s at $v$ (if $v \neq p$) and
postcomposing with the injective column of $d$'s at $w$ (if $w \neq t$), since
every resulting product in $K$ is either $0$, $J_i$, or $J'$.
\end{proof}

Now we convert each of the finitely many injection and surjection conditions of
Lemma~\ref{lem:K-recognition} into a compact object of $\D(B)$.

\begin{proposition}\label{prop:second-localization}
In Setting~\ref{set:window} and Construction~\ref{con:three-layer}, there
exists a finite set $\Ecal_2 \subseteq \per(B)$ such that the essential image
of $jf \colon \D(L) \to \D(B)$ equals $\Ecal_2^\perp$.
\end{proposition}

\begin{proof}
Include all link cones $K_{a,i}$ ($a \in Q_0$, $i \in \{0,1\}$) in $\Ecal_2$.
For each surjection test $\sigma \colon S \to T$ in Lemma~\ref{lem:K-recognition}(1)
and each injection test $\iota \colon S \to T$ in Lemma~\ref{lem:K-recognition}(2),
where $S$ and $T$ are finite formal direct sums of vertices of $Q_0$, we
construct a three-term sequence
\begin{equation}\label{eq:three-term-K}
  D_0 \xrightarrow{\ \alpha\ } D_1 \xrightarrow{\ \beta\ } D_2
\end{equation}
of finite formal direct sums of vertices of $Q_0$ and matrices $\alpha,\beta$
of morphisms in $K$ such that:
\begin{enumerate}
\item $\beta \alpha = 0$ in $K$;
\item on every matrix diagram $X = V \otimes_S U$, the sequence
$0 \to X(D_0) \xrightarrow{\alpha} X(D_1) \xrightarrow{\beta} X(D_2) \to 0$ is
short exact;
\item for a surjection test $\sigma \colon S \to T$, we have decompositions
$D_0 = S \oplus D_0^{\mathrm{rest}}$ and $D_1 = T \oplus D_1^{\mathrm{rest}}$
in which $\alpha$ has block form $\bigl(\begin{smallmatrix} \sigma & 0 \\ \alpha_1 & \alpha_2 \end{smallmatrix}\bigr)$
and $\beta$ has block form $(0, \beta_2)$; for an injection test
$\iota \colon S \to T$, we have decompositions
$D_1 = S \oplus D_1^{\mathrm{rest}}$ and $D_2 = T \oplus D_2^{\mathrm{rest}}$
in which $\alpha$ has block form $\bigl(\begin{smallmatrix} 0 \\ \alpha_2 \end{smallmatrix}\bigr)$
and $\beta$ has block form $\bigl(\begin{smallmatrix} \iota & \beta_1 \\ 0 & \beta_2 \end{smallmatrix}\bigr)$.
\end{enumerate}

To construct \eqref{eq:three-term-K}, take a sufficiently large positive
integer $m$. Let $D_0$ consist of $15m$ copies of $p$, $3m$ copies of $o$, and
$3m$ copies of $q$; let $D_2$ consist of $10m$ copies of $t$, $3m$ copies of
$o$, and $3m$ copies of $q$; and let $D_1 := D_0 \oplus D_2$. If the test
involves a line vertex $v \in Q_{\mathrm{line}}$, add one copy of $v$ to both
$D_0$ and $D_1$ (keeping $D_1 = D_0 \oplus D_2$). Fix a label $i \in Q_0$, and
for a matrix diagram $X$ with $\dim_k U_i = 1$, let $U_0, W_0$ denote the
dimensions at label $i$ contributed by $p$ in $D_0$ and $t$ in $D_2$,
respectively, and let $C_0, D_0'$ denote the total dimensions at label $i$
contributed by all middle vertices in $D_0$ and $D_2$, respectively. Then
$U_0 = 15m$, $W_0 \in \{10m, 20m\}$, $C_0 \in \{6m, 9m\} + O(1)$, and
$D_0' \in \{6m, 9m\}$, where the $O(1)$ term is independent of $m$. Thus the
six integers
\[
  C_0,\qquad
  D_0' - U_0 + W_0,\qquad
  C_0 + U_0 - W_0,\qquad
  D_0',\qquad
  W_0 - C_0,\qquad
  U_0 - D_0'
\]
all grow at least as $m - O(1)$ and tend to infinity as $m \to \infty$. On
label $i$, the coordinates of $D_0$ consist of $U_0$ at $p$ and $C_0$ at middle
vertices; those of $D_2$ consist of $W_0$ at $t$ and $D_0'$ at middle vertices;
and those of $D_1$ consist of $U_0$ at $p$, $C_0 + D_0'$ at middle vertices,
and $W_0$ at $t$. We match coordinates in $\alpha \colon D_0 \to D_1$ and
$\beta \colon D_1 \to D_2$ using arrows of $K$ as follows:
\begin{itemize}
\item in $\alpha$: match all $C_0$ middle vertex coordinates of $D_0$ into $t$
in $D_1$; match $C_0 + U_0 - W_0$ coordinates of $p$ in $D_0$ into middle
vertices in $D_1$; match the remaining $W_0 - C_0$ coordinates of $p$ in $D_0$
into the remaining $W_0 - C_0$ coordinates of $t$ in $D_1$;
\item in $\beta$: the unmatched coordinates of $D_1$ are precisely the $U_0$
coordinates of $p$ and the $(C_0 + D_0') - (C_0 + U_0 - W_0) = D_0' - U_0 + W_0$
remaining middle vertex coordinates; match all $D_0' - U_0 + W_0$ of these
middle vertex coordinates into $t$ in $D_2$; match $D_0'$ coordinates of $p$ in
$D_1$ into all $D_0'$ middle vertex coordinates of $D_2$; match the remaining
$U_0 - D_0'$ coordinates of $p$ in $D_1$ into the remaining $U_0 - D_0'$
coordinates of $t$ in $D_2$.
\end{itemize}
In every test of Lemma~\ref{lem:K-recognition}, on each fixed label $i$, the
prescribed map $\sigma_i$ (a surjection from copies of $p$ to $t$ or a middle
vertex $v$) or $\iota_i$ (an injection from a middle vertex $v$ or $p^2$ to
copies of $t$) is a coordinate projection or coordinate inclusion on the
standard basis of $K$-matrix units (for $\Psi_i$, on $i \neq t$ it is
$\id_{k^2}$ and on $i = t$ it is the inclusion of the first copy of $t$ into
$t^2$). For $m$ sufficiently large, all six match counts exceed the constant
size of the test. For a surjection test $\sigma \colon S \to T$, we reserve
$S \subseteq D_0$ and $T \subseteq D_1$, use $\sigma_i$ to match a complement
of $\ker(\sigma_i)$ onto $T_i$, match $\ker(\sigma_i)$ into unreserved
coordinates of $D_1^{\mathrm{rest}}$, leave no other arrows entering $T$ in
$\alpha$, and leave no arrows leaving $T$ in $\beta$. For an injection test
$\iota \colon S \to T$, we reserve $S \subseteq D_1$ and $T \subseteq D_2$,
leave no arrows entering $S$ in $\alpha$ (which is automatic when $S = p^2$,
and achieved by keeping $S = v$ among the $D_0' - U_0 + W_0$ unmatched middle
coordinates when $S = v$), use $\iota_i$ to match $S_i$ onto $\im(\iota_i)
\subseteq T_i$, match a coordinate complement of $\im(\iota_i)$ in $T_i$ from
unreserved coordinates of $D_1^{\mathrm{rest}}$, and leave no arrows from $S$
into $D_2^{\mathrm{rest}}$. Since $K$ contains all label-preserving matrix
units between strictly increasing levels, these matchings on each label are
realized by matrices $\alpha, \beta$ in $K$. Because the image coordinates of
$\alpha$ and the support coordinates of $\beta$ in $D_1$ are disjoint on every
label and composition in $K$ agrees with matrix multiplication, we have
$\beta \alpha = 0$ in $K$, and (2) and (3) hold.

Now we lift each sequence \eqref{eq:three-term-K} to a compact dg $B$-module
$T(\alpha,\beta) \in \per(B)$. Place $D_0, D_1, D_2$ on layers $0, 1, 2$ of
$B$, respectively. Since $\alpha$ and $\beta$ lift to degree-$0$ matrices in
$L_{\le 1}$ and their composite $\beta\alpha$ vanishes in $K$ (hence in
$A = H^0(L)$), there exists a matrix $h$ of degree-$-1$ elements in
$L_{\le 2}$ such that $d_L(h) = \beta\alpha$. Passing to representables
$P(D_r, r)$ (where $P(\bigoplus_s v_s, r) := \bigoplus_s P_{v_s, r}$), right
multiplication gives morphisms
\[
  P(D_2, 2) \xrightarrow{\ \beta^*\ } P(D_1, 1) \xrightarrow{\ \alpha^*\ } P(D_0, 0)
\]
and a homotopy $h^* \colon P(D_2, 2) \to P(D_0, 0)$ of degree $-1$.
For a homogeneous element $x$, we have $h^*(x)=(-1)^{|x|}xh$.
Thus
\[
  d(h^*)(x)=d(h^*(x))+h^*(dx)=x\,d_L(h)=x\beta\alpha
  =(\alpha^*\beta^*)(x).
\]
Put $E:=\Cone(\alpha^*)$.
Then the pair $(\beta^*,-h^*)$ defines a closed morphism
$\psi\colon P(D_2,2)[1]\to E$ of degree zero. Put
$T(\alpha,\beta):=\Cone(\psi)\in\per(B)$. We add all these finitely many
objects $T(\alpha,\beta)$ to $\Ecal_2$.

For any dg $B$-module $M \in \D(B)$, the three-step filtration of
$T(\alpha,\beta)$ with quotients $P(D_0, 0)$, $P(D_1, 1)[1]$, $P(D_2, 2)[2]$
induces a three-column filtration on $\RHom_B(T(\alpha,\beta), M)$ whose
spectral sequence has $E_1$-page
\[
  E_1^{0,q} = H^q(M)(D_0, 0)
  \xrightarrow{\ \alpha\ }
  E_1^{1,q} = H^q(M)(D_1, 1)
  \xrightarrow{\ \beta\ }
  E_1^{2,q} = H^q(M)(D_2, 2)
\]
and $E_1^{p,q} = 0$ for $p \notin \{0,1,2\}$. If $M = jf(N)$ for some
$N \in \D(L)$, then $H^q(M) = j(F(H^q(N)))$, so by property~(2) each row on
$E_1$ is short exact, hence $E_2^{p,q} = 0$ for all $p,q$ and therefore
$\RHom_B(T(\alpha,\beta), M) \simeq 0$. Thus $\im(jf) \subseteq \Ecal_2^\perp$.

Conversely, suppose that $M \in \Ecal_2^\perp$. Since $K_{a,i} \in \Ecal_2$,
Proposition~\ref{prop:first-localization}(3) shows that each cohomology module
$H^q(M)$ has the form $j(N_q)$ for some $N_q \in \Mod(A)$. In the spectral
sequence for $\RHom_B(T(\alpha,\beta), M)$, every differential $d_r$ ($r \ge 2$)
changes the column index $p$ by $r \ge 2$, so no differential $d_r$ ($r \ge 2$)
enters or leaves column $p = 1$. Thus $E_\infty^{1,q} = E_2^{1,q}$. Because
$\RHom_B(T(\alpha,\beta), M) \simeq 0$, we obtain
$\ker(\beta) = \im(\alpha)$ on $N_q(D_0) \to N_q(D_1) \to N_q(D_2)$. By the
block isolation property~(3), this implies that $\sigma$ is surjective on $N_q$
(for every $x \in N_q(T)$, $(x,0) \in \ker(\beta) = \im(\alpha)$ gives
$x \in \im(\sigma)$) and that $\iota$ is injective on $N_q$ (for every
$s \in \ker(\iota)$, $(s,0) \in \ker(\beta) = \im(\alpha) \subseteq 0 \oplus
N_q(D_1^{\mathrm{rest}})$ gives $s = 0$). By Lemma~\ref{lem:K-recognition} and
Setting~\ref{set:window}(3), each $N_q$ belongs to the essential image of $F$,
so each $H^q(M) = j(N_q)$ belongs to the essential image of $jf$. Since $jf$ is
fully faithful and preserves arbitrary direct sums and products (acting
vertexwise by $V_v \otimes_S -$ repeated on three layers), the same truncation
argument as in the proof of Proposition~\ref{prop:first-localization}(3) shows
that $M \in \im(jf)$.
\end{proof}

\subsection{Lifting the adjunction}\label{subsec:lift-adjunction}

By Propositions~\ref{prop:first-localization} and~\ref{prop:second-localization},
we can apply Lemma~\ref{lem:roofs} to both $\pi\dashv j$ and $g\pi\dashv jf$.
Since the substitution on $L$ preserves weights, we can apply it on
each layer of $B$. Thus we obtain an adjunction $G_1\dashv F_1$
with $F_1j=jf$. However, we also need the counit to be an isomorphism
on $\im(j)$. By using roofs, we construct morphisms of bimodules
and take their cones successively to obtain the desired adjunction
$G\dashv F_0$.
Compare the lifting of finite diagrams in OpenAI \cite[\S3]{OAI26}
and Tang \cite{Tan26f}.

For this purpose, we need a filtration of an object of $\thick(Q)$
by shifts of direct summands of $Q$ for a presilting object $Q$
with finite-dimensional endomorphism algebra. For the Krull--Schmidt case, compare
Aihara and Iyama \cite[Lemma~2.22 and Propositions~2.23--2.24]{AI12}. The
splitting step below follows the proof of Iyama and Yoshino
\cite[Proposition~2.1(1)]{IY08}, using projective covers over the
finite-dimensional endomorphism algebra of $Q$.

\begin{lemma}\label{lem:retract-removal}
Let $\Tcal$ be an idempotent-complete $k$-linear triangulated category, and let
$Q \in \Tcal$ be an object such that $\End_\Tcal(Q)$ is finite-dimensional over
$k$ and $\Hom_\Tcal(Q, Q[i]) = 0$ for all $i > 0$. Then every object of
$\thick(Q)$ is a finite successive extension of shifts of indecomposable direct
summands of $Q$.
\end{lemma}

\begin{proof}
For integers $a \le b$, we define $\Tcal[a,b] \subseteq \Tcal$ inductively as
the full subcategory consisting of objects $X$ admitting a finite filtration by
distinguished triangles whose factors lie in
$\add(Q)[a], \add(Q)[a+1], \dots, \add(Q)[b]$ in this order, with the earlier
factor mapping into the extension (so $\Tcal[a,a] = \add(Q)[a]$, and
$X \in \Tcal[a,b]$ for $a < b$ if there exists a distinguished triangle
$A \to X \to X' \to A[1]$ with $A \in \add(Q)[a]$ and $X' \in \Tcal[a+1,b]$).
Put $\Tcal' := \bigcup_{a \le b} \Tcal[a,b]$.

First, we show that $\Tcal'$ is a triangulated subcategory of $\Tcal$. Clearly
$\Tcal'$ is closed under shifts and contains $Q$. To see that $\Tcal'$ is
closed under extensions, observe that for any $A_0, B_0 \in \add(Q)$ and any
integers $i < j$, every triangle $B_0[j] \to E \to A_0[i] \to B_0[j+1]$ splits
because $\Hom_\Tcal(A_0[i], B_0[j+1]) = \Hom_\Tcal(A_0, B_0[j - i + 1]) = 0$.
Applying the octahedral axiom repeatedly to reorder any inverted adjacent pair
shows that every extension of an object in $\Tcal[a_1, b_1]$ by an object in
$\Tcal[a_2, b_2]$ belongs to $\Tcal[\min(a_1, a_2), \max(b_1, b_2)]$. Thus
$\Tcal'$ is triangulated.

Next, we show that $\Tcal[a,b]$ is closed under direct summands by induction on
$b - a \ge 0$. The base case $a = b$ holds because $\add(Q)[a]$ is closed under
direct summands. Suppose that $b > a$ and let $X = Y \oplus Z \in \Tcal[a,b]$.
Take a distinguished triangle $A \xrightarrow{f} X \to X' \to A[1]$ with
$A \in \add(Q)[a]$ and $X' \in \Tcal[a+1,b]$. For every $j \ge a + 1$, we have
$\Hom_\Tcal(Q[a], Q[j]) = \Hom_\Tcal(Q, Q[j-a]) = 0$, hence
$\Hom_\Tcal(Q[a], X') = 0$. Applying $\Hom_\Tcal(Q[a], -)$ to the triangle
shows that $f_* \colon \Hom_\Tcal(Q[a], A) \to \Hom_\Tcal(Q[a], X)$ is a
surjection of finitely generated right modules over the finite-dimensional
$k$-algebra $\Lambda_Q := \End_\Tcal(Q)$. Since $\Lambda_Q$ is Artinian,
$\Hom_\Tcal(Q[a], X)$ has a projective cover, so $f_*$ decomposes as the direct
sum of a projective cover and the zero map on a projective summand. By the
Yoneda equivalence $\Hom_\Tcal(Q[a], -) \colon \add(Q)[a] \xrightarrow{\sim}
\proj(\Lambda_Q^\op)$, this decomposition lifts to a decomposition
$A = A_{\min} \oplus A_0$ such that $f|_{A_0} = 0$ and
$f_{\min} := f|_{A_{\min}}$ corresponds to the projective cover of
$\Hom_\Tcal(Q[a], X)$. Because $X = Y \oplus Z$, the projective cover of
$\Hom_\Tcal(Q[a], X) = \Hom_\Tcal(Q[a], Y) \oplus \Hom_\Tcal(Q[a], Z)$ is the
direct sum of the projective covers of the two summands. Lifting back by Yoneda
gives a decomposition $A_{\min} = A_Y \oplus A_Z$ and morphisms
$f_Y \colon A_Y \to Y$, $f_Z \colon A_Z \to Z$ such that
$f = f_Y \oplus f_Z \oplus 0$. Therefore,
\[
  X' \simeq \Cone(f) \simeq \Cone(f_Y) \oplus \Cone(f_Z) \oplus A_0[1].
\]
Thus $\Cone(f_Y)$ is a direct summand of $X' \in \Tcal[a+1,b]$. By the
induction hypothesis, $\Cone(f_Y) \in \Tcal[a+1,b]$, and the distinguished
triangle $A_Y \xrightarrow{f_Y} Y \to \Cone(f_Y) \to A_Y[1]$ shows that
$Y \in \Tcal[a,b]$.

Therefore $\Tcal'$ is thick and contains $Q$, hence $\Tcal' = \thick(Q)$. Since
$\End_\Tcal(Q)$ is finite-dimensional and $\Tcal$ is idempotent-complete, every
object of $\add(Q)$ is a finite direct sum of indecomposable direct summands of
$Q$, which completes the proof.
\end{proof}

Now we are ready to prove Theorem~\ref{thm:window}.

\begin{proof}[Proof of Theorem~\ref{thm:window}]
Let $U := {}_L L_B$ and $V := P_L^\vee \otimesL_L U$ be the $L$-$B$-bimodules
representing $\pi = U \otimesL_B -$ and $g\pi = V \otimesL_B -$, respectively.
As left $L$-modules, both $U = \bigoplus_{(a,i)} L e_a$ and
$V = \bigoplus_{(a,i)} P_L^\vee e_a$ are finite direct sums of representables
$L e_v$ (hence perfect). Put
\[
  U^* := \RHom_L(U, L), \qquad V^* := \RHom_L(V, L),
\]
which are $B$-$L$-bimodules representing the right adjoints $j \simeq U^* \otimesL_L -$
and $jf \simeq V^* \otimesL_L -$. Since both $j$ and $jf$ are fully faithful,
their counits give quasi-isomorphisms
\begin{equation}\label{eq:window-counits}
  U \otimesL_B U^* \xrightarrow{\ \sim\ } L,
  \qquad
  V \otimesL_B V^* \xrightarrow{\ \sim\ } L
\end{equation}
in $\D(L^e)$. Define the functor
\[
  \Phi := - \otimesL_B V^* \colon \per(B^\op) \longrightarrow \per(L^\op).
\]
We divide the construction into three steps.

\medskip
\noindent\textbf{Step 1: The roof property and image of $\Phi$.}
For every $X \in \per(B)$, writing $X^\vee := \RHom_B(X, B) \in \per(B^\op)$
and $Y^\vee := \RHom_L(Y, L) \in \per(L^\op)$ for $Y \in \per(L)$, we have a
natural quasi-isomorphism $(g\pi(X))^\vee \simeq \Phi(X^\vee)$: indeed, both
sides are exact in $X$ and at $X = P_{a,i} = B e_{(a,i)}$ they both equal
$e_{(a,i)} V^* = \RHom_L(V e_{(a,i)}, L)$. By
Proposition~\ref{prop:second-localization} and Lemma~\ref{lem:roofs}(2) applied
to $g\pi \dashv jf$, every morphism $g\pi(Y) \to g\pi(X)$ with
$X,Y \in \per(B)$ is represented by a roof $Y \xleftarrow{s} Y' \to X$ in
$\per(B)$ with $g\pi(s)$ invertible. Dualizing via $(-)^\vee$, every morphism
$\Phi(R) \to \Phi(S)$ with $R,S \in \per(B^\op)$ is represented by a cospan
$R \xrightarrow{a} Z \xleftarrow{t} S$ in $\per(B^\op)$ with $\Phi(t)$
invertible. Forming the homotopy pullback $R' := \Fib(R \oplus S \to Z)$ in
$\per(B^\op)$ yields a roof $R \xleftarrow{t'} R' \xrightarrow{a'} S$ with
$\Cone(t') \simeq \Cone(t)$ (so $\Phi(t')$ is invertible) and
$\Phi(a') \circ \Phi(t')^{-1} = \Phi(t)^{-1} \circ \Phi(a)$.

In particular, the essential image of $\Phi$ is closed under cones and shifts.
In fact, for a morphism $\gamma\colon\Phi(R)\to\Phi(S)$ represented by
$R\xleftarrow{t'}R'\xrightarrow{a'}S$ with $\Phi(t')$ invertible, we have
\[
 \Cone(\gamma)\simeq\Cone(\Phi(a'))\simeq\Phi(\Cone(a')).
\]
Now we consider the right representables $e_{(v,0)}B$.
Since $V e_{(v,0)}=g(L e_v)\cong\bigoplus_{i\in Q_0}(L e_i)^{\oplus(T_0)_{v,i}}$,
by duality we have
\[
  \Phi(e_{(v,0)} B) \cong \bigoplus_{i \in Q_0} (e_i L)^{\oplus (T_0)_{v,i}}.
\]
Putting $\Sigma := \bigoplus_{i \in Q_0} e_i L$, we have
$\Phi(e_{(p,0)} B) \cong \Sigma$ and
$\Phi(e_{(v,0)} B) \cong \Sigma^{\oplus z_v} \oplus e_v L$ for every
$v \neq p$. Taking cones of the split inclusions
$\Sigma^{\oplus z_v} \hookrightarrow \Sigma^{\oplus z_v} \oplus e_v L$ shows
that $e_v L \in \im(\Phi)$ for every $v \neq p$, and taking the cone of the
split inclusion $\bigoplus_{v \neq p} e_v L \hookrightarrow \Sigma$ shows that
$e_p L \in \im(\Phi)$ as well. Thus $e_i L[n] \in \im(\Phi)$ for every
$i \in Q_0$ and every $n \in \mathbb{Z}$.

\medskip
\noindent\textbf{Step 2: Initial bimodule and iterative correction.}
Because the dg matrix substitution on $L$ sends every generator of degree $-r$
to a matrix of elements of degree $-r$, it preserves the weight filtration
$L_{\le d}$ and therefore defines a dg matrix substitution $F_1$ on $\D(B)$
acting identically on each layer, with $F_1 j = j f$. Its left adjoint
$G_1 = X \otimesL_B -$ sends each representable $P_{v,i}$ to
$\bigoplus_u P_{u,i}^{\oplus (T_0)_{v,u}}$, so its $B$-$B$-bimodule $X$ has
finite-dimensional total cohomology, hence belongs to $\per(B^e)$ by
Lemma~\ref{lem:smooth-proper-basics}(1).

To compare the bimodules representing $\pi G_1$ and $g\pi$, we
consider dg modules with a right $B$-action commuting with the left
action. Since each substitution acts on the left by the same matrices
on all three layers, the equality $F_1j=jf$ holds for the functors
\[
  \D(L\otimes B^\op)\longrightarrow\D(B^e)
\]
as well. Here $j$ is restriction on the left, and the right $B$-action
on a direct sum of vertex spaces is componentwise.
By the tensor-$\Hom$ adjunction with this right action, the functors
\[
 U\otimesL_B X\otimesL_B -,\qquad V\otimesL_B -
 \colon\D(B^e)\longrightarrow\D(L\otimes B^\op)
\]
are left adjoint to $F_1j$ and $jf$, respectively.
Thus by evaluating the natural isomorphism between these left
adjoints at the regular $B$-$B$-bimodule $B$, we obtain an isomorphism
\[
 U\otimesL_B X\xrightarrow{\sim} V\quad\text{in }\D(L\otimes B^\op).
\]

For any $X \in \per(B^e)$ equipped with an isomorphism
$\theta \colon U \otimesL_B X \xrightarrow{\sim} V$, let
$\alpha \colon X \otimesL_B V^* \to U^*$ in $\D(B \otimes L^\op)$ be the
morphism adjoint under $\pi_1 \dashv j_1$ (acting on the left $B$-factor via
$U \otimesL_B -$ and $U^* \otimesL_L -$) to the composite
\[
  U \otimesL_B X \otimesL_B V^*
  \xrightarrow{\ \theta \otimes \id\ } V \otimesL_B V^*
  \xrightarrow{\ \sim\ } L
\]
from \eqref{eq:window-counits}, and form the distinguished triangle in
$\D(B \otimes L^\op)$:
\begin{equation}\label{eq:error-tri}
  N \longrightarrow X \otimesL_B V^* \xrightarrow{\ \alpha\ } U^*
  \longrightarrow N[1].
\end{equation}
By the triangle identity of $\pi_1 \dashv j_1$, applying $U \otimesL_B -$ to
$\alpha$ and composing with $U \otimesL_B U^* \xrightarrow{\sim} L$ gives the
isomorphism $U \otimesL_B X \otimesL_B V^* \xrightarrow{\sim} L$, so
$U \otimesL_B \alpha$ is an isomorphism, hence $U \otimesL_B N \simeq 0$.

Since $B$ is smooth, any $B$-$L$-bimodule $M$ such that $e_{(a,i)} M \in \per(L^\op)$
for every $(a,i)$ belongs to $\per(B \otimes L^\op)$ (by tensoring the finite
projective $B^e$-resolution of $B$ with $M$). This holds for $U^*$ (since
$e_{(a,i)} U^* = e_a L$) and for $X \otimesL_B V^*$ (since $X \in \per(B^e)$
and $e_{(a,i)} V^*$ is a finite sum of $e_v L$). Thus $N \in \per(B \otimes L^\op)$.
For any $M \in \D(B \otimes L^\op)$, we have
$\RHom_{B \otimes L^\op}(P \boxtimes L_L, M) \simeq \RHom_B(P, M)$, so
$(P \boxtimes L_L)^\perp$ consists precisely of the $B$-$L$-bimodules whose
underlying left $B$-module lies in $P^\perp = \im(j)$, which is precisely
$\im(j_1)$ (since the unit $M \to j_1 \pi_1 M$ is detected on the underlying
left $B$-module). Applying Lemma~\ref{lem:roofs}(1) to $\pi_1 \dashv j_1$ with
$\Ecal = \{P \boxtimes L_L\}$ shows that
$N \in \thick(P \boxtimes L_L) \subseteq \per(B \otimes L^\op)$.

Put $Q := P \boxtimes L_L \in \per(B \otimes L^\op)$. By
Proposition~\ref{prop:first-localization}(4) and connectivity of $L$, we have
\[
  \RHom_{B \otimes L^\op}(Q, Q)
  \simeq \RHom_B(P, P) \otimes L,
\]
which has zero cohomology in positive degrees and finite-dimensional $H^0$
equal to $\End_{\D(B)}(P) \otimes A$. Let $P = \bigoplus_a P_a$ be a
decomposition of $P$ into indecomposable objects in the Krull--Schmidt category
$\per(B)$. Since $e_i A e_i = k$ for every $i \in Q_0$, each summand
$P_a \boxtimes e_i L$ has local endomorphism ring
$\End_{\D(B)}(P_a) \otimes k \cong \End_{\D(B)}(P_a)$, so the indecomposable
direct summands of $Q$ are precisely $P_a \boxtimes e_i L$. By
Lemma~\ref{lem:retract-removal}, $N$ admits a finite filtration of length
$r \ge 0$ by distinguished triangles whose factors are shifts
$P_a \boxtimes e_i L[n]$.

If $r > 0$, let $P_a \boxtimes e_i L[n] \to N$ be the first term of the
filtration, with cone $N'$ having filtration length $r - 1$. By Step~1, there
exists $R \in \per(B^\op)$ with $\Phi(R) \simeq e_i L[n]$. Since
$P_a \in \per(B)$, the composite
$P_a \boxtimes \Phi(R) \to N \to X \otimesL_B V^*$ corresponds by adjunction to
a morphism in $\per(L^\op)$:
\[
  \Phi(R) \longrightarrow \RHom_B(P_a, X \otimesL_B V^*)
  \simeq \RHom_B(P_a, X) \otimesL_B V^*
  = \Phi\bigl(\RHom_B(P_a, X)\bigr).
\]
Note that $\RHom_B(P_a, X) \in \per(B^\op)$ because $P_a \in \per(B)$ and
$X \in \per(B^e)$. By Step~1, this morphism is represented by a roof
$R \xleftarrow{s} R' \xrightarrow{\beta} \RHom_B(P_a, X)$ in $\per(B^\op)$ with
$\Phi(s)$ invertible. Let $\tilde{\beta} \colon P_a \boxtimes R' \to X$ be the
adjoint morphism in $\per(B^e)$, and put
$X' := \Cone(\tilde{\beta}) \in \per(B^e)$. Since $U \otimesL_B P_a = \pi(P_a) \simeq 0$,
we have $U \otimesL_B (P_a \boxtimes R') \simeq 0$, so the map $X \to X'$
induces an isomorphism $U \otimesL_B X \xrightarrow{\sim} U \otimesL_B X'$,
giving an isomorphism $\theta' \colon U \otimesL_B X' \xrightarrow{\sim} V$.
Moreover,
\begin{align*}
  \RHom_{B \otimes L^\op}(P_a \boxtimes \Phi(R'), U^*)
  &= \RHom_{B \otimes L^\op}(P_a \boxtimes \Phi(R'), j_1(L))\\
  &\simeq \RHom_{L^e}((U \otimesL_B P_a) \boxtimes \Phi(R'), L)
   \simeq 0,
\end{align*}
so $\alpha \colon X \otimesL_B V^* \to U^*$ extends uniquely to a morphism
$\alpha' \colon X' \otimesL_B V^* \to U^*$. By uniqueness, $\alpha'$ is the
morphism adjoint to $U \otimesL_B X' \otimesL_B V^* \xrightarrow{\theta' \otimes \id}
V \otimesL_B V^* \xrightarrow{\sim} L$. By the octahedral axiom applied to
$P_a \boxtimes \Phi(R') \xrightarrow{\sim} P_a \boxtimes \Phi(R) \to N \to
X \otimesL_B V^*$, the fibre of $\alpha'$ is isomorphic to $N'$, which has
filtration length $r - 1$. Repeating this step $r$ times yields
$X \in \per(B^e)$ with $U \otimesL_B X \simeq V$ and with
$\alpha \colon X \otimesL_B V^* \xrightarrow{\sim} U^*$ an isomorphism.

\medskip
\noindent\textbf{Step 3: Verification of Setting~\ref{set:criterion}.}
Put $G := X \otimesL_B -$ and let $F_0 := \RHom_B(X, -)$ be its right adjoint.
Since $B$ is smooth and proper and $X \in \per(B^e)$, both $G$ and $F_0$
preserve $\per(B)$ and have perfect bimodule graphs (with $F_0$ represented by
$\RHom_B(X, B) \in \per(B^e)$). By Proposition~\ref{prop:first-localization}(1)
and (4), $B$ is smooth proper, ${}_B B$ is a silting generator of $\per(B)$,
and $P$ is tilting (hence presilting) in $\Kcal = \thick(P)$.

We verify conditions~(1)--(3) of Setting~\ref{set:criterion} for
$\Rcal = \Kcal^\perp$ in $\per(B)$:
\begin{enumerate}
\item Clearly $\Kcal \subseteq {}^\perp\Rcal$. Conversely, let
$M \in \per(B) \setminus \Kcal$. By Proposition~\ref{prop:first-localization}(3),
$\pi(M) \neq 0$ in $\per(L)$. Since $L$ is connective and degreewise
finite-dimensional, the cohomology of $\pi(M)$ is bounded above and
finite-dimensional in each degree.
Let $n$ be the largest integer with $H^n(\pi(M)) \neq 0$. Then $H^n(\pi(M))$ is
a nonzero finite-dimensional $A$-module and thus admits a surjection onto some
simple $A$-module $S_i$. Using the truncation $\pi(M) \to H^n(\pi(M))[-n]$, we
obtain a nonzero morphism $\pi(M) \to S_i[-n]$ in $\D(L)$, hence
$\Hom_{\D(B)}(M, j(S_i)[-n]) \cong \Hom_{\D(L)}(\pi(M), S_i[-n]) \neq 0$.
Because $j(S_i)$ has total cohomology dimension $3$ over $k$, we have
$j(S_i) \in \per(B) \cap \im(j) = \Rcal$ by Lemma~\ref{lem:smooth-proper-basics}(1)
and Proposition~\ref{prop:first-localization}(3). Thus $M \notin {}^\perp\Rcal$,
proving $\Kcal = {}^\perp\Rcal$.
\item Since $U \otimesL_B X \simeq V$, we have $\pi G \simeq g\pi$, hence
taking right adjoints yields $F_0 j \simeq j f$. For any $Y \in \Rcal$, we have
$Y \simeq j(\pi Y)$ by Proposition~\ref{prop:first-localization}(2)--(3), so
$F_0(Y) \simeq F_0 j(\pi Y) \simeq j(f \pi Y) \in \im(j) \cap \per(B) = \Rcal$.
Thus $F_0(\Rcal) \subseteq \Rcal$. Moreover, $j(S_p) \in \Rcal$ does not lie in
$F_0(\Rcal)$: if $j(S_p) \simeq F_0(Y) \simeq j(f \pi Y)$, applying $\pi$ gives
$S_p \simeq f(\pi Y)$ in $\D(L)$, hence $S_p \cong F(H^0(\pi Y))$,
contradicting that every nonzero module in $\im(F)$ is supported at every
vertex of $Q_0$.
\item Let $\varepsilon \colon G F_0 \to \id_{\D(B)}$ be the counit of
$G \dashv F_0$, and let $\eta_\pi, \varepsilon_\pi$ be the unit and counit of
$\pi \dashv j$. The counit of the composite adjunction
$(\pi G) \dashv (F_0 j)$ is $\varepsilon_{\pi G} = \varepsilon_\pi \circ \pi(\varepsilon j)$,
whose adjunct under $\pi \dashv j$ is
$j(\varepsilon_\pi) \circ j\pi(\varepsilon j) \circ \eta_\pi(G F_0 j)
= j(\varepsilon_\pi) \circ \eta_\pi(j) \circ (\varepsilon j) = \varepsilon j$
by the triangle identity of $\pi \dashv j$. Under the conjugate identification
$\pi G \simeq g\pi$ and $F_0 j \simeq jf$, the counit $\varepsilon_{\pi G}$
corresponds to $U \otimesL_B X \otimesL_B V^* \simeq V \otimesL_B V^* \xrightarrow{\sim} L$,
so its adjunct $\varepsilon j \colon G F_0 j \to j$ is represented by
$\alpha \colon X \otimesL_B V^* \to U^*$. Since $\alpha$ is an isomorphism,
$\varepsilon_Y \colon G F_0 Y \to Y$ is an isomorphism for every
$Y \in \im(j)$, and in particular for every $Y \in \Rcal$.
\end{enumerate}
\end{proof}

\subsection{Reduction of the main theorem to the construction of a dg algebra}

By Theorems~\ref{thm:criterion} and~\ref{thm:window}, it suffices to
prove the following existence theorem.

\begin{theorem}\label{thm:existence}
Let $k$ be an arbitrary field. Then there exist a smooth connective
dg $k$-algebra $L$ and a dg matrix substitution inducing a fully
faithful endofunctor $f$ of $\D(L)$ satisfying all the conditions of
Setting~\ref{set:window}. Moreover, $A=H^0(L)$ is a finite-dimensional
directed algebra on seventeen vertices, and no simple $A$-module
belongs to the essential image of $f$.
\end{theorem}

We prove Theorem~\ref{thm:existence} in Subsection~\ref{subsec:main}.
First, we study how to lift an exact endofunctor of $\Mod(A)$ given by
a matrix substitution to a fully faithful endofunctor of $\D(L)$
for some $L$ with $H^0(L)=A$.
Then we construct the algebra $A$ and the substitution.

\section{Lifting a matrix substitution to a dg algebra}\label{sec:diagonal}

Let $A$ be a finite-dimensional algebra given by a quiver with relations.
To prove Theorem~\ref{thm:existence}, we start with a matrix substitution
on $A$. First, we adjoin a generator of degree $-1$ for each relation
and lift the substitution to the resulting dg algebra $R_1$.
In this section, we show that under suitable assumptions the obstruction
to full faithfulness is a projective $A$-$A$-bimodule in homological
degree two. In Section~\ref{sec:extra-degrees}, we adjoin further
generators to $R_1$ to obtain a fully faithful endofunctor.

\subsection{Full faithfulness and the diagonal bimodule}

Let $T$ be a connective dg algebra. To show that a right adjoint on
$\D(T)$ is fully faithful, it suffices to show that the counit is an
isomorphism. For an adjunction given by bimodules, we will check this
after applying $H^0(T)\otimesL_T(-)\otimesL_T H^0(T)$ to the morphism
of bimodules inducing the counit.

For a connective dg $k$-algebra $T$, we put $H_i(T):=H^{-i}(T)$ for
$i\ge 0$ and $A:=H_0(T)$. Since the inclusion $\tau_{\le 0}T\to T$
is a quasi-isomorphism of dg algebras, we may assume that $T^i=0$ for $i>0$.
Then we have a morphism of dg algebras $T\to A$ given by the canonical
surjection in degree zero. Put $\Delta_T:=A\otimesL_T A\in\D(A^e)$.
We first recall the bounded-above derived Nakayama reduction and the
low-degree cohomology of
$\Delta_T$.

\begin{lemma}\label{lem:connective-reduction}
Let $T$ be a connective dg $k$-algebra with $A = H_0(T)$. Then the following
hold.
\begin{enumerate}
\item As $A$-$A$-bimodules, $H_0(\Delta_T) \cong A$, $H_1(\Delta_T) = 0$, and
$H_2(\Delta_T) \cong H_1(T)$.
\item A morphism $\varphi \colon M \to N$ of bounded-above dg $T$-$T$-bimodules
(that is, $H^n(M) = H^n(N) = 0$ for $n \gg 0$) is a quasi-isomorphism if and
only if $A \otimesL_T \varphi \otimesL_T A$ is a quasi-isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
Since restriction along $T\to A$ is $t$-exact, its left adjoint
$A\otimesL_T-$ is right $t$-exact. Let $X$ be a dg left $T$-module
with $H^n(X)=0$ for $n>m$. Then we have
$H^n(A \otimesL_T X) = 0$ for all $n > m$ and
$H^m(A \otimesL_T X) \cong A \otimes_A H^m(X) = H^m(X)$. Indeed, applying
$A \otimesL_T -$ to the truncation triangle
$\tau_{< m} X \to X \to H^m(X)[-m] \to (\tau_{< m} X)[1]$ yields
$H^m(A \otimesL_T \tau_{< m} X) = H^{m+1}(A \otimesL_T \tau_{< m} X) = 0$,
hence $H^m(A \otimesL_T X) \cong H^0(A \otimesL_T H^m(X)) = H^m(X)$. When $X$ is
a bounded-above dg $T$-$T$-bimodule, the truncation triangle lives in
$\D(T^e)$, so the isomorphism $H^m(A \otimesL_T X) \cong H^m(X)$ holds in
$\Mod(A^e)$ (since $H^0(A \otimes T^\op) = A^e$). The symmetric statement holds
for $- \otimesL_T A$ on right dg $T$-modules.

(1) Consider the distinguished triangle of $T$-$T$-bimodules
\[
  F \longrightarrow T \longrightarrow A \longrightarrow F[1],
\]
where $F := \Fib(T \to A) \simeq \tau_{\le -1} T$ has cohomology in degrees
$\le -1$ and $H^{-1}(F) = H_1(T)$. Applying $A \otimesL_T -$ yields a
distinguished triangle in $\D(A \otimes T^\op)$:
\[
  A \otimesL_T F \longrightarrow A \longrightarrow \Delta_T
  \longrightarrow (A \otimesL_T F)[1].
\]
By the observation above, $A \otimesL_T F$ has cohomology in degrees $\le -1$
and $H^{-1}(A \otimesL_T F) \cong H^{-1}(F) = H_1(T)$ in $\Mod(A^e)$. Thus
$(A \otimesL_T F)[1]$ has cohomology in degrees $\le -2$ and
$H^{-2}((A \otimesL_T F)[1]) \cong H_1(T)$ in $\Mod(A^e)$. Since the right
$T$-action on every cohomology group of an object in $\D(A \otimes T^\op)$
factors through $H^0(T) = A$, the long exact sequence in cohomology yields
$H^0(\Delta_T) \cong A$, $H^{-1}(\Delta_T) = 0$, and
$H^{-2}(\Delta_T) \cong H_1(T)$ as $A$-$A$-bimodules.

(2) Necessity is immediate. Conversely, suppose that
$A \otimesL_T \varphi \otimesL_T A$ is a quasi-isomorphism, and put
$C := \Cone(\varphi)$. Then $C$ is a bounded-above $T$-$T$-bimodule with
$A \otimesL_T C \otimesL_T A \simeq 0$. If $C \not\simeq 0$, let $m$ be the
largest integer with $H^m(C) \neq 0$. Applying $A \otimesL_T -$ and then
$- \otimesL_T A$ preserves the top cohomology group $H^m(C)$, giving
$H^m(A \otimesL_T C \otimesL_T A) \cong H^m(C) \neq 0$, which is a
contradiction. Therefore $C \simeq 0$, hence $\varphi$ is a quasi-isomorphism.
\end{proof}

Now let $T$ be a free graded path algebra over a finite product of vertex
fields $S = \prod_{v \in Q_0} k e_v$, on a finite set $\mathcal{G}$ of
homogeneous generators in degrees $\le 0$, equipped with a differential $d_T$
that is strictly triangular with respect to degree (so $d_T$ maps generators of
degree $-r$ into the subalgebra generated in degrees $> -r$). For $a,b \in Q_0$,
we denote by
\[
  [a,b] := A e_b \otimes e_a A
\]
the projective $A^e$-module associated to a generator from $a$ to $b$. Suppose
that we are given a dg matrix substitution on $T$ with nonnegative integer
multiplicity matrix $T_0$ (rows indexed by new vertices, columns by old
vertices), sending each vertex $v$ to an unshifted direct sum of copies of old
vertices prescribed by row $v$ of $T_0$, and each generator $x \colon a \to b$
to a matrix $(\varphi(x)_{\beta,\alpha})$ of elements of $T$ of the same degree
$\deg(x)$. Let $P_T$ be the resulting $T$-$T$-bimodule, which as a right
$T$-module has $e_v P_T = \bigoplus_\alpha p_{v,\alpha} e_{i(\alpha)} T$ (with
$T_0$ giving the multiplicities of the labels $i(\alpha)$), and on which $T$
acts on the left by $x \cdot p_{a,\alpha} = \sum_\beta p_{b,\beta} \varphi(x)_{\beta,\alpha}$.
Let $P_T^\vee := \Hom_{T^\op}(P_T, T)$ be its right-$T$-dual, with dual left
basis $p^*_{v,\alpha} \in P_T^\vee e_v$ satisfying
$p^*_{b,\beta} \cdot x = \sum_\alpha \varphi(x)_{\beta,\alpha} p^*_{a,\alpha}$.
Put $P := P_T \otimes_T A$ and $P^\vee := A \otimes_T P_T^\vee \cong
\Hom_{A^\op}(P, A)$. Since $P$ and $P^\vee$ are concentrated in degree $0$,
their actions of $T$ factor through $A = H_0(T)$. For any $A^e$-module $M$, we
define
\[
  \Gamma(M) := P^\vee \otimes_A M \otimes_A P.
\]
For a projective $A^e$-module $B = \bigoplus_{a,b} [a,b]^{\oplus E_{a,b}}$ with
count matrix $E = (E_{a,b})$ (rows = input $a$, columns = output $b$), we have
$\Gamma([a,b]) = P^\vee e_b \otimes e_a P \cong \bigoplus_{i,j}
[i,j]^{\oplus (T_0)_{a,i}(T_0)_{b,j}}$, so the count matrix of $\Gamma(B)$ is
$T_0^{\mathrm{tr}} E T_0$.

\begin{proposition}\label{prop:cell-comparison}
Let $T$ and $P_T$ be as above, with $A = H_0(T)$. Then the following hold.
\begin{enumerate}
\item The dg algebra $T$ is smooth, and $\Delta_T = A \otimesL_T A$ is
represented by a complex of projective $A^e$-modules with terms
\[
 \mathcal{Q}_0=\bigoplus_{v\in Q_0}[v,v],\qquad
 \mathcal{Q}_{r+1}=\bigoplus_{\substack{x\in\mathcal G\\\deg(x)=-r}}[s(x),t(x)]
 \quad(r\ge 0)
\]
in homological degrees $0$ and $r+1$, respectively. The differential $\mathcal{Q}_1\to \mathcal{Q}_0$
sends the generator $\delta x$ of $[s(x),t(x)]$ to
$\bar{x} \otimes e_{s(x)} - e_{t(x)} \otimes \bar{x}$ and the differential
$\mathcal{Q}_{r+1} \to \mathcal{Q}_r$ ($r \ge 1$) sends $\delta x$ to the reduced derivation
$\overline{\delta(d_T x)}$ (with signs determined by the cone convention).
\item Under the identification
$A \otimesL_T (P_T^\vee \otimesL_T P_T) \otimesL_T A \simeq \Gamma(\Delta_T)$,
the reduced counit $\Gamma(\Delta_T) \to \Delta_T$ is represented by the chain
map sending $p^*_{v,\alpha} \otimes p_{v,\beta} \mapsto \delta_{\alpha\beta}
(e_{i(\alpha)} \otimes e_{i(\alpha)})$ on $\Gamma(\mathcal{Q}_0) \to \mathcal{Q}_0$ and
$p^*_{b,\beta} \otimes \delta x \otimes p_{a,\alpha} \mapsto
\overline{\delta(\varphi(x)_{\beta,\alpha})}$ on $\Gamma(\mathcal{Q}_{r+1}) \to \mathcal{Q}_{r+1}$.
\item If $\Gamma(\Delta_T) \to \Delta_T$ is a quasi-isomorphism, then the
functor $P_T \otimes_T - \colon \D(T) \to \D(T)$ is fully faithful.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) As in the proof of Proposition~\ref{prop:first-localization}(2), we use the
small diagonal resolution of Keller \cite[\S3]{Kel11}: the multiplication
kernel $K_\mu := \ker(T \otimes_S T \to T)$ is free as a graded
$T$-$T$-bimodule on the symbols $\delta x := x \otimes 1 - 1 \otimes x$
($x \in \mathcal{G}$) of degree $\deg(x)$, with differential
$d(\delta x) = \delta(d_T x)$, where $\delta$ is the degree-$0$ derivation
$\delta(uv) = \delta(u)v + u\delta(v)$. Filtering $\mathcal{G}$ by $-\deg(x)$
gives a finite semi-free filtration of $K_\mu$, so
$\widetilde{T} := \Cone(K_\mu \hookrightarrow T \otimes_S T)$ is a finite cell
resolution of $T$ in $\D(T^e)$. Thus $T \in \per(T^e)$, so $T$ is smooth.
Applying $A \otimes_T (-) \otimes_T A$ to $\widetilde{T}$ yields the stated
complex $\Delta_T$ (changing signs on successive terms if desired so that
$\mathcal{Q}_1 \to \mathcal{Q}_0$ is the endpoint difference and $\mathcal{Q}_{r+1} \to \mathcal{Q}_r$ is the reduced
derivative $\overline{\delta(d_T x)}$).

(2) Using the middle resolution $\widetilde{T} \xrightarrow{\sim} T$, we have
$P_T^\vee \otimesL_T P_T \simeq P_T^\vee \otimes_T \widetilde{T} \otimes_T P_T$.
Define a $T$-$T$-bimodule chain map
$\Phi \colon P_T^\vee \otimes_T \widetilde{T} \otimes_T P_T \to \widetilde{T}$
by setting
\[
  \Phi(p^*_{v,\alpha} \otimes p_{v,\beta})
  := \delta_{\alpha\beta}(e_{i(\alpha)} \otimes e_{i(\alpha)})
  \quad\text{on } P_T^\vee \otimes_S P_T,
\]
and
\[
  \Phi(p^*_{b,\beta} \otimes \delta x \otimes p_{a,\alpha})
  := \delta\bigl(\varphi(x)_{\beta,\alpha}\bigr)
  \quad\text{on } P_T^\vee \otimes_T K_\mu \otimes_T P_T.
\]
We verify that $\Phi$ is a chain map lifting the evaluation counit
$\ev \colon P_T^\vee \otimes_T P_T \to T$. First, on $P_T^\vee \otimes_S P_T$,
composing $\Phi$ with multiplication $T \otimes_S T \to T$ gives
$\delta_{\alpha\beta} e_{i(\alpha)} = \ev(p^*_{v,\alpha}, p_{v,\beta})$.
Second, $\Phi$ commutes with the cone inclusion $K_\mu \hookrightarrow T \otimes_S T$:
for a generator $x \colon a \to b$,
\begin{align*}
  \Phi\bigl(p^*_{b,\beta} \otimes (x \otimes 1 - 1 \otimes x) \otimes p_{a,\alpha}\bigr)
  &= \sum_{\alpha'} \varphi(x)_{\beta,\alpha'} \Phi(p^*_{a,\alpha'} \otimes p_{a,\alpha})
   - \sum_{\beta'} \Phi(p^*_{b,\beta} \otimes p_{b,\beta'}) \varphi(x)_{\beta',\alpha}\\
  &= \varphi(x)_{\beta,\alpha} \otimes e_{i(\alpha)}
   - e_{i(\beta)} \otimes \varphi(x)_{\beta,\alpha}
  = \delta\bigl(\varphi(x)_{\beta,\alpha}\bigr).
\end{align*}
Third, extending $\Phi(p^*_{b,\beta} \otimes \delta w \otimes p_{a,\alpha}) =
\delta(\varphi(w)_{\beta,\alpha})$ to arbitrary words $w$ holds by induction on
word length using the derivation rule $\delta(yz) = (\delta y)z + y(\delta z)$,
hence $\Phi$ commutes with $d_T$ because
$d(\delta(\varphi(x)_{\beta,\alpha})) = \delta(d_T \varphi(x)_{\beta,\alpha})
= \delta(\varphi(d_T x)_{\beta,\alpha})$. Applying
$A \otimes_T (-) \otimes_T A$ to $\Phi$ gives the stated chain map
$\Gamma(\Delta_T) \to \Delta_T$.

(3) Since $T$ is connective and $P_T, P_T^\vee$ are finite direct sums of
unshifted vertex projectives on their outer sides, both $P_T^\vee \otimesL_T P_T$
and $T$ are bounded-above dg $T$-$T$-bimodules. If $\Gamma(\Delta_T) \to \Delta_T$
is a quasi-isomorphism, then Lemma~\ref{lem:connective-reduction}(2) implies
that the counit $P_T^\vee \otimesL_T P_T \to T$ is a quasi-isomorphism in
$\D(T^e)$. Thus the counit $(P_T^\vee \otimesL_T -) \circ (P_T \otimes_T -)
\to \id_{\D(T)}$ is an isomorphism, so $P_T \otimes_T -$ is fully faithful.
\end{proof}

\subsection{Quivers with relations and matrix substitutions}

We apply Proposition~\ref{prop:cell-comparison} to a presentation of $A$.
We divide the relations into two classes. The structural equations
hold after substitution for any representation of the quiver.
We use the remaining equations to check whether the original
representation satisfies all the relations.

\begin{construction}\label{con:presentation}
Let $C$ be the free path algebra of a finite acyclic quiver $\mathsf{Q}$ over $k$.
We denote the sets of vertices and arrows by $Q_0$ and $Q_1$, respectively.
Fix a finite list of displayed relations $\{f_r \colon s(r) \to t(r)\}$, each
lying in the two-sided ideal of $C$ generated by the arrows (so
$e_v A e_v = k$ for every $v \in Q_0$ in the quotient $A$ below), and
partitioned into \emph{structural equations} and \emph{tests}. Denote by $A'$
the quotient of $C$ by the structural equations and by $A$ the quotient of $C$
by all relations (structural equations and tests).
Let $R_1$ be the dg $k$-algebra obtained from $C$ by adjoining one degree-$-1$
generator $r \colon s(r) \to t(r)$ with $d(r) = f_r$ for each displayed
relation $f_r$. Then $H^0(R_1)=A$.
\end{construction}

Suppose that we have a dg matrix substitution on $R_1$ sending the
symbols of the structural equations to zero and those of the tests
to matrices of linear combinations of relation symbols. For example, if one entry of the
image of a test symbol is $r_1-r_2$, then the corresponding entry of
the image of the test is $f_{r_1}-f_{r_2}$.
We will use the same linear combinations for maps between vertex spaces.

\subsection{Assignments and identities among relations}

In the complex of Proposition~\ref{prop:cell-comparison}(1) for $R_1$,
we have one projective summand for each relation in degree two.
For left $A$-modules $X,Y$, a morphism of $A^e$-modules from
this term to $\Hom_k(X,Y)$ amounts to the following data.

\begin{definition}\label{def:assignment}
In Construction~\ref{con:presentation}, let $X,Y$ be left $A$-modules.
A \emph{raw assignment} at $(X,Y)$ assigns to each
displayed relation $f_r \colon s(r) \to t(r)$ a $k$-linear map
$\psi_r \colon X_{s(r)} \to Y_{t(r)}$. It extends to formal multiples $u f_r v$
by $Y(u) \psi_r X(v)$. Varying each arrow $\alpha \colon a \to b$ in $Q_1$ by a
linear map $\eta_\alpha \colon X_a \to Y_b$ gives a raw assignment by the
product rule. We call such raw assignments
\emph{arrow variations}. For example, for $f_r=\beta\alpha-\gamma$,
the corresponding map is
\[
  Y(\beta)\eta_\alpha+\eta_\beta X(\alpha)-\eta_\gamma.
\]

An \emph{identity} among the relations is a cycle of degree $-1$
in $R_1$, that is, an element $z=\sum_j u_j r_j v_j$ such that
\[
  d(z)=\sum_j u_j f_{r_j}v_j=0\quad\text{in }C.
\]
We say that a raw assignment $\psi$ \emph{respects} $z$ if
$\sum_j Y(u_j)\psi_{r_j}X(v_j)=0$.
\end{definition}

Note that every arrow variation respects every identity.
In fact, by the product rule, the terms obtained by differentiating
$u_j$ or $v_j$ are zero since $X(f_{r_j})=Y(f_{r_j})=0$.
Thus the sum in Definition~\ref{def:assignment} is the derivative of
$\sum_j u_j f_{r_j}v_j=0$.

We use the following hypotheses throughout the rest of this section
and in Section~\ref{sec:extra-degrees}.

\begin{setting}\label{set:free-relations}
In Construction~\ref{con:presentation}, assume that we are given a
matrix substitution into $C$ with positive multiplicity matrix $T_0$ inducing
an exact functor $F' \colon \modu(C) \to \modu(A')$ and restricting to
$F \colon \modu(A) \to \modu(A)$ such that:
\begin{enumerate}
\item $F' \colon \modu(C) \to \modu(A')$ is fully faithful and induces
isomorphisms
\[
 \Ext^1_C(X,Y)\xrightarrow{\sim}\Ext^1_{A'}(F'X,F'Y)
 \qquad (X,Y\in\modu(C)).
\]
\item for $X \in \modu(C)$, the module $F'X$ satisfies all tests (that is,
lies in $\modu(A)$) if and only if $X$ lies in $\modu(A)$.
\end{enumerate}
Assume further that the matrix substitution lifts to $R_1$ by
sending every structural symbol $r$ to the zero matrix and every test symbol
$r$ to a matrix of old relation symbols (with scalar coefficients) commuting
with $d$. For a raw assignment $\psi$ at $(X,Y)$, we obtain a raw
assignment at $(FX,FY)$ by replacing each relation symbol $r$ in
these matrices by $\psi_r$.
Assume that this map on raw assignments is injective for
$X={}_A A$ and $Y=D(A_A)$.
\end{setting}

\subsection{The obstruction in degree two}

We apply Proposition~\ref{prop:cell-comparison} to the lift on $R_1$.
Since $R_1$ has generators only in degrees $0$ and $-1$, we only have
to consider three terms.

In Setting~\ref{set:free-relations}, the complex $\Delta_{R_1}$ of
Proposition~\ref{prop:cell-comparison}(1) is concentrated in homological
degrees $2, 1, 0$:
\[
  \mathcal{Q}_2 \longrightarrow \mathcal{Q}_1 \longrightarrow \mathcal{Q}_0,
\]
corresponding to relations, arrows, and vertices, respectively. Put
\[
  V := \ker(\mathcal{Q}_2 \to \mathcal{Q}_1) = H_2(\Delta_{R_1}) \cong H_1(R_1),
  \qquad
  V' := \ker(\Gamma \mathcal{Q}_2 \to \Gamma \mathcal{Q}_1),
\]
and let $m \colon V' \to V$ be the $A^e$-module morphism induced by the
comparison $\Gamma(\Delta_{R_1}) \to \Delta_{R_1}$ of
Proposition~\ref{prop:cell-comparison}(2). For a degree-$-1$ cycle
$z = \sum_j u_j r_j v_j \in R_1^{-1}$, its class in $H_1(R_1) \cong V$ is
precisely $\overline{\delta(z)} = \sum_j \bar{u}_j (\delta r_j) \bar{v}_j \in V \subseteq \mathcal{Q}_2$
(since terms differentiating $u_j$ or $v_j$ vanish on reduction to $A$, and in
the connecting isomorphism of Lemma~\ref{lem:connective-reduction}(1) the lift
of $\delta z$ with one side reduced has endpoint difference $z \otimes 1$ or
$-1 \otimes z$). In particular, every identity among the relations defines a
class in $V$. For any $A^e$-subbimodule $J \subseteq V \subseteq \mathcal{Q}_2$, the
composite $\Gamma J \to \Gamma \mathcal{Q}_2 \to \Gamma \mathcal{Q}_1$ vanishes by functoriality of
$\Gamma$, so $\Gamma J \to \Gamma \mathcal{Q}_2$ lands in $V'$. We define
\[
  \mathcal{I}(J) := \im(\Gamma J \to V') \subseteq V'.
\]
We will show that $m$ is a split epimorphism with projective kernel
$U$. Thus the comparison is a quasi-isomorphism if and only if $U=0$.
To construct a lift even if $U\ne 0$, we will use a subbimodule
$J\subseteq V$ satisfying $\mathcal{I}(J)=U\oplus J$.

\begin{theorem}\label{thm:diagonal-splitting}
In Setting~\ref{set:free-relations}, the following hold.
\begin{enumerate}
\item The comparison $\Gamma(\Delta_{R_1}) \to \Delta_{R_1}$ induces
isomorphisms on $H_0$ and $H_1$, and $m \colon V' \to V$ is surjective.
Moreover, $U := \ker(m)$ is a projective $A^e$-module, its inclusion
$U \hookrightarrow \Gamma \mathcal{Q}_2$ splits, we have a splitting $V' = U \oplus V$
with $m = \pr_V$, and the count matrix of $U$ is
\[
  \operatorname{counts}(U) = T_0^{\mathrm{tr}} E_1 T_0 - E_1,
  \qquad
  E_1 := \operatorname{counts}(\mathcal{Q}_0 - \mathcal{Q}_1 + \mathcal{Q}_2).
\]
\item Let $J_0 \subseteq V$ be the $A^e$-subbimodule generated by a finite list
of identities. Suppose that at $X = {}_A A$ and $Y = D(A_A)$, every raw
assignment at $(FX, FY)$ respecting this list of identities agrees modulo arrow
variations with the substitution of a raw assignment at $(X,Y)$ respecting the
same list. Then the ascending chain of $A^e$-subbimodules defined by
$J_{n+1} := m(\mathcal{I}(J_n))$ ($n \ge 0$) stabilizes at an $A^e$-subbimodule
$J \subseteq V$ satisfying
\[
  \mathcal{I}(J) = U \oplus J.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
First note that $F \colon \modu(A) \to \modu(A)$ is exact, fully faithful, and
has extension-closed image: indeed, any short exact sequence
$0 \to FY \to E \to FX \to 0$ in $\modu(A)$ may be viewed in $\modu(A')$, where
Setting~\ref{set:free-relations}(1) implies that $E \cong F' M$ for an
extension $0 \to Y \to M \to X \to 0$ in $\modu(C)$.
Since $E\in\modu(A)$, we have $M\in\modu(A)$ by Setting~\ref{set:free-relations}(2). Thus $F$ induces
isomorphisms $\Hom_A(X,Y) \xrightarrow{\sim} \Hom_A(FX,FY)$ and
$\Ext^1_A(X,Y) \xrightarrow{\sim} \Ext^1_A(FX,FY)$ for all $X,Y \in \modu(A)$.

Put $X := {}_A A$ and $Y := D(A_A)$, both viewed as finite-dimensional left
$A$-modules. The $A^e$-module $\Hom_k(X,Y)$ (with $(a \cdot h \cdot b)(x) =
a \cdot h(bx)$) is isomorphic to $D(A^e)$ via
$h \mapsto (a \otimes b^\op \mapsto h(b)(a))$. Therefore applying
$\Hom_{A^e}(-, \Hom_k(X,Y))$ to any $A^e$-module $M$ is naturally isomorphic to
exact $k$-linear duality $D(M)$. For any $A^e$-module $B$, adjunction gives
\begin{align*}
  \Hom_{A^e}\bigl(\Gamma(B),\Hom_k(X,Y)\bigr)
  &=\Hom_{A^e}\bigl(P^\vee\otimes_A B\otimes_A P,\Hom_k(X,Y)\bigr)\\
  &\cong\Hom_{A^e}\bigl(B,\Hom_k(FX,FY)\bigr).
\end{align*}
In particular, $\Hom_{A^e}(\Delta_{R_1}, \Hom_k(X,Y))$ is the cochain complex
\[
  \bigoplus_{v \in Q_0} \Hom_k(X_v, Y_v)
  \xrightarrow{\ d^0\ }
  \bigoplus_{\alpha \in Q_1} \Hom_k(X_{s(\alpha)}, Y_{t(\alpha)})
  \xrightarrow{\ d^1\ }
  \bigoplus_{r} \Hom_k(X_{s(r)}, Y_{t(r)}),
\]
whose $0$-cocycles are $\Hom_A(X,Y)$, whose $H^1$ is $\Ext^1_A(X,Y)$ (derivations
on $A$ modulo inner derivations), and whose $H^2 = \coker(d^1) \cong D(V)$ is
the space of raw assignments at $(X,Y)$ modulo arrow variations. Similarly,
$\Hom_{A^e}(\Gamma(\Delta_{R_1}), \Hom_k(X,Y))$ is the corresponding cochain
complex at $(FX, FY)$ with $H^2 \cong D(V')$, and the dual of the comparison
$\Gamma(\Delta_{R_1}) \to \Delta_{R_1}$ is the cochain map induced by $F$ on
degrees $0$ and $1$ and by the relation substitution on degree $2$.

(1) Since $F$ induces isomorphisms on $\Hom_A(X,Y)$ and $\Ext^1_A(X,Y)$, the
dual comparison is an isomorphism on $H^0$ and $H^1$. We show that it is
injective on $H^2$. Let $\psi$ be a raw assignment at $(X,Y)$ whose substituted
assignment $\tilde{\psi}$ at $(FX, FY)$ is an arrow variation $d^1(\eta)$ for
some $\eta$ on $(FX, FY)$. Because the relation substitution sends every
structural symbol to zero, $\tilde{\psi}$ vanishes on all structural equations.
Thus $\eta$ defines a $1$-cocycle over $A'$, corresponding to an extension in
$\Ext^1_{A'}(FX, FY)$. By Setting~\ref{set:free-relations}(1), this extension
comes from $\Ext^1_C(X,Y)$, so $\eta = F'(\eta_0) + d^0(\varphi)$ for some
arrow variation $\eta_0$ at $(X,Y)$ and some vertex map $\varphi$ at $(FX, FY)$.
Since $FX$ and $FY$ are $A$-modules, $d^1(d^0(\varphi)) = 0$. Because the
relation substitution commutes with $d$, we obtain
$\tilde{\psi} = d^1(\eta) = d^1(F'(\eta_0)) = \widetilde{d^1(\eta_0)}$. By
injectivity on raw assignments, $\psi = d^1(\eta_0)$, so $[\psi] = 0$ in $H^2$.

Dualizing back over $k$, the comparison $\Gamma(\Delta_{R_1}) \to \Delta_{R_1}$
is an isomorphism on $H_0$ and $H_1$ and surjective on $H_2$, that is,
$m \colon V' \to V$ is surjective. Its mapping cone therefore has vanishing
homology in degrees $0, 1, 2$ and homology $U = \ker(m)$ in degree $3$, giving
an exact sequence of $A^e$-modules
\[
  0 \longrightarrow U \longrightarrow \Gamma \mathcal{Q}_2
  \longrightarrow \Gamma \mathcal{Q}_1 \oplus \mathcal{Q}_2
  \longrightarrow \Gamma \mathcal{Q}_0 \oplus \mathcal{Q}_1
  \longrightarrow \mathcal{Q}_0 \longrightarrow 0.
\]
Since the four terms to the right of $U$ are projective $A^e$-modules,
splitting this exact sequence from right to left shows that $U$ is projective
and that $U \hookrightarrow \Gamma \mathcal{Q}_2$ splits. Restricting the retraction
$\Gamma \mathcal{Q}_2 \to U$ to $V' \subseteq \Gamma \mathcal{Q}_2$ yields a splitting
$V' = U \oplus V$ with $m = \pr_V$. Because the quiver is acyclic and
$e_v A e_v = k$ for every $v \in Q_0$, the modules $[a,b] = A e_b \otimes e_a A$
have $\End_{A^e}([a,b]) \cong k$ and form a complete set of pairwise non-isomorphic indecomposable projective $A^e$-modules,
so the Grothendieck group $K_0(\proj(A^e))$ is free abelian on the classes
$[[a,b]]$. Taking the alternating sum in $K_0(\proj(A^e))$ gives
\[
  \operatorname{counts}(U)
  = \operatorname{counts}(\Gamma(\mathcal{Q}_0 - \mathcal{Q}_1 + \mathcal{Q}_2))
    - \operatorname{counts}(\mathcal{Q}_0 - \mathcal{Q}_1 + \mathcal{Q}_2)
  = T_0^{\mathrm{tr}} E_1 T_0 - E_1.
\]

(2) Under the duality $\Hom_{A^e}(-, \Hom_k(X,Y)) \cong D(-)$, a raw assignment
at $(X,Y)$ modulo arrow variations belongs to $D(V/J_0) \subseteq D(V)$ if and
only if it respects the identities generating $J_0$. Similarly, applying
$\Hom_{A^e}(-, \Hom_k(X,Y))$ to
$\Gamma J_0 \twoheadrightarrow \mathcal{I}(J_0) \hookrightarrow V' \hookrightarrow \Gamma \mathcal{Q}_2$
and using $\Hom_{A^e}(\Gamma J_0, \Hom_k(X,Y)) \cong \Hom_{A^e}(J_0, \Hom_k(FX,FY))$
shows that a raw assignment at $(FX, FY)$ modulo arrow variations belongs to
$D(V'/\mathcal{I}(J_0)) \subseteq D(V')$ if and only if it respects the identities
generating $J_0$ at $(FX, FY)$. The hypothesis states precisely that
$D(V'/\mathcal{I}(J_0)) \subseteq m^*(D(V/J_0))$ inside $D(V')$. Taking annihilators in
the finite-dimensional space $V'$ yields
\[
  m^{-1}(J_0) \subseteq \mathcal{I}(J_0).
\]
Now define $J_{n+1} := m(\mathcal{I}(J_n))$ for $n \ge 0$. Since $m$ is surjective, we
have $J_0 = m(m^{-1}(J_0)) \subseteq m(\mathcal{I}(J_0)) = J_1$. By induction and
monotonicity of $\mathcal{I}(-)$, we obtain an ascending chain
$J_0 \subseteq J_1 \subseteq J_2 \subseteq \cdots \subseteq V$. Since $V$ is
finite-dimensional over $k$, there exists $n \ge 0$ such that
$J_{n+1} = J_n =: J$. Then $m(\mathcal{I}(J)) = J$, and moreover
$U = \ker(m) \subseteq m^{-1}(J_0) \subseteq \mathcal{I}(J_0) \subseteq \mathcal{I}(J)$. Under the
splitting $V' = U \oplus V$ with $m = \pr_V$, a subspace of $U \oplus V$
containing $U$ and projecting onto $J$ equals $U \oplus J$. Therefore
$\mathcal{I}(J) = U \oplus J$.
\end{proof}

\section{Construction of the derived endofunctor}\label{sec:extra-degrees}

In this section, we construct a smooth connective dg algebra $L$
with $H^0(L)=A$ and a fully faithful endofunctor of $\D(L)$.
By Theorem~\ref{thm:diagonal-splitting}, the comparison in degree
two for $R_1$ is the projection $U\oplus V\to V$.
We adjoin closed generators of degree $-1$ and then generators of
degree $-2$ to $R_1$. Thus we can change the differential from
degree three to degree two in the complex of
Proposition~\ref{prop:cell-comparison}(1) without changing $H^0(R_1)$.

\subsection{Sufficient conditions on paths}

To prescribe the differential after substitution, we use paths whose
images are matrices with a single nonzero entry.
We also need paths which occur as entries of their own images.
We use these paths in Step~4 of the proof of
Proposition~\ref{prop:two-term-elimination}.

As usual, a \emph{path} in $A$ from $a$ to $b$ means an element of $e_b A e_a$
(thus linear combinations of quiver paths are included). For a path
$r \colon a \to b$ in $A$, we denote by $F(r)$ the matrix of old paths in $A$
representing the action of $r$ under the substitution $F$, where an entry from
old label $i$ to old label $j$ is an element of $e_j A e_i$.

\begin{setting}\label{set:paths}
In Setting~\ref{set:free-relations}, suppose that we have
$V' = U \oplus V$, $m = \pr_V$, $\mathcal{I}(J) = U \oplus J$, and
$\operatorname{counts}(U) = T_0^{\mathrm{tr}} E_1 T_0 - E_1$ as in
Theorem~\ref{thm:diagonal-splitting}. Put $T := T_0$. Assume that the quiver has a
unique minimal vertex $p$, a unique maximal vertex $t$, and a distinguished
vertex $c$ strictly between $p$ and $t$ such that:
\begin{enumerate}
\item the rows of the multiplicity matrix $T$ are
\[
  T_p = \one, \qquad T_v = z_v \one + e_v \quad (v \neq p),
\]
where $\one$ is the all-ones row, $e_v$ is the $v$-th unit row, $z_v \ge 1$ for
all $v$, $z_c \ge 24$, and $z_t = 1$;
\item for every $v > p$ and every coordinate of $V_{v,a}$ on any label
$a \in Q_0$, there is a path $p \to v$ in $A$ whose image under $F$ is the
single scalar matrix unit $1_a$ at that coordinate (with all other entries
zero); symmetrically, for every $v < t$ and every pair of coordinates of
$V_{v,a}$ and $V_{t,a}$ on the same label $a$, there is a path $v \to t$ in $A$
whose image under $F$ is the corresponding single scalar matrix unit $1_a$.
\end{enumerate}

For each old label $a \in Q_0$, the aggregate of the spaces $V_{v,a}$ over all
$v \neq p$ has dimension $n := \sum_{v \neq p} z_v$ if $a = p$ and $n + 1$ if
$a \neq p$. Fix one common coordinate at vertex $c$. For each $a \neq p$,
exchange the original extra coordinate at vertex $a$ with this fixed common
coordinate at vertex $c$, calling the latter the \emph{new extra coordinate}
(physically at $c$ for every $a \neq p$). At $a = p$, retain the original
common coordinates. Thus a single index set $I$ of size $n$ indexes the
resulting \emph{common coordinates} at every old label $a \in Q_0$, where an
index $y \in I$ lies at a physical vertex $v(y,a) \neq p$ (independent of $a$
except for the single exchanged index). For each $y \in I$ and $a \in Q_0$, let
$g_{y,a} \colon p \to v(y,a)$ be the scalar-unit path at coordinate $y$ on
label $a$, and denote by $g_y$ the tuple of paths $((g_y)_j)_{j \neq p}$ with
$(g_y)_j := \sum_{a : v(y,a) = j} g_{y,a} \colon p \to j$. Let
$E \colon p \to c$ be the sum over $a \neq p$ of the scalar-unit paths at the
new extra coordinates (so $F(E)$ is zero on label $p$).

Set aside seven reserved indices of $I$: the original common index at $t$, the
exchanged index (so every coordinate physically at $t$ on any label lies among
these two), and five common indices physically at $c$ on every label, denoted
\[
  x,\quad s_L,\quad s_R,\quad b_L,\quad b_R.
\]
Take sixteen further common indices physically at $c$ on every label, forming a
subset $\Sigma \subseteq I$, and let $I' \subseteq I$ be the set of remaining
indices, assumed nonempty. For a path $f \colon p \to j$ and an index $y \in I$
physically at $c$, we denote by $f[y]$ the matrix for a path $p \to c$ whose
sole nonzero entry is $f$ from old input label $p$ to old output label $j$ at
coordinate $y$, and we extend $f[y]$ linearly to tuples $f = (f_j)_{j \neq p}$
by placing $f_j$ at old output label $j$. Assume further that:
\begin{enumerate}[resume]
\item for every arrow $\alpha \colon a \to b$ in a generating set of $A$, there
exists a path $q_\alpha \colon p \to c$ in $A$ such that $F(q_\alpha)$ has sole
nonzero entry $\alpha$ at coordinate $x$ from old input label $a$ to old output
label $b$;
\item given any scalar $\lambda \in k$ and any tuples $f_y$ ($y \in \Sigma$) in
the $k$-linear span of the paths $g_{z,a}$ ($z \in I$, $a \in Q_0$),
$q_\alpha$, and $E$, there exist paths $l, r \colon p \to c$ in $A$ (taken
independently) such that
\begin{align*}
  F(l) &= l[b_L] + \lambda\bigl(1_p[s_L] - E[b_R]\bigr)
    + \sum_{y \in \Sigma} f_y[y],\\
  F(r) &= r[b_R] + \lambda\bigl(1_p[s_R] - E[b_L]\bigr)
    + \sum_{y \in \Sigma} f_y[y].
\end{align*}
\end{enumerate}
\end{setting}

Under these assumptions, we obtain the following lift.

\begin{theorem}\label{thm:extra-degrees}
In Setting~\ref{set:paths}, there exists a smooth connective dg $k$-algebra $L$
with $H^0(L) = A$, free as a graded path algebra on finitely many generators in
degrees $0, -1, -2$ over the given quiver, together with a dg matrix
substitution on $L$ with multiplicity matrix $T_0$ such that the induced
functor $f = P_L \otimes_L - \colon \D(L) \to \D(L)$ is fully faithful and acts
by $F$ on cohomology.
\end{theorem}

Note that in condition~(4) of Setting~\ref{set:paths}, since $l$ and $r$ appear
linearly with coefficient $1$ on the right-hand sides, it suffices to supply
the case $\lambda = 1$ with all $f_y = 0$, together with the cases $\lambda = 0$
and a single generating path ($g_{z,a}$, $q_\alpha$, or $E$) at a single index
$y \in \Sigma$.

\subsection{A two-term complex of projective bimodules}

Let $H$ and $W$ be the projective $A^e$-modules corresponding to the new
generators in degrees $-1$ and $-2$, respectively.
Then the cycles in degree two of the reduced diagonal complex form
$H\oplus V$. After substitution we have $\Gamma H\oplus U\oplus V$.
Thus we look for a map $W\to H\oplus V$ such that the two resulting
complexes are quasi-isomorphic. We require that the component
$W\to V$ factors through $J$, since $\mathcal{I}(J)=U\oplus J$.

Throughout this and the next subsection, we use matrices of $A^e$-module maps
between direct sums of projective symbols $[a,b] = A e_b \otimes e_a A$ using
\emph{domain rows and codomain columns}: if a basis generator $w$ of $[a,b]$
maps to $\sum \gamma h \delta$ with $h$ a basis generator of $[c,d]$ and
$\gamma \in e_b A e_d$, $\delta \in e_c A e_a$, then composition of maps
multiplies matrices from left to right, multiplying left coefficients in
product order and right coefficients in reverse product order. Applying
$\Gamma$ to $w \mapsto \gamma h \delta$ sends the basis generator
$w_{(\alpha,\beta)} = p^*_{b,\beta} \otimes p_{a,\alpha}$ of $\Gamma([a,b])$ to
\[
  \sum_{\alpha',\beta'} F(\gamma)_{\beta,\beta'}\, h_{(\alpha',\beta')}\,
  F(\delta)_{\alpha',\alpha}.
\]

\begin{proposition}\label{prop:two-term-elimination}
In Setting~\ref{set:paths}, there exist finite direct sums $W$ and $H$ of
projective $A^e$-modules $[a,b]$, $A^e$-module morphisms $D_0 \colon W \to H$
and $\theta \colon W \to J$, and a quasi-isomorphism of two-term complexes of
$A^e$-modules
\[
  \begin{tikzcd}
    \Gamma W \arrow[r, "{(\Gamma D_0,\, \Gamma\theta)}"] \arrow[d, "\phi_W"']
      & \Gamma H \oplus U \oplus V \arrow[d, "\phi_{H,V}"] \\
    W \arrow[r, "{(D_0,\, \theta)}"] & H \oplus V
  \end{tikzcd}
\]
where $\Gamma\theta$ is the composite
$\Gamma W \to \Gamma J \twoheadrightarrow \mathcal{I}(J) = U \oplus J \hookrightarrow U \oplus V$,
and $\phi_{H,V}$ restricts on $U \oplus V$ to $(0, m) \colon U \oplus V \to H \oplus V$.
\end{proposition}

\subsection{The block matrix calculation}

By Theorem~\ref{thm:diagonal-splitting}(1), we have
\[
  \operatorname{counts}(U)=T_0^{\mathrm{tr}} E_1 T_0-E_1.
\]
Thus if the difference of the count matrices of two projective
bimodules is $E_1$, then this difference increases by
$\operatorname{counts}(U)$ after applying $\Gamma$.
We use this equality to cancel $U$ with a direct summand in degree
three. For this, we have to realize an isomorphism between the
corresponding summands by a differential obtained by substitution.
In Step~3, we use the paths $q_\alpha$ to prescribe three blocks
of a Schur complement. In Step~4, we use the paths $l$ and $r$
to prescribe the fourth block. The sixteen indices in $\Sigma$
give $16N$ pairs of coordinates for $N$ copies of the auxiliary
summands. We check at the end of the proof that this suffices for
all sufficiently large $N$.

\begin{proof}[Proof of Proposition~\ref{prop:two-term-elimination}]
Take projective $A^e$-modules $W_0$ and $H_0$ such that
\[
  \operatorname{counts}(W_0) - \operatorname{counts}(H_0) = E_1.
\]
For example, we may take the positive and negative parts of $E_1$
as the count matrices of $W_0$ and $H_0$, respectively.
Let $N$ be a
sufficiently large positive multiple of $16$ and $|I'|$, to be fixed below,
and let $W_+$ and $H_+$ be the direct sums of $N$ copies of
$\bigoplus_{i \neq p} [p,i]$ and $\bigoplus_{j \neq p} [j,p]$, respectively,
with basis generators $w_{i,u}$ ($i \neq p$, $1 \le u \le N$) and $h_{j,v}$
($j \neq p$, $1 \le v \le N$). Put $W := W_0 \oplus W_+$ and
$H := H_0 \oplus H_+$. For two tuples of paths $\gamma = (\gamma_i)_{i \neq p}$
and $\delta = (\delta_j)_{j \neq p}$ with $\gamma_i \colon p \to i$ and
$\delta_j \colon p \to j$, we denote by $\gamma \otimes \delta$ in entry
$(u,v)$ of a map $W_+ \to H_+$ the morphism sending $w_{i,u}$ to
$\sum_{j \neq p} \gamma_i h_{j,v} \delta_j$.

We construct $(D_0, \theta) \colon W_0 \oplus W_+ \to (H_0 \oplus J) \oplus H_+$
in block matrix form
\begin{equation}\label{eq:block-D0}
  \begin{pmatrix}
    0 & A_0 \\
    B_0 & D_+
  \end{pmatrix}
  \colon W_0 \oplus W_+ \longrightarrow (H_0 \oplus J) \oplus H_+.
\end{equation}
We divide the construction into four steps.

\medskip
\noindent\textbf{Step 1: Choice of $A_0$ and $B_0$.}
We denote by $i(\xi)$ the label of a coordinate $\xi$.
Let $w$ be a basis generator of $W_0$ at $[a,b]$.
For each pair of coordinates $(\alpha,\beta)$ at $a,b$, respectively,
we take paths $\gamma\colon p\to b$ and $\delta\colon a\to t$
as in Setting~\ref{set:paths}(2) such that
\[
  F(\gamma)_{\beta,\beta'}=1_{i(\beta)},\qquad
  F(\delta)_{\alpha',\alpha}=1_{i(\alpha)}
\]
for some coordinates $\beta'$ at $p$ and $\alpha'$ at $t$.
Here we take $\gamma=1_p$ if $b=p$ and $\delta=1_t$ if $a=t$.
If $b\ne p$ (resp. $a\ne t$), we take $F(\gamma)$
(resp. $F(\delta)$) to be the indicated single matrix unit.
We define $A_0(w)$ as the sum of the terms $\gamma h_{t,v}\delta$
over all pairs $(\alpha,\beta)$, taking a distinct copy $v$ for
each triple $(w,\alpha,\beta)$.

We show that $A_1:=\Gamma A_0$ is a split monomorphism into the
common columns of $\Gamma H_+$ at $t$.
Consider the copy $v$ taken for $(w,\alpha,\beta)$.
If $b=p$, we have $\beta'=\beta$ since $F(\gamma)$ is the identity.
Similarly, if $a=t$, we have $\alpha'=\alpha$.
In each case, the column $\beta'$ of $F(\gamma)$ and the row
$\alpha'$ of $F(\delta)$ have no other nonzero entries.
Thus the projection onto the summand of this copy indexed by
$(\alpha',\beta')$ is the identity on the summand indexed by
$w_{(\alpha,\beta)}$ after composition with $A_1$ and is zero on
the other summands. Since we took distinct copies $v$, these
projections define a retraction of $A_1$.

Next, take a finite set of generators of $H_0\oplus J$ as an
$A^e$-module, each homogeneous at some $[a,b]$.
For each such generator $z$ at $[a,b]$ and each pair of coordinates
$(\alpha,\beta)$ at $a,b$, we take paths $\gamma\colon b\to t$
and $\delta\colon p\to a$ as in Setting~\ref{set:paths}(2) such that
\[
  F(\gamma)_{\beta',\beta}=1_{i(\beta)},\qquad
  F(\delta)_{\alpha,\alpha'}=1_{i(\alpha)}
\]
for some coordinates $\beta'$ at $t$ and $\alpha'$ at $p$.
As in the construction of $A_0$, we take single matrix units
except that we take $\gamma=1_t$ if $b=t$ and $\delta=1_p$ if $a=p$.
We put $B_0(w_{t,u}):=\gamma z\delta$ for a distinct copy $u$
for each triple $(z,\alpha,\beta)$ and put $B_0=0$ on all other
generators. Since the numbers of triples in the two constructions
are independent of $N$, we can take all these indices $u$ to be
distinct from the indices $v$ used for $A_0$.

Consider the restriction of $\Gamma B_0$ to the common rows of
$\Gamma W_+$ at $t$. The row $\beta'$ of $F(\gamma)$ and the column
$\alpha'$ of $F(\delta)$ have no other nonzero entries, including
the cases $b=t$ and $a=p$.
Thus the generator of copy $u$ indexed by $(\alpha',\beta')$
maps to $p^*_{b,\beta}\otimes z\otimes p_{a,\alpha}$.
These elements generate $\Gamma H_0\oplus\Gamma J$ since $\Gamma$
is right exact. By composing with the surjection
$\Gamma J\twoheadrightarrow U\oplus J$ on the second summand,
we obtain the desired epimorphism $B_1$ onto
$\Gamma H_0\oplus U\oplus J$.
Note that every coordinate physically at $t$ lies among the first two of our
seven reserved indices, so neither $A_1$ nor $B_1$ touches any extra
coordinate or any index in $\Sigma \cup I'$.

\medskip
\noindent\textbf{Step 2: Structure of $D_+$ and Schur complement elimination.}
Consider an $N \times N$ matrix $C$ whose entries are sums of terms
$\gamma \otimes \delta$ with $\gamma, \delta$ in the linear span of the
$g_{y,a}$ and $q_\alpha$. Since $F(g_{y,a})$ and $F(q_\alpha)$ are supported
solely on common coordinates, $\Gamma C$ acts purely on the common rows and
columns. Put
\begin{equation}\label{eq:D-plus}
  D_+ := C + \diag(E \otimes E) + (E \otimes l_{uv}) + (r_{uv} \otimes E),
\end{equation}
where each $l_{uv}, r_{uv} \colon p \to c$ ($1 \le u,v \le N$) satisfies
Setting~\ref{set:paths}(4) with $\lambda = \delta_{uv}$ and tuples $f_y$
($y \in \Sigma$) to be specified in Step~4.

Let us describe $\Gamma(D_+)$ on basis generators. A basis generator of
$\Gamma W_+$ is indexed by $(u, a, (b, \beta))$ (endpoints $[a,b]$) where
$a \in Q_0$ is the input label at $p$ and $\beta \in I \cup \{\star\}$ (with
$\star$ occurring precisely when $b \neq p$). A basis generator of $\Gamma H_+$
is indexed by $(v, (a', \alpha'), b')$ (endpoints $[a',b']$) where
$\alpha' \in I \cup \{\star\}$ (with $\star$ occurring precisely when
$a' \neq p$) and $b' \in Q_0$ is the output label at $p$.
\begin{itemize}
\item The term $\diag(E \otimes E)$ sends $(u, a, (b,\star))$ to
$(u, (a,\star), b)$ if $a \neq p$ and $b \neq p$, and is zero elsewhere.
\item Because $F(l_{uv})$ has input only at old label $p$ and output only at
common coordinates $I$, the term $E \otimes l_{uv}$ acts nonzero only from
the surviving extra rows $(u, p, (b,\star))$ (endpoints $[p,b]$ with $b \neq p$,
which identify identically with $W_+$) into common columns
$(v, (a',\alpha'), b)$, sending $w_{b,u}$ to
$\sum_{v,a',\alpha'} h_{(v,(a',\alpha'),b)} F(l_{uv})_{(a',\alpha'),p}$.
\item Symmetrically, the term $r_{uv} \otimes E$ acts nonzero only from common
rows $(u, a, (b,\beta))$ into the surviving extra columns $(v, (a,\star), p)$
(endpoints $[a,p]$ with $a \neq p$, which identify identically with $H_+$),
sending $(u, a, (b,\beta))$ to $\sum_v F(r_{uv})_{(b,\beta),p} h_{a,v}$.
\end{itemize}
Thus the block from extra to extra ($a \neq p$ and $b \neq p$) consists solely of
isolated identities from $\diag(E \otimes E)$. Cancelling these isolated
identities leaves the block matrix from $\Gamma W_0 \oplus W_+ \oplus
(\text{common rows})$ to $(\Gamma H_0 \oplus U \oplus V) \oplus H_+ \oplus
(\text{common columns})$:
\begin{equation}\label{eq:transferred-matrix}
  \begin{pmatrix}
    0 & 0 & A_1 \\
    0 & 0 & L \\
    B_1 & R & P
  \end{pmatrix},
\end{equation}
where $P$ is $\Gamma C$ on common positions, $L$ comes from $(E \otimes l_{uv})$,
and $R$ comes from $(r_{uv} \otimes E)$. When $P$ is invertible, Gaussian
elimination of the invertible bottom-right block $P$ yields a quasi-isomorphic
projection onto the two-term complex
\begin{equation}\label{eq:schur-matrix}
  \begin{pmatrix}
    -A_1 P^{-1} B_1 & -A_1 P^{-1} R \\
    -L P^{-1} B_1 & -L P^{-1} R
  \end{pmatrix}
  \colon \Gamma W_0 \oplus W_+ \longrightarrow (\Gamma H_0 \oplus U \oplus V) \oplus H_+.
\end{equation}
Explicitly, this projection omits the common rows in the domain and sends
$(y, z)$ in the codomain (where $z$ lies in the common columns) to
$y - z P^{-1}(B_1, R)$, hence it restricts to the identity on the untouched
codomain summand $\Gamma H_0 \oplus U \oplus V$.

Because the diagonal entries of $T$ are positive, $\Gamma W_0$ and $\Gamma H_0$
contain direct summands isomorphic to $W_0$ and $H_0$, respectively. By
Theorem~\ref{thm:diagonal-splitting}(1), the count matrices of the complements
satisfy
\[
  \operatorname{counts}(\Gamma W_0) - \operatorname{counts}(W_0)
  - \bigl(\operatorname{counts}(\Gamma H_0) - \operatorname{counts}(H_0)\bigr)
  = T^{\mathrm{tr}} E_1 T - E_1
  = \operatorname{counts}(U).
\]
Thus there exists an $A^e$-module isomorphism
$\Gamma W_0 / W_0 \xrightarrow{\sim} (\Gamma H_0 / H_0) \oplus U$. If we
arrange that in \eqref{eq:schur-matrix}:
\begin{enumerate}
\item $-A_1 P^{-1} B_1$ is this isomorphism on the complements and zero on
$W_0$ and into $H_0 \oplus V$;
\item $-A_1 P^{-1} R$ equals $A_0$ on $W_0$ and zero on the complement;
\item $-L P^{-1} B_1$ equals $B_0$ into $H_0 \oplus J$ and zero into the
complement of $H_0$ and $U$;
\item $-L P^{-1} R$ equals $D_+$;
\end{enumerate}
then cancelling the isomorphism $\Gamma W_0 / W_0 \xrightarrow{\sim}
(\Gamma H_0 / H_0) \oplus U$ in the upper-left corner leaves precisely
$(D_0, \theta) \colon W \to H \oplus V$, and the composite projection restricts
on $U \oplus V$ to $(0, m) \colon U \oplus V \to H \oplus V$ (vanishing on $U$ and
fixing $V$).

\medskip
\noindent\textbf{Step 3: Choice of $C$ to realize (1)--(3).}
Begin $C$ with the diagonal entries $g_y \otimes g_y$ on each of the seven
reserved indices $y$ in every copy $u = 1, \dots, N$. On $\Sigma$ (size $16$)
and on $I'$ (size $|I'|$), proceed separately as follows: for a set $S_0$ of
size $h$, partition $\{1,\dots,N\}$ into $N/h$ groups of size $h$, number $S_0$
and each group from $1$ to $h$, and for $u,v$ in the same group add
$g_{\operatorname{pos}(v)} \otimes g_{\operatorname{pos}(u)}$ to $C_{uv}$. On
common positions, this initial matrix $P_0 := \Gamma C_0$ is the identity on
the seven reserved indices and is the involution exchanging the index within
each group and the position index on $\Sigma$ and on $I'$.

Now we add a finite perturbation $\Delta$ to $C_0$, supported solely on the
seven reserved indices, so that $P = P_0 + \Gamma\Delta$ is invertible and
conditions~(1)--(3) hold. Let $C_t$ be the direct sum of the common
columns at $t$ used by $A_1$, and $D_t$ the direct sum of the common
rows at $t$ used by $B_1$. By Step~1, we have a split monomorphism
and an epimorphism
\[
  A_1\colon\Gamma W_0\longrightarrow C_t,\qquad
  B_1\colon D_t\longrightarrow \Gamma H_0\oplus U\oplus J.
\]
Moreover, by Setting~\ref{set:paths}(4), the component of $L$ at $s_L$
is the identity on $W_+$, and that of $R$ at $s_R$ is the identity
on $H_+$. The only other reserved indices occurring in $L$ or $R$
are $b_L$ and $b_R$.

Take a retraction $a\colon C_t\to\Gamma W_0$ of $A_1$.
We denote by $d_1,d_2,d_3$ the morphisms prescribed in (1), (2), (3),
respectively, with codomain restricted to $\Gamma H_0\oplus U\oplus J$
in (1) and (3). Since $\Gamma W_0$ and $W_+$ are projective, we have
the following commutative diagram.
\[
\begin{tikzcd}
 & D_t \arrow[d,two heads,"B_1"]\\
 \Gamma W_0 \arrow[ur,dashed,"\widetilde d_1"]
 \arrow[r,"d_1"'] & \Gamma H_0\oplus U\oplus J &
 W_+ \arrow[ul,dashed,"\widetilde d_3"'] \arrow[l,"d_3"]
\end{tikzcd}
\]
Since $A_1 a$ is the identity on $\Gamma W_0$ in our convention of
domain rows, it suffices to prescribe the following blocks of $P^{-1}$.
Here we use the identifications at $s_L$ and $s_R$ above.
\[
\begin{array}{c|cc}
 & D_t & H_+\ (s_R)\\ \hline
 C_t & -a\widetilde d_1 & -a d_2\\
 W_+\ (s_L) & -\widetilde d_3 & 0
\end{array}
\]
In fact, we have $-A_1(-a\widetilde d_1)B_1=d_1$,
$-A_1(-a d_2)=d_2$ and $-(-\widetilde d_3)B_1=d_3$.
Since $d_3$ is zero on all copies outside those used by $B_0$, we may
take $\widetilde d_3$ to be zero on these copies.
Because $A_0$ and $B_0$ are fixed, these three prescribed blocks consist of a
fixed finite number of individual morphism terms $\lambda \gamma h \delta$
between old projective symbols $[a,b] \to [c,d]$ (independently of $N$). For
each such term, expand the paths $\gamma$ and $\delta$ in the generating arrows
of Setting~\ref{set:paths}(3) and realize the term by a directed chain of steps
in $\Delta$ from the starting position to the ending position, using fresh
intermediate copy indices at position $x$ for every intermediate node: start
with a scalar step from the starting position to $x$ using $g_{y,j} \otimes g_{z,i}$,
apply one arrow at a time at position $x$ (in product order for $\gamma$ and
reverse product order for $\delta$, using $q_\alpha$ in the active factor and
$g_{x,\ell}$ on the unchanged label), and finish with a scalar step from $x$ to
the ending position.

On the seven reserved indices, we order the pairs consisting of a copy
index and a position index. First, we take the starting pairs at $t$
used by $A_1$ and those at $s_L$. Next, we take the intermediate pairs
at $x$ in the order of the steps in each chain. Finally, we take the
ending pairs at $t$ used by $B_1$ and those at $s_R$.
We may insert unused pairs in any order. Since the copy indices at
$t$ used by $A_1$ and $B_1$ are disjoint and each intermediate pair
occurs only once, every step goes from an earlier pair to a later pair.
Thus $\Gamma\Delta$ is strictly upper triangular in this order.
Since $P_0$ is the identity on these pairs, we have
\[
  P^{-1}=\sum_{j=0}^{7N-1}(-\Gamma\Delta)^j
\]
on this summand. On $\Sigma\cup I'$ we have $P^{-1}=P_0^{-1}$.
Adjusting the scalar coefficient on the first step of each
chain gives the prescribed entries of $P^{-1}$ for (1)--(3). Moreover,
no chain connects $s_L$ to $s_R$, and neither $b_L$ nor $b_R$ is touched by
$\Delta$. The number $|\Delta|$ of single terms in $\Delta$ is independent of
$N$, and all copies used by $A_0, B_0, \Delta$ lie in a fixed initial segment
of $\{1,\dots,N\}$.

\medskip
\noindent\textbf{Step 4: Choosing the $f_y$ on $\Sigma$ to realize (4).}
We compute $-L P^{-1} R$ on the common indices. First, since $\Delta$ has no
chain from $s_L$ to $s_R$, the positions $s_L, s_R$ contribute $0$ to
$-L P^{-1} R$. Second, on $b_L$ and $b_R$ we have $P = \id$:
\begin{itemize}
\item at $b_L$, $L$ contributes $l_{u u'}$ on the right and $R$ contributes
$-\delta_{u' v} E$ on the left, so $-L P^{-1} R$ contributes
$-(-E) h_{c,v} l_{uv} = + E h_{c,v} l_{uv}$, that is, $+(E \otimes l_{uv})$;
\item at $b_R$, $L$ contributes $-\delta_{u u'} E$ on the right and $R$
contributes $r_{u' v}$ on the left, so $-L P^{-1} R$ contributes
$-r_{uv} h_{c,v} (-E) = + r_{uv} h_{c,v} E$, that is, $+(r_{uv} \otimes E)$.
\end{itemize}
Third, on $\Sigma$ (where $|\Sigma| = 16$), $P^{-1} = P_0$ matches each pair
$(u', \alpha') \in \{1,\dots,N\} \times \Sigma$ bijectively to a unique pair
$(v', \beta') \in \{1,\dots,N\} \times \Sigma$, giving $16N$ independent
matched pairs. For any single matched pair $((u',\alpha'),(v',\beta'))$ and any
vectors of tuples $(\gamma_v)_{v=1}^N$ and $(\delta_u)_{u=1}^N$ in the allowed
span of Setting~\ref{set:paths}(4), placing $\delta_u$ at index $\alpha'$ in
$l_{u u'}$ and $-\gamma_v$ at index $\beta'$ in $r_{v' v}$ contributes to
$-L P^{-1} R$ in entry $(u,v)$ precisely
\[
  -\sum_{i,j} (-\gamma_v)_i h_{j,v} (\delta_u)_j
  = \sum_{i,j} (\gamma_v)_i h_{j,v} (\delta_u)_j
  = (\gamma_v \otimes \delta_u).
\]
Notice that changing entries on $\Sigma$ does not affect conditions~(1)--(3)
because $P^{-1}$ leaves $\Sigma$ invariant and disjoint from the seven
reserved indices.

Now count the number of rank-one terms of the form $(\gamma_v \otimes \delta_u)$
needed to express $C + \diag(E \otimes E)$:
\begin{itemize}
\item the seven reserved identity positions $\sum_{u=1}^N (g_y \otimes g_y)$
and $\diag(E \otimes E)$ use at most $8N$ terms (one per copy and position);
\item the exchange on $\Sigma$ uses $N/16$ terms, and the exchange on $I'$ uses
$N/|I'|$ terms, because each entire group of copies contributes a single
rank-one term $(\gamma_v \otimes \delta_u)$ supported on that group;
\item the perturbation $\Delta$ uses $|\Delta|$ terms (independent of $N$).
\end{itemize}
The total number of terms is at most
\[
  8N + \frac{N}{16} + \frac{N}{|I'|} + |\Delta|
  \le \Bigl(9 + \frac{1}{16}\Bigr)N + |\Delta|,
\]
which is at most $16N$ once $N$ is taken sufficiently large. Assigning these
terms to distinct matched pairs in $\{1,\dots,N\} \times \Sigma$ (with zero
padding on unused pairs) gives $-L P^{-1} R = C + \diag(E \otimes E) +
(E \otimes l_{uv}) + (r_{uv} \otimes E) = D_+$. This establishes~(4) and
completes the proof.
\end{proof}

\subsection{Adjoining generators in degrees \texorpdfstring{$-1$ and $-2$}{-1 and -2}}

Now we realize the morphism $(D_0,\theta)$ of
Proposition~\ref{prop:two-term-elimination} by the differentials of
the new generators of degree $-2$ and lift the comparison to a dg
matrix substitution.

\begin{proof}[Proof of Theorem~\ref{thm:extra-degrees}]
Take $W, H, D_0, \theta, \phi_W, \phi_{H,V}$ from
Proposition~\ref{prop:two-term-elimination}. Let $R_1\langle H \rangle$ be the
dg algebra obtained from $R_1$ by adjoining one degree-$-1$ generator
$h \colon a \to b$ with $d(h) = 0$ for each projective summand $[a,b]$ of $H$.
Every degree-$-2$ word in $R_1\langle H \rangle$ containing one generator of
$H$ and one relation symbol $r$ of $R_1$ has differential multiplying $h$ on
the left or right by $f_r = d(r)$, and degree-$-2$ words with two generators of
$H$ have zero differential. Therefore
\[
  H_1\bigl(R_1\langle H \rangle\bigr)
  = H_1(R_1) \oplus H
  \cong V \oplus H
\]
as $A^e$-modules, where the isomorphism sends a degree-$-1$ cycle to its
reduced derivative in $V \oplus H \subseteq \mathcal{Q}_2 \oplus H$.

Next, define $L$ by adjoining to $R_1\langle H \rangle$ one degree-$-2$
generator $w \colon a \to b$ for each projective summand $[a,b]$ of $W$, with
$d_L(w) \in e_b (R_1\langle H \rangle)^{-1} e_a$ taken to be a degree-$-1$
cycle whose homology class in $H_1(R_1\langle H \rangle) \cong V \oplus H$ is
$(\theta(w), D_0(w))$. Adjoining degree-$-2$ generators does not alter $H^0$,
so $H^0(L) = A$. By Proposition~\ref{prop:cell-comparison}(1), $L$ is smooth,
and $\Delta_L$ is the four-term complex
\[
  W \xrightarrow{\ (\theta,\, D_0)\ } \mathcal{Q}_2 \oplus H
  \longrightarrow \mathcal{Q}_1 \longrightarrow \mathcal{Q}_0,
\]
because in $\delta(d_L(w))$ any term differentiating a degree-$0$ coefficient
next to a degree-$-1$ generator vanishes upon reduction to $A$.

Now we lift the dg matrix substitution from $R_1$ to $L$. Let
$\phi_H \colon \Gamma H \to H \oplus V$ be the restriction of $\phi_{H,V}$ to
$\Gamma H$. For each generator $h$ of $H$, every matrix entry of $\phi_H$ on
the basis of $\Gamma H$ belongs to $H \oplus V \cong H_1(R_1\langle H \rangle)$;
take a degree-$-1$ cycle in $R_1\langle H \rangle$ representing each entry
and take this matrix as $\varphi(h)$. Then $d_L(\varphi(h)) = 0 = \varphi(d_L h)$,
and the comparison map $\Gamma \Delta_L \to \Delta_L$ restricts on $\Gamma H$
to $\phi_H$.

For each generator $w$ of $W$, lift the $A$-path coefficients of
$\phi_W \colon \Gamma W \to W$ arbitrarily to $C$-paths, obtaining a matrix
$\varphi_0(w)$ of degree-$-2$ elements of $L$ linear in the generators of $W$
whose reduced derivative on $\Gamma W$ is $\phi_W$. Consider the discrepancy
matrix
\[
  \Delta_w := \varphi(d_L w) - d_L(\varphi_0(w))
\]
of degree-$-1$ elements of $R_1\langle H \rangle$. Since
$d_L(\Delta_w) = \varphi(d_L^2 w) = 0$, every entry of $\Delta_w$ is a
degree-$-1$ cycle in $R_1\langle H \rangle$. Under the identification
$H_1(R_1\langle H \rangle) \cong V \oplus H$, the homology class of
$\varphi(d_L w)$ is $\phi_{H,V}((\Gamma D_0, \Gamma\theta)(w))$ and the
homology class of $d_L(\varphi_0(w))$ is $(D_0, \theta)(\phi_W(w))$. By the
commutativity of the square in Proposition~\ref{prop:two-term-elimination},
these two classes are equal, so $[\Delta_w] = 0$ in $H_1(R_1\langle H \rangle)$.
Thus there exists a matrix $\eta_w$ of degree-$-2$ elements of
$R_1\langle H \rangle$ such that $d_L(\eta_w) = \Delta_w$. Set
$\varphi(w) := \varphi_0(w) + \eta_w$. Then $d_L(\varphi(w)) = \varphi(d_L w)$.
Moreover, every word in $\eta_w$ contains two degree-$-1$ generators and no
degree-$-2$ generator of $W$, so $\delta(\eta_w)$ has zero component in $W$.
Thus the comparison map $\Gamma \Delta_L \to \Delta_L$ on $\Gamma W \to W$
coincides with $\phi_W$.

Finally, inspect the homology of the comparison $\Gamma \Delta_L \to \Delta_L$.
In homological degrees $0$ and $1$, it agrees with the comparison for $R_1$,
which is an isomorphism on $H_0$ and $H_1$ by
Theorem~\ref{thm:diagonal-splitting}(1). In homological degrees $2$ and $3$,
since $\ker(\mathcal{Q}_2 \oplus H \to \mathcal{Q}_1) = V \oplus H$ and
$\ker(\Gamma \mathcal{Q}_2 \oplus \Gamma H \to \Gamma \mathcal{Q}_1) = V' \oplus \Gamma H =
U \oplus V \oplus \Gamma H$, the comparison induces on $H_2$ and $H_3$ the same
maps as the quasi-isomorphism of Proposition~\ref{prop:two-term-elimination}.
Therefore $\Gamma \Delta_L \to \Delta_L$ is a quasi-isomorphism. By
Proposition~\ref{prop:cell-comparison}(3), the functor
$f = P_L \otimes_L - \colon \D(L) \to \D(L)$ is fully faithful. Because $P_L$
is a finite direct sum of unshifted projective right $L$-modules, $f$ is exact
on cohomology and acts by $F$ on every cohomology group.
\end{proof}

\section{Construction of the seventeen-vertex algebra}\label{sec:ordinary-algebra}

In this section, we construct a directed algebra $A$ on seventeen
vertices together with a matrix substitution $F$. We will show in
Section~\ref{sec:verification} that we can apply
Theorem~\ref{thm:extra-degrees} to $(A,F)$ and that the resulting pair
$(L,f)$ satisfies Setting~\ref{set:window}.

\subsection{Outline of the construction}

Recall from Construction~\ref{con:presentation} that we have two
quotients of the free path algebra $C$ of a quiver, namely
\[
 C\twoheadrightarrow A'\twoheadrightarrow A.
\]
First, we construct a fully faithful exact functor
$F'\colon\Mod(C)\to\Mod(A')$. For a $C$-module $X$, we have to
recover both the vertex spaces of $X$ and the action of every arrow
on $X$ from $F'X$. We use two kinds of arrows for this purpose.

\begin{enumerate}
\item We take the five levels of Setting~\ref{set:window}.
Between different levels, we use matrix units to obtain the matrix
diagram $V\otimes_S X$ associated to the vertex spaces of $X$.
The five levels occur as five factors of a complex in the proof of
Lemma~\ref{lem:K-bar}. In particular, we have no extensions of
degree one or two between matrix diagrams.
In the proof of Lemma~\ref{lem:normalization}, we factor matrix
units from $p$ to the line through $o$, and those from the line
to $t$ through $q$.
\item On the middle level, we take a line of twelve steps.
For each step, we use parallel arrows acting by matrices whose entries
include the actions of the original arrows on $X$.
We use the same matrices at each step. Thus we can express products
of these matrices by paths on the line.
\end{enumerate}

Next, we impose the tests of Construction~\ref{con:presentation}.
For each relation of $A$, we require that its action on $X$ occurs
as a matrix entry of a test on $F'X$.
Thus we have $F'X\in\Mod(A)$ if and only if $X\in\Mod(A)$.
Moreover, we have to recover assignments on the relations of $A$
as in Theorem~\ref{thm:diagonal-splitting}(2).
For this, we use identities among relations. We take relations of
length two or six on the line. On a line of twelve steps, we can
compare two applications of a relation of length six, or multiply
such a relation on either side by paths of total length at most six.

\subsection{The quiver and the multiplicity matrix}

We first give the multiplicities of the vertices in $F'$.

\begin{construction}\label{con:quiver}
Take the vertex set $Q_0$ of seventeen elements partitioned into five ordered
levels:
\[
  \{p\} < \{o\} < \{0, 1, \dots, 12\} < \{q\} < \{t\}.
\]
We call $Q_{\mathrm{line}} := \{0, 1, \dots, 12\}$ the \emph{line} (ordered
numerically $0 < 1 < \dots < 12$) and $\{p, o, q, t\}$ the \emph{outside}
vertices. We also use the elements of $Q_0$ as labels, and we put
$S := \prod_{i \in Q_0} k$. Let $m \ge 2$ be a sufficiently large integer to be
fixed in Lemma~\ref{lem:size-noncircular}. Put
\[
  W_{\mathrm{slot}} := k^m \otimes k^m,
  \qquad
  \Hcal := \Bigl(\bigotimes_{a=1}^{12} W_a\Bigr) \otimes W',
\]
where $W_a = W' = W_{\mathrm{slot}}$ for $1 \le a \le 12$. Thus
$\dim_k \Hcal = m^{26}$. We call $W_1, \dots, W_{12}$ the \emph{active slots},
$W'$ the \emph{auxiliary slot}, and each of the $26$ individual tensor factors
$k^m$ a \emph{position}. A \emph{tag} is a standard basis index $(r,s) \in
\{1,\dots,m\}^2$ of $W_{\mathrm{slot}}$; we denote the first tag $(1,1)$ by
$0$.

We use $W_a$ to index the parallel arrows at step $a$.
Thus the standard basis of $W_1\otimes\cdots\otimes W_{12}$
is indexed by paths on the line from $0$ to $12$.
In Construction~\ref{con:blocks}, we use the extra factor $W'$ to
specify a row of coefficients of a relation independently of the path.

For each vertex $v \in Q_0$, put $z_v := 1$ if $v \in \{p, o, q, t\}$ and
$z_a := \dim_k \Hcal$ if $a \in \{0, \dots, 12\}$. Let $V_v = \bigoplus_{i \in Q_0} V_{v,i}$
be the right $S$-module with $z_v$ common coordinates on each label
$i \in Q_0$, together with one extra coordinate on label $v$ if
$v \neq p$. Thus, for any left $S$-module $X = \bigoplus_{i \in Q_0} X_i$, we
have
\begin{gather*}
  (V_a \otimes_S X) = (\Hcal \otimes X) \oplus X_a \quad (a \in \{0,\dots,12\}),\\
  (V_v \otimes_S X) = X \oplus X_v \quad (v \in \{o,q,t\}),
  \qquad
  V_p \otimes_S X = X.
\end{gather*}
The multiplicity matrix $T_0$ has rows $(T_0)_p = \one$ and
$(T_0)_v = z_v \one + e_v$ for $v \neq p$, which is positive and unimodular
(subtracting $z_v$ copies of row $p$ from row $v$ yields the unit row $e_v$).

For every pair of vertices in strictly increasing levels, take one
arrow for each matrix unit preserving the label $i\in Q_0$.
For each step $a\in\{1,\dots,12\}$ and each tag $y\in\{1,\dots,m\}^2$,
take one arrow $y_a\colon a-1\to a$.
Thus the five levels and the arrows on the line are as follows.
\[
\begin{gathered}
  \begin{tikzcd}
   p \arrow[r] & o \arrow[r] & \{0,1,\ldots,12\} \arrow[r] & q \arrow[r] & t
  \end{tikzcd}\\
  \begin{tikzcd}[column sep=large]
   0 \arrow[r,shift left,"y_1"] \arrow[r,shift right]
   & 1 \arrow[r,shift left,"y_2"] \arrow[r,shift right]
   & 2 \arrow[r,dotted] & 11
   \arrow[r,shift left,"y_{12}"] \arrow[r,shift right] & 12
  \end{tikzcd}
\end{gathered}
\]
In the first diagram, we omit the matrix units between nonconsecutive
levels. In the second diagram, there are $m^2$ arrows at each step.
We denote by $\mathsf{Q}$ the resulting quiver and by $C$ its free
path algebra over $k$. Since every arrow goes from a vertex to a
strictly later vertex, $\mathsf{Q}$ is acyclic.
\end{construction}

\subsection{The category of matrix units}

First, we consider the subquiver obtained by deleting the arrows
$y_a$ from the quiver of Construction~\ref{con:quiver}.
The first structural equations are the multiplication rules for
the matrix units.

Let $K$ be the category on $Q_0$ presented by taking one arrow for each
label-preserving matrix unit from a coordinate of $V_v$ to a coordinate of
$V_w$ with $v$ in a strictly earlier level than $w$, subject to the multiplication
rules for pairs of units (including zero products). We denote the arrows
of $K$ as follows.
\begin{itemize}
\item $d$ for units between outside vertices;
\item $a^\circ$ for units from an outside vertex ($p$ or $o$) into the extra
coordinate at line vertex $a$, and $b_a$ for units from the extra coordinate at
line vertex $a$ to an outside vertex ($q$ or $t$);
\item $A_{a,h}$ for units from an outside vertex ($p$ or $o$) into coordinate
$h$ of $\Hcal$ at line vertex $a$, and $C_{a,h}$ for units from coordinate $h$
of $\Hcal$ at line vertex $a$ to an outside vertex ($q$ or $t$).
\end{itemize}
In each family ($d, a^\circ, b_a, A_{a,h}, C_{a,h}$), the outside coordinate
(including its outside vertex and its label) is fixed within a formula unless a
composition changes it; we extend $A_{a,h}$ linearly in $h \in \Hcal$.

We will use the following description of morphisms and extensions
between matrix diagrams to prove full faithfulness of $F'$ and
to study assignments on these structural equations.

\begin{lemma}\label{lem:K-bar}
Let $X$ and $Y$ be left $S$-modules, and denote by $F_K(X) := V \otimes_S X$
and $F_K(Y) := V \otimes_S Y$ the corresponding matrix diagrams over $K$. Then
\[
  \Hom_K\bigl(F_K(X), F_K(Y)\bigr) \cong \Hom_S(X, Y),
  \quad
  \Ext^1_K\bigl(F_K(X), F_K(Y)\bigr) = \Ext^2_K\bigl(F_K(X), F_K(Y)\bigr) = 0.
\]
Moreover, every assignment on the binary product relations of $K$ at
$(F_K(X), F_K(Y))$ respecting associativity on triples of arrows of $K$ is an
arrow variation of the arrows of $K$.
\end{lemma}

\begin{proof}
Observe that $K(v,w) = \bigoplus_{i \in Q_0} V_{w,i} \otimes V_{v,i}^*$ for $v$
in a strictly earlier level than $w$, $K(v,v) = k e_v$, and $K(v,w) = 0$
otherwise. For each $v \in Q_0$, put $U_v := V_v^* \otimes V_v$, viewed as an
$S$-$S$-bimodule with $(j,i)$-component $e_j U_v e_i = V_{v,j}^* \otimes V_{v,i}$,
equipped with the contraction $\tr_v \colon U_v \to S$ sending
$\varphi \otimes w \in V_{v,j}^* \otimes V_{v,i}$ to $\delta_{ij} \varphi(w) e_i$.
For each of the five levels $\ell \in \{1,2,3,4,5\}$, set
$U^{(\ell)} := \bigoplus_{v \in \text{level } \ell} U_v$, and form the
two-term complex of $S$-$S$-bimodules
\[
  C^{(\ell)} := \bigl(U^{(\ell)} \xrightarrow{\ \tr^{(\ell)}\ } S\bigr)
\]
with $U^{(\ell)}$ in homological degree $1$ and $S$ in homological degree $0$.
Form the tensor product over $S$ of the five complexes in descending level order:
\[
  C^\bullet := C^{(5)} \otimes_S C^{(4)} \otimes_S C^{(3)} \otimes_S C^{(2)} \otimes_S C^{(1)}.
\]
In homological degree $0$, $C_0 = S$. In homological degree $h \ge 1$,
\[
  C_h = \bigoplus_{v_0 <_{\mathrm{lev}} \dots <_{\mathrm{lev}} v_{h-1}}
    U_{v_{h-1}} \otimes_S \dots \otimes_S U_{v_0},
\]
and the differential applies $\tr_{v_r}$ with alternating signs. Give
$\Hom_k(X,Y)$ its $S$-$S$-bimodule structure with $(j,i)$-component
$\Hom_k(X_i, Y_j)$. Computing $\RHom_K(F_K(X), F_K(Y))$ via the normalized
relative bar resolution $B_\bullet$ of the left $K$-module $F_K(X)$ over the
vertex subalgebra $S_K = \prod_v k e_v$, the $n$-th cochain space ($n \ge 0$) is
\begin{align*}
  \Hom_K(B_n, F_K(Y))
  &\cong \bigoplus_{v_0 <_{\mathrm{lev}} \dots <_{\mathrm{lev}} v_n}
    \Hom_k\Bigl(e_{v_n} \bar{K} e_{v_{n-1}} \otimes \cdots \otimes
      e_{v_1} \bar{K} e_{v_0} \otimes F_K(X)_{v_0},\ F_K(Y)_{v_n}\Bigr)\\
  &\cong \bigoplus_{v_0 <_{\mathrm{lev}} \dots <_{\mathrm{lev}} v_n}
    \Hom_{S^e}\bigl(U_{v_n} \otimes_S \dots \otimes_S U_{v_0},\ \Hom_k(X,Y)\bigr),
\end{align*}
where $\bar{K} := \bigoplus_{v <_{\mathrm{lev}} w} e_w K e_v$ and the second
isomorphism associates to a linear map
\[
 \psi\colon K(v_{n-1},v_n)\otimes\cdots\otimes K(v_0,v_1)\otimes
 (V_{v_0}\otimes_S X)\to V_{v_n}\otimes_S Y
\]
the $S^e$-module map sending
$(\varphi_n \otimes w_n) \otimes \cdots \otimes (\varphi_0 \otimes w_0) \in
(V_{v_n, i_{n+1}}^* \otimes V_{v_n, i_n}) \otimes \cdots \otimes
(V_{v_0, i_1}^* \otimes V_{v_0, i_0})$ to the map $X_{i_0} \to Y_{i_{n+1}}$
defined by
\[
  x \longmapsto (\varphi_n \otimes \id_{Y_{i_{n+1}}})
  \Bigl(\psi\bigl((w_n \otimes \varphi_{n-1}) \otimes \cdots \otimes
    (w_1 \otimes \varphi_0) \otimes (w_0 \otimes x)\bigr)\Bigr).
\]
Under this identification, the outer left action of $w_n \otimes \varphi_{n-1}$
on $F_K(Y)_{v_{n-1}}$, the internal compositions
$(w_{r+1} \otimes \varphi_r)(w_r \otimes \varphi_{r-1}) =
\delta_{i_{r+1}, i_r} \varphi_r(w_r)(w_{r+1} \otimes \varphi_{r-1})$, and the
right action of $w_1 \otimes \varphi_0$ on $w_0 \otimes x$ correspond precisely
to the contractions $\tr_{v_n}, \tr_{v_r}, \tr_{v_0}$ (and similarly for the
augmentation $\Hom_S(X,Y) \to \Hom_K(B_0, F_K(Y))$). Thus the augmented cochain
complex
$0 \to \Hom_S(X,Y) \to \Hom_K(B_0, F_K(Y)) \to \Hom_K(B_1, F_K(Y)) \to \cdots$
is isomorphic to $\Hom_{S^e}(C^\bullet, \Hom_k(X,Y))$ (shifting homological
degree $h \ge 1$ to bar degree $n = h - 1$).

Since $z_v \ge 1$ for every vertex $v$, each space $V_{v,i}$ is nonzero, so
every contraction $\tr^{(\ell)} \colon U^{(\ell)} \to S$ is surjective. Because
$S = \prod_{i \in Q_0} k$ is semisimple, each $C^{(\ell)}$ is homotopy
equivalent to $\ker(\tr^{(\ell)})[1]$ concentrated in homological degree $1$.
Therefore $C^\bullet$ has homology concentrated solely in homological degree
$5$, corresponding to bar degree $4$. Thus the unaugmented bar cochain
complex has $H^0 \cong \Hom_S(X,Y)$ and $H^1 = H^2 = H^3 = 0$. Finally, a
$2$-cochain in $\Hom_K(B_2, F_K(Y))$ is precisely a raw assignment on all
binary products of arrows of $K$ (including zero products), the $2$-cocycle
condition is precisely respecting associativity on triples of composable arrows
of $K$, and a $2$-coboundary is precisely an arrow variation of the arrows of
$K$. Thus $H^2 = 0$ implies the last assertion.
\end{proof}

\subsection{The arrows on the line and the structural relations}

Now we define the matrices for the arrows $y_a$ of
Construction~\ref{con:quiver}. We call $y$ a \emph{letter}.
For a $C$-module $X$, we distinguish the arrow $y_a$ acting on $X$
from the matrix assigned to $y_a$ on $F'X$ by referring to the former
as the old arrow. In particular, a letter acting by a constant matrix
on $F'X$ can correspond to arbitrary linear maps on $X$.

\begin{construction}\label{con:structural}
We denote the letter corresponding to tag $0 = (1,1)$ by $u$. In the matrix
substitution $F'$ from $\Mod(C)$ into $\Mod(A')$ (where $(F'X)_v = V_v \otimes_S X$),
the arrows of $K$ act by the actual matrix units, and every step letter $y$
acts at every step $a \in \{1,\dots,12\}$ by the same operator on $\Hcal \otimes X$
and by $0$ on all extra blocks $X_{a-1}$ and $X_a$. Certain letters are
designated as \emph{constants} $\kappa$, with prescribed action $\rho_i(\kappa)$
on $\Hcal$ at label $i \in Q_0$; all constants are \emph{uniform} (meaning
$\rho_i(\kappa)$ is independent of $i$) except the seventeen label projections
$Z_v$ ($v \in Q_0$), which act by $\delta_{vi} \id_\Hcal$ at label $i$. The
constant $u$ acts as $\id_\Hcal$ on every label.

Impose the following \emph{incoming and outgoing structural equations} for all
$a \in \{1,\dots,12\}$, all tags $y$, all constants $\kappa$, and all outside
units (where $i$ is the label of $A_{a-1,h}$):
\begin{equation}\label{eq:in-out-laws}
  y_a (a-1)^\circ = 0,
  \qquad
  b_a y_a = 0,
  \qquad
  \kappa_a A_{a-1,h} = A_{a, \rho_i(\kappa) h}.
\end{equation}
All remaining equations are \emph{line equations}. For every tag $y$, impose
the \emph{slide} $y u = u y$, declared \emph{short} (length $2$). Every other
line equation is written below with $u = 1$, padded on the right with powers of
$u$ to its declared length, either \emph{short} (length $2$) or \emph{long}
(length $6$), and imposed on every step interval $I \subseteq \{1,\dots,12\}$
of that length (putting the letters on consecutive steps of $I$ in composition
order). Except for the tests specified below, all line equations are structural.
For example, the slide of $y$ on two consecutive steps is
$y_{a+1}u_a=u_{a+1}y_a$. The short equation $Z^2=Z$ means
$Z_{a+1}Z_a=Z_{a+1}u_a$ for $1\le a\le11$.

\medskip
\noindent\textbf{Constant laws (short, length $2$).}
\begin{itemize}
\item At each of the $26$ positions of $\Hcal$, name the matrix units
$x_i = E_{i1}$, $f_i = E_{1i}$, and $d_i = E_{ii}$ ($1 \le i \le m$), using a
single shared name for $E_{11} = x_1 = f_1 = d_1$. Impose every binary product
of two units giving $0$ or a named unit, together with $\sum_{i=1}^m d_i = 1$,
and impose commutation $ab = ba$ between units at distinct positions. Since
$x_i f_j = E_{ij}$ form a complete set of matrix units with diagonal sum $1$,
these relations present the full matrix algebra on any subset of positions.
\item Define the projection $P_a$ onto the first tag of $W_a$ ($1 \le a \le 12$),
the projection $P^\star$ onto the first basis vector of $\Hcal$, and the
projection $\Pi$ onto the first tag of $W'$ by binary products of first diagonal
units $d_1$, introducing
intermediate names so every defining equation has length $2$. Include
idempotence, mutual commutations, and absorptions (a smaller coordinate
subspace absorbs a larger one) for all these projections and their intermediate
products (including the individual $d_1$'s), as well as commutation of each
with all position units on positions outside its defining positions.
\item Impose $Z_v Z_w = \delta_{vw} Z_v$, $\sum_{v \in Q_0} Z_v = 1$, and
$Z_v \kappa = \kappa Z_v$ for all $v,w \in Q_0$ and all uniform constants
$\kappa$.
\item Assign every unused tag constant value $0$ and impose the short law
$y u = 0$.
\end{itemize}
We define further uniform constants and short laws for the matrices
$Q_{I,r}$ and their minors in Construction~\ref{con:blocks}. No short law other than variable
slides involves a variable letter.

\medskip
\noindent\textbf{Variable laws (long, length $6$).}
\begin{itemize}
\item For each arrow $d$, $a^\circ$, or $b_a$ of $K$ with old endpoints
$v \to w$, introduce a \emph{scalar letter} (denoted by the same symbol) acting
as $\id_\Hcal$ tensored with the old arrow, and impose $Y = Z_w Y Z_v$ and
$Y \kappa = \kappa Y$ for every uniform constant $\kappa$.
\item For each incoming family $A_{a,h}$ from an outside vertex $v$ on a fixed
label and coordinate, introduce a \emph{row letter} $B_a$ whose entry in
coordinate $h$ of the first row is the old arrow $A_{a,h}$, and impose
$B_a = P^\star Z_a B_a Z_v$. Symmetrically, for each outgoing family $C_{a,h}$
to an outside vertex $w$, introduce a \emph{column letter} $C_a$ whose entry in
coordinate $h$ of the first column is $C_{a,h}$, and impose
$C_a = Z_w C_a Z_a P^\star$.
\item For each step $a \in \{1,\dots,12\}$, introduce a letter $G_a$ acting on
$W_a$ by placing all $m^2$ old step arrows $y_a$ in the tag-$0$ column (and $0$
in other columns) and acting as the identity on all other slots of $\Hcal$.
Impose $G_a = Z_a G_a Z_{a-1} P_a$ and commutation of $G_a$ with all position
units outside $W_a$ and with all preceding projection products supported off
$W_a$. For every nonempty step interval $J \subseteq \{1,\dots,12\}$, introduce
$G_J$ (with $G_{\{a\}} = G_a$) and impose $G_J = G_{J_2} G_{J_1}$ for every
split $J = J_1 \sqcup J_2$ with $J_1$ before $J_2$. For nonsingleton $J$
from $a_0$ to $a_1$, impose $G_J = Z_{a_1} G_J Z_{a_0}$, $G_J P_a = G_J$ for
all $a \in J$, and commutation of $G_J$ with all position units and preceding
projection products supported off the active slots of $J$.
\item Introduce additional variable definitions $Y = \Phi$ (in order, using
intermediate names for binary products and sums as needed) to realize the
one-coordinate paths below. To transpose an operator $X$ on a single position
(leaving its old path entries unchanged), use the length-$5$ equation
\[
  X^{\mathrm{tr}} = \sum_{i,j=1}^m x_i f_j X x_i f_j,
\]
and transpose $\Hcal$ one position at a time. Note that for any tag $y$,
putting $T_{a,y} := f_{r}^{(1)} f_{s}^{(2)}$ on the two positions of $W_a$
(where $y = (r,s)$), the operator
\[
  g_a(y) := T_{a,y} G_a
\]
acts as $P_a$ tensored with the old arrow $y_a$ (including when $y = u$).
\end{itemize}
\end{construction}

\subsection{Encoding the relations by matrices}

Recall that the first column of $G_a$ on $W_a$ consists of the old
arrows $y_a$. Thus on $W_a\otimes W_{a+1}$ we have
\[
  (G_{a+1}G_a)_{(y,z),(0,0)}=z_{a+1}y_a.
\]
For example, by subtracting row $(y,u)$ from row $(u,y)$, we obtain
$y_{a+1}u_a-u_{a+1}y_a$, the slide of $y$.
Thus by taking linear combinations of rows, we obtain all the
relations on these two steps.
We use the same construction for an interval of six steps.

\begin{construction}\label{con:tests}
We impose the following tests of length six on the line.
\begin{enumerate}
\item Test every binary product relation in $K$ by the corresponding product of
scalar, row, and column letters: for example, $C_a B_a = d$ on matching labels
(and $0$ on distinct labels), $C_a a^\circ = 0$, $b_a B_a = 0$, and ordinary
products of scalar letters at outside intermediate vertices.
\item Test \eqref{eq:in-out-laws} by
\begin{equation}\label{eq:in-out-tests}
  G_a (a-1)^\circ = 0,
  \qquad
  b_a G_a = 0,
  \qquad
  g_a(\kappa) B_{a-1} = B_a \kappa,
\end{equation}
for all $a \in \{1,\dots,12\}$, all constants $\kappa$, and all incoming and
outgoing families, where in the third test $\kappa$ on the right is replaced by
the scalar $\delta_{vi}$ when $\kappa = Z_v$ and $i$ is the label of $B_{a-1}$.
\item Fix a positive integer $b$ (fixed before $m$ in
Lemma~\ref{lem:size-noncircular}). For every interval $I \subseteq \{1,\dots,12\}$
of length $2$ or $6$, introduce $b$ uniform constants $Q_{I,r}$ ($1 \le r \le b$)
and impose the long tests $Q_{I,r} G_I = 0$. The rows of $Q_{I,1}, \dots, Q_{I,b}$
encode the coefficients of \emph{all} old line equations (both structural and
tests) on $I$: assign a distinct pair $(r,y)$ ($1 \le r \le b$, $y$ a tag) to
each old line equation on $I$, place its coefficients on words $x$ of $|I|$
tags (in chronological order) in the output row with tag $y$ on the first slot
of $I$ and tag $0$ on the remaining slots of $I$, put $0$ on unused rows, act
by $\Pi$ on $W'$, and act by the identity on all active slots outside $I$.
\end{enumerate}
\end{construction}

Since the tests themselves are line equations, their coefficients
also occur in $Q_{I,r}$. We first give the equations for these
matrices and determine their entries in Lemma~\ref{lem:size-noncircular}.

\begin{construction}\label{con:blocks}
Suppress the index $r$ for a single block $Q_I$. Each entry of $Q_I$ will lie
in $\{0, 1, -1\}$, so we write $Q_I$ as the difference of two operators
corresponding to zero-one arrays $N^+, N^-$. For each zero-one array $N$,
introduce a uniform constant $Z$ (a \emph{diagonal mask}) acting diagonally on
the $2|I|$ active positions of $I$ and the $2$ positions of $W'$ with entry
$N_{yx} \in \{0,1\}$ at $(x,y)$ (and identity elsewhere). Impose the short laws
$Z^2 = Z$, commutation of $Z$ with all diagonal units $d_i$ on those $2|I| + 2$
positions, and commutation of $Z$ with all position units elsewhere. Pair the
two positions of the first slot of $I$ with the two positions of $W'$. Define
short uniform constants
\begin{gather*}
  L_j := \sum_{i=1}^m f_i \quad (\text{each active position } j \text{ of } I),\\
  R_j := \sum_{i=1}^m x'_i,
  \qquad
  U_j := \sum_{i=1}^m x_i f'_i \quad (\text{each of the two pairs}),
\end{gather*}
where primes denote units on $W'$. Define the products $L := \prod_j L_j$
(adjoining one position at a time by binary short equations), $R := R_1 R_2$,
and $U := U_1 U_2$, and commute each factor and intermediate product with all
position units on unused positions. Define the operator for $N$ as $U L Z R$
by binary short equations (with intermediate names): indeed, on an input
$(x, 0)$ in $(I, W')$, $R$ sends $(x,0) \mapsto \sum_y (x,y)$, $Z$ weights by
$N_{yx}$, $L$ collapses $x$ to tag $0$ on all slots of $I$, and $U$ moves tag
$y$ from $W'$ to the first slot of $I$ and resets $W'$ to tag $0$. Inputs
with auxiliary tag $\neq 0$ are sent to $0$. Impose the short equations
$Q_I = N^+_{\mathrm{op}} - N^-_{\mathrm{op}}$ together with the short laws
\begin{gather*}
  L_j d_i = f_i, \qquad d_1 L = L \qquad (\text{at each active position of } I),\\
  f_i U_j = d_1 f'_i, \qquad f'_i R_j = d'_1 \qquad (\text{at each of the two pairs}),\\
  \Pi Q_I = Q_I = Q_I \Pi,
\end{gather*}
and commutation of $Q_I$ with all active position units outside $I$. For every
interval $J$ disjoint from $I$, include long commutations of $G_J$ with all
factors, masks, and intermediate names defining $Q_I$ (and with $Q_I$ itself).

To study identities among relations on different subintervals,
we need a matrix $M$ satisfying $Q M Q=Q$ for a column $Q$ of blocks.
In fact, if $V=Q M V$, then every linear relation among the rows of
$Q$ also holds among the rows of $V$.
For each step interval $J \subseteq \{1,\dots,12\}$ containing at least one
subinterval $I \subseteq J$ of length $2$ or $6$, stack all blocks $Q_{I,r}$
($I \subseteq J$, $|I| \in \{2,6\}$, $1 \le r \le b$) into a single column of
operators $Q \colon \Hcal \to \bigoplus_{I,r} \Hcal$. Since every $Q_{I,r}$
($I \subseteq J$) acts as the identity on all active slots outside $J$, we
introduce a diagonal mask $R_0$ on $\Hcal$ and a block-diagonal array
$P = \diag(P_{I,r})$ of diagonal masks on $\bigoplus_{I,r} \Hcal$, each
diagonal on the $2|J| + 2$ positions of $J$ and $W'$ and acting as the identity
elsewhere, and impose the same short laws for diagonal masks on $R_0$ and every
$P_{I,r}$ (idempotence $Z^2 = Z$, commutation with all diagonal units $d_i$ on
those $2|J| + 2$ positions, and commutation with all position units elsewhere).
Introduce a column of blocks $C_0 = (C_{0;I,r})$ and a row of blocks
$M = (M_{I,r})$ of uniform constants, and impose the short laws
(written via binary intermediate names)
\begin{equation}\label{eq:minor-laws}
  C_0 = P Q R_0, \qquad
  M = R_0 M P, \qquad
  M C_0 = R_0, \qquad
  C_0 M = P, \qquad
  Q M Q = Q.
\end{equation}
Specifically, for $Q M Q = Q$, define one uniform constant
$S_J := \sum_{I',r'} M_{I',r'} Q_{I',r'}$ and impose $Q_{I,r} S_J = Q_{I,r}$
for every $(I,r)$.

Finally, for every \emph{short} interval $I$ ($|I| = 2$) and each of the two
masks $Z$ of every block $Q_{I,r}$, include one \emph{long} law
\begin{equation}\label{eq:short-mask-expansion}
  Z = \sum_{x,y} N_{yx} D_x D'_y,
\end{equation}
where $D_x$ is the product of four diagonal units on the four active positions
of $I$ selecting word $x$, and $D'_y$ is the product of two diagonal units on
$W'$ selecting tag $y$. Note that each word $D_x D'_y$ has length $6$, and no
law \eqref{eq:short-mask-expansion} is imposed for long intervals $I$.
\end{construction}

\subsection{The prescribed paths}

Now we define the additional letters in
Construction~\ref{con:structural}. We use the first step of the line
to obtain the paths from $p$ to $c$ in Setting~\ref{set:paths}.

\begin{construction}\label{con:paths}
Now we specify the extra variable definitions $Y = \Phi$ realizing
Setting~\ref{set:paths} with $c := 1 \in Q_{\mathrm{line}}$. Reserve the
fixed exchanged common coordinate at $c = 1$, the five indices
$x, s_L, s_R, b_L, b_R$, and the sixteen indices of $\Sigma$ among the
$z_1 = m^{26}$ common coordinates at $c = 1$. Every scalar-unit path required
by Setting~\ref{set:paths}(2) is already an arrow of $K$. For any defined
variable letter $Y$ and any incoming family $A_{0,h}$ from $p$ to $0$ on label
$i$, the paths $Y_1 A_{0,h} \colon p \to 1$ have $F'$-images equal to the
$h$-th columns of the operator $Y$ on input label $i$. Moreover, the row
operator whose $h$-th entry in the first row is the old path $Y_1 A_{0,h}$ is
precisely $g_1(Y) B_0$ (using the same incoming family $B_0$ from $p$ to $0$),
an expression depending only on the \emph{tag} of $Y$, not on its defining
formula.

Every family of old arrows of $\mathsf{Q}$ can be arranged as a row operator with
output in the first coordinate (and $0$ in unused columns): use $Y P^\star$ for scalar
letters $d, a^\circ, b_a$; $B_a$ for incoming families; $C_a^{\mathrm{tr}}$ for
outgoing families; and $(G_a P^\star)^{\mathrm{tr}}$ for all $m^2$ old step
arrows at step $a$ (transposing $W_a$ turns the column $G_a P^\star$ into a
row). Left multiplication by a product of position units moves the first row
output to any prescribed coordinate of $\Hcal$.
\begin{itemize}
\item For Setting~\ref{set:paths}(3), introduce one variable letter $Y$ per
family of old arrows, defined as the row of that family moved to coordinate $x$.
Then the paths $Y_1 A_{0,h}$ supply all $q_\alpha$.
\item For Setting~\ref{set:paths}(4), recall that it suffices to supply the
case $\lambda = 1, f = 0$ and the cases $\lambda = 0$ with a single generating
path ($g_{z,a}$, $q_\alpha$, or $E$) at a single $y \in \Sigma$. For each
row family of generating paths (each $d$, $a^\circ$, $B_a$, each $q_\alpha$
family via $g_1(Y_{q}) B_0$, and $E$ built as the sum of the $16$ incoming
entries of $B_1$ at the exchanged coordinate) and each $y \in \Sigma$, introduce
one variable letter $Y$ on input label $p$ defined as the sum of the row of
that family moved to coordinate $y$ and its own row $g_1(Y) B_0$ of old paths
moved to coordinate $b_L$. For the case $\lambda = 1, f = 0$, introduce one
letter $Y$ defined as the sum of $g_1(Y) B_0 P^\star$ moved to $b_L$,
$P^\star Z_p$ moved to $s_L$, and $-E$ (at column $1$) moved to $b_R$. Repeat
symmetrically with $b_R, s_R, b_L$ to obtain the paths $r$.
\end{itemize}
Notice that the number of row families, special coordinates, and extra
definitions is a fixed constant independent of $b$ and $m$.
\end{construction}

\subsection{Choice of parameters}

We need enough tags to name all the letters and enough rows in
Construction~\ref{con:tests} for all the line equations.
Moreover, the coefficients in \eqref{eq:short-mask-expansion} depend
on the matrices for the short intervals. Thus we first specify the
short equations and then the long ones.

\begin{lemma}\label{lem:size-noncircular}
There exist positive integers $b$ and $m$ and a well-defined, noncircular
assignment of tags, output rows, and numerical matrices $\rho_i(\kappa)$ over
$k$ satisfying all constant laws, \eqref{eq:in-out-laws},
\eqref{eq:minor-laws}, and \eqref{eq:short-mask-expansion}, with every
coefficient in every short or long line equation lying in $\{0, 1, -1\}$.
\end{lemma}

\begin{proof}
First fix $b$ and count the named letters and equations as functions of $b$ and
$m$. There are $26$ positions, each contributing $3m - 2$ position-unit names.
On the other hand, all other named letters (projections, $Z_v$, variables, extra $Y$'s,
blocks $Q_{I,r}$, masks, and stack matrices) number $O_b(1)$ independently of
$m$. Thus the total number of named letters is $O(m) + O_b(1) < m^2$ for $m$
large enough.

Since every constant (including every unused tag) occupies a distinct tag,
there are at most $m^2$ constants $\kappa$ in total. Now count the equations in
the short and long lists. In the short list, the equation families whose count
grows as $m^2$ are: binary products and commutations of position units (at the
$26$ fixed positions), slides $y u = u y$ ($m^2$ equations), the laws
$y u = 0$ for unused tags (at most $m^2$ equations), and the commutations
$Z_v \kappa = \kappa Z_v$ of the $17$ label projections with all uniform
constants $\kappa$ (at most $17 m^2$ equations). In the long list, the equation
families whose count grows as $m^2$ are: commutations $Y \kappa = \kappa Y$ of
the $O(1)$ scalar letters with all uniform constants $\kappa$, and the incoming
tests $g_a(\kappa) B_{a-1} = B_a \kappa$ in \eqref{eq:in-out-tests} over all
$O(1)$ incoming families and all constants $\kappa$ (each contributing at most
$O(1) m^2$ equations, with a constant independent of $b$). All other families
in either list contribute at most $O_b(m + 1)$ equations: each of the $O(1)$
projections, row/column letters, and $G_J$'s has $O(m) + O_b(1)$ laws; each of
the $O(b)$ masks and block intermediates has $O(m)$ commutations with single
position units; \eqref{eq:minor-laws} has $O(b^2)$ equations; and each sum
($R_j, L_j, U_j$, transposes, and \eqref{eq:short-mask-expansion}) is a single
equation. Thus the number of equations in either list is bounded by
\[
  n m^2 + n_b (m + 1)
\]
for a constant $n$ independent of $b$ and $m$ and a constant $n_b$ depending
only on $b$. Take $b > n$, and then take $m \ge 2$ sufficiently large so that
$m^2$ exceeds the number of named letters and $b m^2 \ge n m^2 + n_b(m + 1)$.

Assign distinct tags to all named letters (marking all remaining tags unused)
and distinct output pairs $(r,y)$ to all short and long equations on each
interval $I$. Now determine the numerical matrices in four strictly ordered
stages:
\begin{enumerate}
\item \emph{Short tables.} No short equation depends on any numerical matrix
entry (only on operator names). Writing each definition with distinct names on
the left and distinct words in sums ensures all short coefficients lie in
$\{0, 1, -1\}$. This fixes the zero-one arrays $N^+, N^-$ (hence the diagonal
masks $Z$) of every block $Q_{I,r}$ on every short interval $I$.
\item \emph{Long tables.} The only long equations mentioning numerical entries
are \eqref{eq:short-mask-expansion}, which use only the arrays
$N_{yx} \in \{0,1\}$ on short intervals already fixed in stage~(1). Again all words in
\eqref{eq:short-mask-expansion} and in transposes are distinct (using fresh
names for repeated terms if needed), so all long coefficients lie in
$\{0, 1, -1\}$. This fixes the arrays $N^+, N^-$ (hence the masks $Z$) of every
block $Q_{I,r}$ on every long interval $I$.
\item \emph{Stacked minors.} Now every block $Q_{I,r}$ is a completely
determined matrix over $k$ acting as the identity on all active slots outside
$J$. For each stack $Q \colon \Hcal \to \bigoplus_{I,r} \Hcal$, take a maximal
invertible minor on the tensor factor of slots $J$ and $W'$ (allowing the empty
minor if $Q = 0$), let $R_0$ and $P$ be the diagonal projectors onto its
columns and rows tensored with the identity on the active slots outside $J$,
and let $M$ be the inverse of $C_0 = P Q R_0$ extended by zero. Then
$M = R_0 M P$, $M C_0 = R_0$, and $C_0 M = P$ hold by definition. Moreover,
since $\im(Q R_0) = \im(Q)$, every $v \in \Hcal$ satisfies $Q v = Q R_0 w$ for
some $w \in \Hcal$, hence
$Q M Q v = Q (R_0 M P) Q R_0 w = Q (M C_0) w = Q R_0 w = Q v$, proving
$Q M Q = Q$.
\item \emph{Incoming equations \eqref{eq:in-out-laws}.} Now every constant
$\kappa$ has a completely determined action $\rho_i(\kappa)$ on $\Hcal$ at
every label $i$. Insert these matrices into \eqref{eq:in-out-laws}; recall that
the tests \eqref{eq:in-out-tests} refer only to the names $\kappa$, not to
their numerical matrices.
\end{enumerate}
Thus we obtain the desired assignment.
\end{proof}

Let $A'$ be the quotient of $C$ by the structural equations and $A$ the
quotient of $C$ by all structural equations and tests, and let $R_1$ be the
dg algebra of Construction~\ref{con:presentation}. We lift the matrix
substitution to $R_1$ by sending every structural relation symbol to $0$ and
every test symbol to the corresponding array of old relation symbols.

\section{Verification of the construction}\label{sec:verification}

In this section, we prove Theorem~\ref{thm:existence} for the algebra
$A$ and the substitution $F$ of Section~\ref{sec:ordinary-algebra}.
First, we verify the conditions on modules and paths.
To apply Theorem~\ref{thm:diagonal-splitting}(2), we then show how to
recover an assignment at $(X,Y)$ from one at $(FX,FY)$.

\subsection{Full faithfulness and the essential image}

We characterize the essential image of $F'$ by restriction to $K$.
By using the tests of Construction~\ref{con:tests}, we obtain the
corresponding result for $F$.

\begin{lemma}\label{lem:F-properties}
The algebras $C,A',A$ and the substitutions $F',F$ of
Section~\ref{sec:ordinary-algebra} satisfy the hypotheses of
Setting~\ref{set:free-relations} and Setting~\ref{set:window}(1) and (3).
\end{lemma}

\begin{proof}
First we characterize the essential image of $F' \colon \Mod(C) \to \Mod(A')$
in arbitrary dimension. Let $M \in \Mod(A')$ be an arbitrary left $A'$-module
whose restriction to $K$ is a matrix diagram $V \otimes_S X$ for a left
$S$-module $X$. By \eqref{eq:in-out-laws}, every step arrow $y_a$
is zero on $X_{a-1}$ and has image in $\Hcal\otimes X$.
Moreover, on $\Hcal\otimes X_i$ we have
$\kappa_a=\rho_i(\kappa)\otimes\id_{X_i}$ for every constant $\kappa$.
In particular, $u_a$ is the identity on $\Hcal\otimes X$.
Thus by $yu=uy$, the action of $y$ on $\Hcal\otimes X$ is independent of $a$.

Since a scalar letter $Y$ commutes with all position units, it commutes
with $\End_k(\Hcal)$. By $Y=Z_wYZ_v$, we have
$Y=\id_\Hcal\otimes\varphi$ on $\Hcal\otimes X_v$ for some
$\varphi\colon X_v\to X_w$, and $Y$ is zero on the other summands.
Similarly, $G_a$ acts as the identity on the tensor factors outside $W_a$.
By $G_a=Z_aG_aZ_{a-1}P_a$, we obtain one map $X_{a-1}\to X_a$ for each
of the $m^2$ entries of its first column on $W_a$.
By the support laws for $B_a$ and $C_a$, we obtain the maps corresponding
to $A_{a,h}$ and $C_{a,h}$ from the first row and the first column,
respectively. Thus we obtain a $C$-module structure on $X$.
By the split laws for $G_J$ and the definitions $Y=\Phi$, the remaining
operators are uniquely determined by these maps. Thus $M\cong F'(X)$ in
$\Mod(A')$.

By Lemma~\ref{lem:K-bar}, a morphism $F'(X) \to F'(Y)$ in $\Mod(A')$ restricts
to a $K$-morphism, hence is induced by an $S$-linear map $X \to Y$;
intertwining the operators $d, a^\circ, b_a, B_a, C_a, G_a$ is precisely
intertwining the old arrows of $C$. Thus $F'$ is exact and fully faithful.
Similarly, for any extension $0 \to F'(Y) \to E \to F'(X) \to 0$ in
$\Mod(A')$, we have $\Ext^1_K(F_K(X),F_K(Y))=0$ by Lemma~\ref{lem:K-bar}.
Thus the restriction of $E$ to $K$ is isomorphic to $V\otimes_S(X\oplus Y)$.
By full faithfulness and the description of the essential image, we have $E \cong F'(\widetilde{E})$ for an extension $\widetilde{E}$ of
$X$ by $Y$ in $\Mod(C)$. Thus $F'$ induces isomorphisms on $\Ext^1$.

By construction, the tests in $A$ are arrays of all old relations of $A$, with
every old relation appearing in a dedicated coordinate (even for repeated
equations). Thus $F'(X)$ satisfies all tests if and only if $X \in \Mod(A)$,
which characterizes $\im(F)$ inside $\Mod(A)$ in arbitrary dimension by its
restriction to $K$ (giving Setting~\ref{set:window}(3) and
Setting~\ref{set:free-relations}(2)). The relation substitution on $R_1$
commutes with $d$ and is injective on raw assignments because every old
relation symbol occurs in its own coordinate. Moreover, every displayed
relation goes from a vertex to a strictly later vertex in the acyclic order on
$Q_0$, so it lies in the ideal of $C$ generated by the arrows, hence
$e_v A e_v = k$ for every $v \in Q_0$.
\end{proof}

\subsection{Verification of the path conditions}

In Construction~\ref{con:paths}, we used a letter $Y$ to define a
path $Y_1 A_{0,h}$. We check in particular how this path occurs in
its own image under $F$.

\begin{lemma}\label{lem:path-verification}
The algebra $A$ and the substitution $F$ satisfy conditions
{\upshape(1)}--{\upshape(4)} of Setting~\ref{set:paths} with $c=1$.
\end{lemma}

\begin{proof}
(1) The rows of $T_0$ are as in Construction~\ref{con:quiver}.
Since $z_1=m^{26}\ge 24$, we can take $c=1$.
In fact, we have $n=13m^{26}+3$ common coordinates, of which we
reserve seven and take sixteen for $\Sigma$.
Thus $|I'|=13m^{26}-20\ge 1$.

(2) We take the corresponding matrix units of $K$.

(3) Let $\alpha\colon v\to w$ be an old arrow and $h$ its column
in the row of its family. Take the letter $Y$ defined by moving this
row to $x$. Then $q_\alpha:=Y_1 A_{0,h}$, where $A_{0,h}$ has source
$p$ and label $v$, satisfies (3). In fact, the only nonzero entry of
$F(q_\alpha)$ is $\alpha$ from label $v$ to coordinate $x$ on label $w$.

(4) First, we consider $l$. Take the incoming family from $p$ to $0$ on
label $p$ and put $l_h:=Y_1 A_{0,h}$ for a letter $Y$ in the construction
of $l$. Recall that the old arrow $Y_1$ occurs in the column of $G_1$
at the tag of $Y$. Thus the $h$-th entry of the first row of $g_1(Y)B_0$
is $Y_1 A_{0,h}=l_h$. In particular, to define the operator attached to
$Y$, we only use its tag and the old arrows.
Let $f_h$ be the $h$-th entry of the row moved to $y\in\Sigma$.
Then by taking the $h$-th column in the definition of $Y$, we have
\[
  F(l_h)=l_h[b_L]+f_h[y].
\]
Similarly, for the letter defined using $P^\star Z_p$, taking the first
column gives a path $l_0$ satisfying
\[
  F(l_0)=l_0[b_L]+1_p[s_L]-E[b_R].
\]
By taking linear combinations of these paths, we obtain (4) for $l$.
By the same argument with $b_L,b_R$ interchanged and $s_R$ in place
of $s_L$, we obtain (4) for $r$.
\end{proof}

\subsection{Identities among the relations}

We specify the four groups of identities among the relations of $A$ used in
Theorem~\ref{thm:diagonal-splitting}(2). Each identity compares two reductions
of the same polynomial in $C$ by multiples of displayed relations.
\begin{enumerate}[label={\upshape(I\arabic*)}]
\item Associativity on triples of composable arrows of $K$ (including zero
products), and \emph{all} dependencies internal to the line (that is, every
degree-$-1$ cycle built solely from line relations and line arrows).
\item In \eqref{eq:in-out-laws}, comparing the action of a step arrow on an
incoming unit $A_{a-1,h}$ or $(a-1)^\circ$ before or after precomposition with
an outside unit $d \colon p \to o$ (including zero products), and symmetrically
comparing an outgoing extra row $b_a$ on $y_a$ before or after postcomposition
with an outside unit $d \colon q \to t$.
\item Comparing the two reductions of $b_a y_a (a-1)^\circ$ (via $b_a y_a = 0$
versus $y_a (a-1)^\circ = 0$) and of $b_a \kappa_a A_{a-1,h}$ (via
$b_a \kappa_a = 0$ versus applying \eqref{eq:in-out-laws} and then
$b_a A_{a,\rho_i(\kappa)h} = 0$ in $K$).
\item Comparing any line equation applied to an incoming extra column
$(a-1)^\circ$ or postcomposed with an outgoing extra row $b_a$ with setting the
extra coordinate to zero at the first or last step via \eqref{eq:in-out-laws}; and, for
every short law on constants (including their slides), comparing acting on an
incoming common column $A_{a-1,h}$ with applying \eqref{eq:in-out-laws} twice
(note that every short constant law holds separately at every label $i$).
\end{enumerate}
Since $C$ is the path algebra of a finite acyclic quiver and the
list of relations is finite, $R_1^{-1}$ is finite-dimensional.
Thus for (I1) we may take a basis of the space of identities
internal to the line. We obtain a finite list as required in
Theorem~\ref{thm:diagonal-splitting}(2).

We will prove the following proposition in
Subsection~\ref{subsec:recover}.

\begin{proposition}\label{prop:pullback-assignments}
Let $X, Y \in \modu(A)$. Every raw assignment at $(FX, FY)$ respecting
{\upshape(I1)}--{\upshape(I4)} agrees modulo arrow variations with the
substitution of a raw assignment at $(X,Y)$ respecting
{\upshape(I1)}--{\upshape(I4)}.
\end{proposition}

\subsection{Normalization of assignments}

Since the substitution sends the structural symbols to zero, every
assignment obtained by substitution is zero on the structural equations.
First, we show that we may assume this condition by subtracting an arrow
variation.

\begin{lemma}\label{lem:normalization}
Let $X,Y\in\modu(A)$ and let $\psi$ be a raw assignment at $(FX,FY)$
respecting {\upshape(I1)}--{\upshape(I4)}. Then there exists an arrow
variation $\eta$ such that $\psi-\eta$ is zero on all structural
equations and respects {\upshape(I1)}--{\upshape(I4)}.
\end{lemma}

\begin{proof}
By the product rule, every arrow variation respects (I1)--(I4).
We denote the assignment obtained after each subtraction by $\psi$
again.
By (I1) on $K$-triples and Lemma~\ref{lem:K-bar}, we may vary the arrows of $K$
so that $\psi$ vanishes on all binary product relations of $K$.

Next, consider the incoming equations in \eqref{eq:in-out-laws} for a step
arrow $y_a$ (with $y$ arbitrary for $(a-1)^\circ$, and $y = \kappa$ a constant
for $A_{a-1,h}$). By (I2), factoring an incoming unit from $p$ through the
corresponding unit $p \to o$ shows that its assigned value vanishes on all
labels of $(FX)_p$ other than its designated label $i$. Precomposing an
incoming unit from $o$ with all units $p \to o$ shows that its assigned value
vanishes on all unused coordinates of $(FX)_o$ and agrees on its source
coordinate with the value from $p$. Thus, for each $a$ and $y$, the values on
all incoming extra equations assemble into a single linear map
$X_{a-1} \to (FY)_a$, and for each constant $\kappa$, the values on all
incoming common equations assemble into a single linear map
$\Hcal \otimes X \to (FY)_a$. Dually, factoring through $q \to t$ and using
(I2), the values on all outgoing extra equations $b_a y_a = 0$ assemble into a
single linear map $(FX)_{a-1} \to Y_a$. By (I3), these prescriptions agree on
the overlaps from extra to extra and from common to extra. Subtracting the corresponding
variations of each step arrow $y_a$ removes the values of $\psi$ on all equations
\eqref{eq:in-out-laws}.

By (I4), every line equation now has zero extra input and zero extra output
blocks (comparing with setting the extra coordinate to zero at the first or last step), and every short
constant law (including constant slides) has value zero on $\Hcal \otimes X$
(comparing on incoming common columns with applying \eqref{eq:in-out-laws}
twice). For each variable letter $y$, since $u$ acts as $\id_{\Hcal \otimes X}$
on every step, the value of $\psi$ on the slide $y_{a+1} u_a - u_{a+1} y_a$ is
a successive difference across steps; varying $y_2, \dots, y_{12}$ on the common
block $\Hcal \otimes X$ (leaving extra blocks zero) removes all slide values. All
subsequent variations of variable letters will be uniform across all $12$ steps
on $\Hcal \otimes X$ (and zero on extra blocks), so all equations
\eqref{eq:in-out-laws}, all short constant laws, and all slides remain zero.
Moreover, sliding $u$ across any remaining line law shows that its value on
$\Hcal \otimes X$ is independent of its placement interval on the line.

Now we use the following \emph{cost-$12$ rewriting rule} (writing equations
with $u = 1$): if two expansions of the same polynomial in the line letters as
linear combinations of multiples of line laws use only laws whose padded length
($2$ for short, $6$ for long) plus the number of surrounding context letters is
at most $12$, then the two expansions have the same assigned value under
$\psi$. Indeed, padding each term to length $12$ and sliding $u$ to one end
(with zero slide error) gives an internal line dependency in (I1) fitting on
the $12$-step line. In particular, any law of value zero may be used for
rewriting with zero error, and a long law allows up to $6$ surrounding letters.

Now we show in six steps that we may assume that $\psi$ is zero on all structural line laws.
\begin{enumerate}
\item \emph{Position-unit commutations for scalar letters and $G_a$.}
Let $Y$ be a scalar letter (commuting with all $26$ positions) or $G_a$
(commuting with the $24$ positions off $W_a$), and let $M_n(k)$ ($n = m^{26}$
or $m^{24}$) be the full matrix algebra generated by those position units. For
each position unit $e$, let $\delta(e)$ be the value of $\psi$ on $e Y - Y e$.
Commuting $Y$ through each short defining product ($e_1 e_2 = e_3$), diagonal
sum ($\sum d_i = 1$), and commutation ($e_1 e_2 = e_2 e_1$) uses long
commutations with $1$ surrounding letter (cost $7 \le 12$) and short constant
laws of value $0$ (cost $3 \le 12$), proving the derivation rule
$\delta(e_1 e_2) = e_1 \delta(e_2) + \delta(e_1) e_2$ and $\sum \delta(d_i) = 0$.
Since these short laws present $M_n(k)$, $\delta$ extends to a $k$-linear
derivation of $M_n(k)$ into the bimodule $\Hom_k(\Hcal \otimes X, \Hcal \otimes Y)$.
With standard matrix units $e_{ij}$ of $M_n(k)$, putting
$N := \sum_{i=1}^n e_{i1} \delta(e_{1i})$ gives $\delta(x) = x N - N x$ for
all $x \in M_n(k)$ (as $e_{ab} N - N e_{ab} = e_{a1}\delta(e_{1b}) -
\sum_i e_{i1}(\delta_{ia}\delta(e_{1b}) - e_{1i}\delta(e_{ab})) = \delta(e_{ab})$).
Subtracting the uniform variation $N$ from $Y$ removes the values of $\psi$ on all position-unit
commutations of $Y$. Commuting $Y$ through the binary short definitions of
projection products off its active slots (cost $7 \le 12$) then shows that all
those commutations also have value zero.

\item \emph{Support laws $Y = P_1 Y P_2$.}
This applies to scalar letters ($P_1 = Z_w, P_2 = Z_v$), rows $B_a$
($P_1 = P^\star Z_a, P_2 = Z_v$), columns $C_a$ ($P_1 = Z_w, P_2 = Z_a P^\star$),
and $G_a$ ($P_1 = Z_a, P_2 = Z_{a-1} P_a$). Here $P_1$ and $P_2$ are products
of commuting idempotent projections using at most three letters in total, so
multiplying $Y - P_1 Y P_2$ on the left by $P_1$ and on the right by $P_2$ has
cost at most $6 + 3 = 9 \le 12$ and yields $P_1 V P_2 = 0$, where $V$ is the
value on $Y - P_1 Y P_2$. Subtracting the uniform variation $V$ from $Y$
changes the value on $Y - P_1 Y P_2$ to $V - (V - P_1 V P_2) = 0$. Moreover, if
$Y$ commutes with a position unit $e$ (which also commutes with the factors of
$P_1$ and $P_2$ by short laws of value $0$), commuting $e$ through
$Y - P_1 Y P_2$ applies the long commutation $e Y = Y e$ inside $P_1 Y P_2$
with at most three surrounding letters (cost at most $6 + 3 = 9 \le 12$) and
gives $e V = V e$, so this variation preserves all commutations from~(1).

\item \emph{Interval splits for $G_J$.}
Proceed in order of increasing $|J| \ge 2$. Any two splits of $G_J$ have equal
values by factoring at both cuts into three consecutive parts and using shorter
splits (cost $7 \le 12$). Subtracting this common value as a uniform variation
of $G_J$ removes the values on all split laws for $G_J$. The endpoint laws,
$G_J P_a = G_J$ for $a\in J$, and the commutations of $G_J$ with
position units and projection products supported outside $J$ now
have value zero. In fact, by $G_J=G_{J_2}G_{J_1}$, we can apply the
corresponding laws to the two shorter intervals (cost at most
$9\le 12$). For intervals of length one we use (1) and (2).
We consider the commutations with the constants defining $Q_{I,r}$
for $I$ disjoint from $J$ in (4).

\item \emph{Commutations with diagonal masks, $Q_{I,r}$, and $M$.}
Let $Y$ be a scalar letter or a $G_J$ disjoint from the active positions of a
diagonal mask $Z$, and let $V$ be the value on $Y Z - Z Y$. Commuting $Y$
through the short diagonal commutations $d_i Z = Z d_i$ and through $Z^2 = Z$
(cost $7 \le 12$) gives $d_i V = V d_i$ for all diagonal units $d_i$ on the
positions of the mask, and $V = Z V + V Z$. On each simultaneous eigenspace of those
diagonal units, $Z$ acts on both $FX$ and $FY$ by the same scalar $0$ or $1$;
in either case $V = 0$ (as $V = V + V$ implies $V = 0$ in every characteristic).
By the binary short definitions of $R_j, L_j, U_j, L, R, U, U L Z R, Q_{I,r}, C_0$,
commutation with all these constants also has value zero. For a scalar letter
$Y$ commuting with the blocks $M_{I,r}$ in \eqref{eq:minor-laws}, the values
$V_{I,r}$ on $Y M_{I,r} - M_{I,r} Y$ satisfy $V_{I,r} = R_0 V_{I,r} P_{I,r}$
(via the binary definitions of $M_{I,r} = R_0 M_{I,r} P_{I,r}$, cost $8 \le 12$)
and $\sum_{I,r} V_{I,r} C_{0;I,r} = 0$ (commuting $Y$ through $M C_0 = R_0$,
cost $7 \le 12$). Multiplying on the right by the actual operator $M_{I',r'}$
and using $C_{0;I,r} M_{I',r'} = \delta_{(I,r),(I',r')} P_{I',r'}$ yields
$V_{I',r'} = V_{I',r'} P_{I',r'} = 0$. Commutations of $Y$ with unused zero
constants $\kappa$ have value zero by $\kappa u = 0$ and the slide $Y u = u Y$.

\item \emph{Diagonal expansion \eqref{eq:short-mask-expansion} on short intervals.}
Put $T := \sum_{x,y} N_{yx} D_x D'_y$, where each $D_x D'_y$ has length $6$,
and let $V$ be the value on $Z - T$. Commuting each diagonal unit $d_i$ through
$Z - T$ (cost $7 \le 12$) gives $d_i V = V d_i$. Next, compare the two sides of
\[
  Z^2 - T^2 = Z(Z - T) + (Z - T) T.
\]
On the right, $Z(Z - T)$ has cost $7 \le 12$ and $(Z - T)T$ has cost
$6 + 6 = 12$, giving value $Z V + V T = Z V + V Z$ (since $T = Z$ on $FX$ and
$FY$). On the left, $Z^2 = Z$ is short of value $0$, and in $T^2 - T$ every
product $(D_x D'_y)(D_{x'} D'_{y'})$ has length $12$ and reduces to
$\delta_{(x,y),(x',y')} D_x D'_y$ using only short commutations and short
products of diagonal units at length $12$, with zero error (and
$N_{yx}^2 = N_{yx}$ since $N_{yx} \in \{0,1\}$). Thus the left side
has value $V$, giving $V = Z V + V Z$, and thus $V = 0$ blockwise as in~(4).

\item \emph{Extra definitions $Y = \Phi$.}
We remove these values in order of definition by subtracting the value on $Y - \Phi$
as a uniform variation of the left-hand letter $Y$. Recall that $g_1(Y) B_0$
uses only the tag of $Y$ (not the operator $Y$ itself), so varying $Y$ does not
alter any earlier definition.
\end{enumerate}
Every structural equation now has assigned value zero.
\end{proof}

\subsection{Recovering assignments before substitution}\label{subsec:recover}

After applying Lemma~\ref{lem:normalization}, we only have to consider
the values of the assignment on the tests. We first show that these
values have the form of the matrices in Construction~\ref{con:tests}.
Then we use $Q M Q=Q$ to check the identities internal to the line.

\begin{proof}[Proof of Proposition~\ref{prop:pullback-assignments}]
Take a raw assignment $\psi$ at $(FX,FY)$
respecting (I1)--(I4). We may assume that $\psi$ is zero
on all structural equations by Lemma~\ref{lem:normalization}. As in the proof of
Lemma~\ref{lem:normalization}, we use the padded length of a law
plus the number of surrounding letters as its cost.
Since every structural law has value zero, any projection or intertwining
identity valid on a polynomial via structural laws of cost at most $12$ holds
automatically on its assigned value under $\psi$.

For the $K$-product tests, the support and commutation laws of the scalar,
row, and column letters give the corresponding arrays of old $K$-relations.
For example, take an incoming family from $v$ and an outgoing family to $w$
at $a$ with the same label. Let $d'\colon v\to w$ be the unit between
the indicated outside coordinates. Since $B_a$ is supported on the first
row and $C_a$ on the first column, the $(h',h)$-entry of the substitution
of $C_a B_a-d'$ on the common block is
\[
  C_{a,h'}A_{a,h}-\delta_{h'h}d'.
\]
By the support laws, we have
\[
  \psi(C_a B_a-d')=Z_w\psi(C_a B_a-d')Z_v.
\]
Thus the value of $\psi$ on this test has one entry $X_v\to Y_w$
for each pair $(h',h)$ of basis indices of $\Hcal$.
For distinct labels we have the same array with the $d'$-term omitted.

For the first two tests in \eqref{eq:in-out-tests}, the values have
first input tag on $W_a$ and commute with all position units outside $W_a$.
For an incoming family of label $i$, we denote by $\bar\kappa$ the
letter $\kappa$ if $\kappa$ is uniform, and the scalar $\delta_{si}$
if $\kappa=Z_s$. The third test is $g_a(\kappa)B_{a-1}-B_a\bar\kappa=0$.
Its value is supported on the first row. In fact, $T_{a,\kappa}$
selects the first output tag on $W_a$, and the first diagonal units
at all other positions commute with $T_{a,\kappa}$ and $G_a$ and
act as the identity on the left of $B_{a-1}$. Thus the $h$-th entry
of this row corresponds to the old relation
\[
  e_a(\kappa,h):=\kappa_a A_{a-1,h}-A_{a,\rho_i(\kappa)h}.
\]
In each case we apply one position unit or label projection to words
of length at most $4$, with cost at most $10\le 12$.

For each block test $Q_{I,r} G_I = 0$, let $\Lambda_{I,r}$ be its assigned
value. By the support and commutation laws of $Q_{I,r}$ and $G_I$,
$\Lambda_{I,r}$ has first active input tags on $I$, first auxiliary vector
support on both sides of $W'$, commutes with all active position units outside
$I$, and has the prescribed old endpoints. For any stack interval $J$ and any
$I \subseteq J$ ($|I| \in \{2,6\}$), write $J = J_- \sqcup I \sqcup J_+$ with
$J_-$ before $I$ and $J_+$ after $I$. Splitting $G_J = G_{J_+} G_I G_{J_-}$ and
commuting $Q_{I,r}$ past $G_{J_+}$ shows that the value on $Q_{I,r} G_J$ is
\begin{equation}\label{eq:stack-value}
  V_{I,r} := G_{J_+} \Lambda_{I,r} G_{J_-}
\end{equation}
(omitting empty parts). Forming the column $V := (V_{I,r})_{I \subseteq J,\, r}$
and applying \eqref{eq:minor-laws} ($Q_{I,r} S_J = Q_{I,r}$ with
$S_J = \sum M_{I',r'} Q_{I',r'}$) to $G_J$ gives
\[
  V_{I,r} = \sum_{I',r'} Q_{I,r} M_{I',r'} V_{I',r'}
\]
(each step uses at most $4$ surrounding letters next to a long law, cost at
most $10 \le 12$). That is, $V = Q M V$, so every row dependency of $Q$ annihilates
$V$. In particular, for $J=I$, every unused output row of
$\Lambda_{I,r}$ is zero. For an old line equation on $I$, take its
pair $(r,y)$ and restrict $\Lambda_{I,r}$ to the first input tags on
$I$ and $W'$. Consider the component at output tag $y$ on the first slot of $I$ and tag $0$
on the remaining slots of $I$ and on $W'$. Since $\Lambda_{I,r}$
commutes with all position units outside $I$ on the active slots, this
component is the identity on these slots tensored with a map from
$X_{a-1}$ to $Y_{a+|I|-1}$, where $a$ is the first step of $I$.
We take this map as the assigned value. Similarly, we take the entries
of the arrays for the $K$-products and \eqref{eq:in-out-tests} described
above. Thus we obtain a raw assignment $\psi_0$ at $(X,Y)$ whose
substitution is $\psi$.

Now we show that $\psi_0$ respects (I1)--(I4).
\begin{itemize}
\item \emph{Internal line dependencies in (I1).}
Let $J$ be a step interval. Consider an identity in the free path
algebra on the line of the form
\[
  \sum_j c_j v_j f_{r_j} u_j=0,\qquad c_j\in k,
\]
where $f_{r_j}$ is a line equation on $I_j\subseteq J$, and $u_j$
and $v_j$ are words on the parts of $J$ before and after $I_j$,
respectively. It suffices to consider such identities since we can
separate the terms according to their endpoints.

Fix a basis vector on the active slots outside $J$ and take the
first basis vector on $W'$. In the column matrix $Q$ of
Construction~\ref{con:blocks}, we take all input columns on the
active slots of $J$. These columns are indexed by the words on $J$.
For each $j$, take the output row assigned to $f_{r_j}$ on $I_j$
and the output tags of $u_j$ and $v_j$ on the remaining slots of $J$.
Since the corresponding block acts as the identity on the active
slots outside $I_j$, this row is the coefficient vector of
$v_j f_{r_j} u_j$. All its entries outside the specified columns
are zero by $\Pi Q_{I,r}=Q_{I,r}=Q_{I,r}\Pi$ and the identity
action outside $J$.

Let $\lambda$ be the row vector taking the linear combination of
these rows with coefficients $c_j$. Since the paths on $J$ are
linearly independent in the free path algebra, we have
\[
  \lambda Q=0,\qquad \lambda V=\lambda Q M V=0.
\]
Here $\lambda$ acts on the target of $V$ by $\lambda\otimes\id_Y$.
Now we evaluate $\lambda V$ on the first input tags on $J$,
with the same basis vectors outside $J$ and on $W'$.
In fact, each $\Lambda_{I,r}$ has first auxiliary vector support
on both sides of $W'$, and the factors $G_{J_-}$ and $G_{J_+}$
act as the identity on $W'$.
By \eqref{eq:stack-value}, the factors $G_{J_-}$ and $G_{J_+}$
in the term for $I_j$ act on the indicated components by $X(u_j)$
and $Y(v_j)$, respectively. The middle factor acts by
$\psi_0(f_{r_j})$ by the definition of $\psi_0$.
Thus we obtain
\[
  \sum_j c_j Y(v_j)\psi_0(f_{r_j})X(u_j)=0.
\]
\item \emph{$K$-triples in (I1).}
We compare the two reductions of each product of three scalar, row,
or column letters. For example, in the test $C_a B_a-d'$ above,
take $v=o$ and $w=q$. Take a unit $d\colon p\to o$ ending at the
source coordinate of $B_a$. Denote by $B'_a$ and $d''$ the letters
corresponding to the products $B_a d$ and $d'd$, respectively.
Then we have
\[
  (C_a B_a-d')d+(d'd-d'')
  =C_a(B_a d-B'_a)+(C_a B'_a-d'').
\]
Denote the entries of the first row of $B'_a$ by $A'_{a,h}$.
By comparing the $(h',h)$-entries of the assigned values, we obtain
\begin{align*}
 &\psi_0(C_{a,h'}A_{a,h}-\delta_{h'h}d')X(d)
       +\delta_{h'h}\psi_0(d'd-d'')\\
 &\qquad=Y(C_{a,h'})\psi_0(A_{a,h}d-A'_{a,h})
       +\psi_0(C_{a,h'}A'_{a,h}-\delta_{h'h}d'').
\end{align*}
This is the identity for the triple $C_{a,h'},A_{a,h},d$.
Similarly, we obtain the other triples by taking the corresponding
entries, replacing the product of two units by zero whenever their
intermediate coordinates differ. Each word has at most three letters,
thus the cost is at most $9$.

\item \emph{Identities (I2) and (I3).}
For (I2), take any unit $d\colon p\to o$ and an incoming family
from $o$ of label $i$. We compare the two reductions of
$g_a(\kappa)B_{a-1}d$. By applying the incoming test and commuting
$\bar\kappa$ with $d$, we obtain $B_a d\bar\kappa$. On the other hand,
we may first reduce $B_{a-1}d$. If the coordinates at $o$ differ,
both $B_{a-1}d$ and $B_a d$ reduce to zero. Otherwise we apply the
incoming test to the resulting row of label $i$.
Since $g_a(\kappa)$ acts on
the first row by the old arrow $\kappa_a$, and $\bar\kappa$ acts on
the column index by $\rho_i(\kappa)$, the $h$-th entries give (I2)
for $e_a(\kappa,h)$ and $d$. For the extra coordinates we compare
the two reductions of $G_a(a-1)^\circ d$ and $d b_a G_a$ at each
output tag of $W_a$, where in the latter product $d\colon q\to t$.

For (I3), consider $b_a g_a(\kappa)B_{a-1}$. By commuting $b_a$
with $T_{a,\kappa}$, we can first apply $b_a G_a=0$ and take its
component at tag $\kappa$. On the other hand, we can first apply
the incoming test and then $b_a B_a=0$. Thus at column $h$ we have
\[
  \psi_0(b_a\kappa_a)X(A_{a-1,h})
  =Y(b_a)\psi_0(e_a(\kappa,h))
    +\psi_0(b_a A_{a,\rho_i(\kappa)h}).
\]
Here we extend the assigned values linearly in $h$. Similarly,
the two reductions of $b_a G_a(a-1)^\circ$ give (I3) at each tag.
In (I2) and (I3) we use at most five letters before applying a long
law, thus the cost is at most $11\le 12$.
\item \emph{Extra-coordinate comparisons in (I4).} Multiplying $Q_{I,r} G_I$ on
the right by $(a-1)^\circ$ (or on the left by $b_{a+|I|-1}$), splitting off the
first (or last) $G$ factor, and applying \eqref{eq:in-out-tests} (at most $5$
letters) yields the extra-coordinate identities of (I4).
\item \emph{Short constant laws on incoming common columns in (I4).} Let $I$ be
a short interval starting at step $a$, write $S_y := T_{a,y}$ (the two $f$'s on
$W_a$ selecting output tag $y$), write $T_x$ for the product of the four $f$'s
on $W_a, W_{a+1}$ selecting input word $x$, and put $B := B_{a-1}$.
First, we rewrite $S_y Q_{I,r} G_I B$ by using only structural laws.
For either sign $N$ of $Q_{I,r}$, we have to consider $S_y U L Z R G_I B$.
We expand $U = U_1 U_2$, move the two factors of $S_y$ to
their pairs using $f_i U_j = d_1 f'_i$, absorb the two $d_1$'s into $L$ via
$d_1 L = L$, and commute $S'_y = f'_{r} f'_{s}$ past $L$
to obtain $L S'_y Z R G_I B$ (length $7$). Now substitute
\eqref{eq:short-mask-expansion} for $Z$: the $6$ surrounding letters
$L, S'_y, R, G_I, B$ give exact cost $6 + 6 = 12$. Move $S'_y$ past $D_x$ at
length $12$ and multiply $S'_y D'_{y'}$ using short unit products; only
$y' = y$ survives, leaving $\sum_x N_{yx} L D_x S'_y R G_I B$ (length $10$).
Peel one factor $L_j$ off $L$ at a time (raising length to $11$), move its
diagonal factor from $D_x$ next to it, and apply $L_j d_i = f_i$ (dropping
length back to $10$), yielding $\sum_x N_{yx} T_x S'_y R G_I B$ (length $9$).
Expand $R = R_1 R_2$ (length $10$) and apply $f'_i R_j = d'_1$ to obtain
$d'_1 d''_1 = \Pi$, giving with zero error
\[
  S_y Q_{I,r} G_I B = \sum_x (Q_{I,r})_{yx} T_x \Pi G_I B
\]
(length $7$). Commute $\Pi$ past $G_I$ (cost $11 \le 12$), expand the support
$B = P^\star Z_{a-1} B Z_v$ (cost $6 + 6 = 12$), absorb $\Pi P^\star = P^\star$,
and contract the support again (cost $11 \le 12$) to obtain
$\sum_x (Q_{I,r})_{yx} T_x G_I B$. Split $G_I = G_{a+1} G_a$ (cost $11 \le 12$),
commute the first two factors of $T_x$ past $G_{a+1}$ (cost $11 \le 12$) to get
$\sum_x (Q_{I,r})_{yx} g_{a+1}(x_2) g_a(x_1) B_{a-1}$.

Suppose that $(r,y)$ corresponds to a short constant law on $I$.
Let $i$ be the label of the incoming family. Put
$c_{\lambda\kappa}:=(Q_{I,r})_{y,(\kappa,\lambda)}$, where $\kappa$
and $\lambda$ are constants in chronological order. Then the old law is
\[
 f:=\sum_{\lambda,\kappa}c_{\lambda\kappa}\lambda_{a+1}\kappa_a=0.
\]
For $j=a,a+1$, put
\[
 E_j(\kappa):=g_j(\kappa)B_{j-1}-B_j\bar\kappa.
\]
Then we have
\begin{align*}
 g_{a+1}(\lambda)g_a(\kappa)B_{a-1}
 &= g_{a+1}(\lambda)E_a(\kappa)
    + E_{a+1}(\lambda)\bar\kappa
    + B_{a+1}\bar\lambda\bar\kappa.
\end{align*}
Here we use the third test of \eqref{eq:in-out-tests} twice with cost
at most $9$. Since $\sum_{\lambda,\kappa}c_{\lambda\kappa}
\bar\lambda\bar\kappa=0$ is either a scalar identity or a short
constant law, its assigned value is zero.

By the definition of $\psi_0$, the entry in column $h$ of the first
row of the value on $E_j(\kappa)$ is $\psi_0(e_j(\kappa,h))$.
By comparing the two expressions for $S_y Q_{I,r} G_I B$ at column $h$,
we obtain
\[
  \psi_0(f) X(A_{a-1,h}) =
  \sum_{\lambda,\kappa} c_{\lambda\kappa}
  \bigl(Y(\lambda_{a+1})\psi_0(e_a(\kappa,h))
  +\psi_0(e_{a+1}(\lambda,\rho_i(\kappa)h))\bigr).
\]
In fact, on the left we apply the block test to the incoming column.
On the right, $g_{a+1}(\lambda)$ acts on the first row by
$Y(\lambda_{a+1})$, and $\bar\kappa$ acts on the column index by
$\rho_i(\kappa)$. This is precisely (I4) for $f$ and $A_{a-1,h}$.
\end{itemize}
Therefore $\psi_0$ respects (I1)--(I4), which completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:intro-main} and Corollary~\ref{cor:intro-findim}}\label{subsec:main}

First, we apply Theorems~\ref{thm:diagonal-splitting}
and~\ref{thm:extra-degrees} to the algebra of
Section~\ref{sec:ordinary-algebra}.

\begin{proof}[Proof of Theorem~\ref{thm:existence}]
Let $k$ be an arbitrary field. By Lemma~\ref{lem:size-noncircular}, the
seventeen-vertex directed $k$-algebra $A$ and its matrix self-embedding $F$
exist over $k$. By Lemma~\ref{lem:F-properties}, we are in
Setting~\ref{set:free-relations}. By Proposition~\ref{prop:pullback-assignments}
applied to $X={}_A A$ and $Y=D(A_A)$, we can apply
Theorem~\ref{thm:diagonal-splitting}(2) to the identities (I1)--(I4).
Thus we obtain a splitting $V'=U\oplus V$ and a subbimodule
$J\subseteq V$ with $\mathcal{I}(J)=U\oplus J$.
By Lemma~\ref{lem:path-verification}, all the hypotheses of
Setting~\ref{set:paths} hold. Applying Theorem~\ref{thm:extra-degrees}, we obtain a smooth connective
dg $k$-algebra $L$ with $H^0(L) = A$ (so $e_v H^0(L) e_v = k$ for every
$v \in Q_0$), free on finitely many generators in
degrees $0, -1, -2$ over the acyclic quiver $\mathsf{Q}$, together with a fully
faithful dg matrix substitution $f \colon \D(L) \to \D(L)$ acting by $F$ on
cohomology. Thus by Lemma~\ref{lem:F-properties}, $(L,f)$ satisfies all
the conditions of Setting~\ref{set:window}. Since all entries of $T_0$
are positive, $F(N)$ is supported at every vertex for $N\ne 0$.
Thus no simple $A$-module belongs to the essential image of $f$.
\end{proof}

Now we are ready to prove Theorem~\ref{thm:intro-main}.

\begin{theorem}[= Theorem~\ref{thm:intro-main}]\label{thm:main}
Let $k$ be an arbitrary field. Then there exists a finite-dimensional
$k$-algebra $R$ such that
\[
  \injdim({}_R R) < \infty
  \qquad\text{and}\qquad
  \injdim(R_R) = \infty.
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:existence}, we can take $(L,f)$ satisfying
Setting~\ref{set:window}. By Theorem~\ref{thm:window},
we obtain a smooth proper dg $k$-algebra $B$ and an enhanced adjunction
$G \dashv F_0$ on $\per(B)$ satisfying Setting~\ref{set:criterion}. Finally,
by Theorem~\ref{thm:criterion}, we obtain a finite-dimensional $k$-algebra $R$ with
$\injdim({}_R R) < \infty$ and $\injdim(R_R) = \infty$.
\end{proof}

Finally, we consider the little finitistic dimensions of this algebra.

\begin{corollary}[= Corollary~\ref{cor:intro-findim}]\label{cor:findim}
Let $k$ be an arbitrary field, and let $R$ be the finite-dimensional
$k$-algebra of Theorem~\ref{thm:main}. Then
\[
  \findim({}_R R) \le \injdim({}_R R) < \infty
  \qquad\text{and}\qquad
  \findim(R_R) = \infty.
\]
\end{corollary}

\begin{proof}
The inequality $\findim({}_R R) \le \injdim({}_R R)$ is well-known (see
\cite[Appendix, p.~84]{Zaks69}, and compare \cite[Lemmas~2.1--2.2]{Tan26}). Let $M\in\modu(R)$
be any nonzero finitely generated left $R$-module of finite projective
dimension $n := \pd({}_R M) < \infty$. For $n = 0$, the bound
$n \le \injdim({}_R R)$ is immediate. Assume that $n > 0$, and take a minimal
projective resolution
\[
  0 \longrightarrow P_n \xrightarrow{\ d_n\ } P_{n-1} \longrightarrow \cdots
  \longrightarrow P_0 \longrightarrow M \longrightarrow 0.
\]
Because the resolution is minimal, $\im(d_n)$ lies in
$(\operatorname{rad} R) P_{n-1}$, so applying $\Hom_R(-, {}_R R)$ sends
$\Hom_R(P_{n-1}, R)$ into $\operatorname{rad}\Hom_R(P_n, R)$. Since
$P_n \neq 0$, Nakayama's lemma gives
\[
  \Ext^n_R(M, {}_R R) = \Hom_R(P_n, R)/\im(d_n^*) \neq 0,
\]
hence $n \le \injdim({}_R R)$. Taking the supremum over $M$ yields
$\findim({}_R R) \le \injdim({}_R R) < \infty$.

Since $\injdim({}_R R)<\infty$ and $\injdim(R_R)=\infty$, we have
$\findim(R_R)=\infty$ by Auslander and Reiten \cite[Proposition~6.10]{AR91}.
\end{proof}

\section{The role of AI in finding the counterexample}\label{sec:history}

I want to be as candid as I can about how this work was done. I chose
the problem. AI systems found the counterexample, developed the proof
and wrote this paper. At the time of writing, I understand almost none
of the proof of Theorem~\ref{thm:intro-main}. I have not checked it myself.

Even this section was written by AI. I asked GPT-6.3 Astra to
reconstruct the chronology from the research notes, the Git history
and the available conversation logs, and to write this account on my
behalf. Throughout this section, ``I'' refers to the human author.

For nearly five months I kept coming back to the same question.
Sometimes I asked an AI to prove the Gorenstein symmetry conjecture.
Sometimes I asked it to find a counterexample. I was happy to let it
pick the field. Often my only contribution after that was to ask it
to keep going.

I kept notes on many problems in one repository. I asked the models
to write down what they had tried and where they got stuck. Each new
model could read those notes. Some of the most useful ideas came from
work on other conjectures.

All dates below are in 2026 and all times are Japan Standard Time.

\subsection{Two requests a day apart}

On July~23, I discussed with GPT-5.6 Sol which conjectures we could
test on a computer. I pointed out that if one regular module has
injective dimension $n<\infty$, we can stop the computation on the
other side as soon as we know that its injective dimension exceeds $n$.
It must then be infinite by Zaks \cite[Appendix, Lemma~A]{Zaks69}.

That morning I asked Claude Fable~5 to find a counterexample. It
searched among small algebras over the fields with two and three
elements. The next morning I asked the same model to prove the
conjecture. On July~29 I asked it to try again, and on July~31 I put
the same question to Claude Opus~5. Both models studied syzygies of
the injective cogenerator and the connection with weak Gorensteinness.

The computer searches continued too. In August, GPT-5.6 Sol investigated
777 presentations of graded algebras of Loewy length four on two
quivers over $\mathbb F_2$. It left 513 cases undecided. In September,
GPT-6 Astra settled all the remaining cases. All 777 satisfied
Gorenstein symmetry.

On September~5, I asked GPT-6 Astra to tackle the conjecture again.
A few days later it was working on several classical homological
conjectures in parallel. One session studied what happens
when we localize the derived category by sending the injective
cogenerator to zero. On September~25, GPT-6 Astra found a
counterexample to the weak Gorenstein symmetry conjecture. That algebra
satisfied ordinary Gorenstein symmetry since both regular modules had
infinite injective dimension.

\subsection{A category with a Serre functor on only one side}

In October I asked GPT-6 Astra whether we could borrow the idea behind
OpenAI's counterexample to the Auslander--Reiten conjecture
\cite{OAI26arc}. On October~20, the model studied a simple example,
the bounded homotopy category of the additive category given by the
quiver $P_0\to P_1\to P_2\to\cdots$ with all paths of length two zero.
The right Serre functor sent $P_i$ to $P_{i+1}$. There was no left
Serre functor, but there was no generator either.

On November~18, I asked GPT-6.2 Astra to settle the conjecture. After
some more searches through small algebras, I suggested starting with
the homological properties we wanted and building an algebra around them.

On December~4, GPT-6.2 Astra extended a construction of Tang
\cite[Theorem~6.1]{Tan26} to proper connective dg algebras of arbitrary
finite amplitude. This meant that we could start with a category
having a Serre functor on only one side and a silting object. We could
get a tilting object later, by changing the category.

On December~8, GPT-6.2 Astra used a localization from our work on the
Auslander--Reiten conjecture to build a proper dg algebra. Its perfect
derived category had a Serre functor on only one side. Could we find
a silting object in this category? The same day, the model found that
the Hochschild homology of the dg algebra in degree $-1$ was
infinite-dimensional. This ruled out every silting object.

\subsection{December 12, from the question to the first proof}

At 6:55 a.m., I asked GPT-6.3 Astra to settle the Gorenstein symmetry
conjecture. As before, I let it pick the field. Later that morning I
suggested looking at our work on the Auslander--Reiten conjecture.
I left the choice of method to the model.

GPT-6.3 Astra went back to the notes Claude Opus~5 had written in July
and August and to the work on localization from September. It found
an argument for the case I had singled out on September~12, where one
injective dimension is two. For this it used a result on tilting
modules that GPT-6.2 Astra had obtained on December~4 in a separate
study of self-orthogonal modules.

By 11:25 a.m., GPT-6.3 Astra had found a way to embed the module
category of a three-vertex algebra into itself as a proper
extension-closed subcategory. The embedding preserved first extensions
but failed to preserve second extensions. By 2:20 p.m., it had a new
example in which every iterate preserved second extensions between
simple modules. There was still a problem. The matrix of composition
multiplicities of the images of the simples had rank one. For the
lifting argument the model was trying to use, the determinant had
to be $1$ or $-1$.

This time the model went back to an example of a rigid semibrick from
a September investigation of bricks. It then found orthogonal exceptional
modules with a positive unimodular dimension matrix.

By 4:35 p.m., the model had constructed the dg algebra $L$ and the
fully faithful endofunctor of $\D(L)$ whose image misses every simple
$H^0(L)$-module. It then built the three layers
of Section~\ref{sec:window}, used earlier work on the Auslander--Reiten
conjecture to lift the adjunction, and put the proof together.
At 4:48 p.m., just under ten hours after my request, it wrote down the
first proof. I had asked for one field. The construction worked over
every field.

\subsection{From a billion steps to twelve}

I wanted to try to formalize the proof in Lean. At 5:29 p.m.,
I asked GPT-6.3 Astra to simplify the mathematics as much as it could
before we started. It spent almost two more hours on this.

For example, the first proof used $K_1$ to lift the bimodule in
Theorem~\ref{thm:window}. Even before I asked for simplifications,
the model had found a way to do this using only $K_0$. It then found
a direct construction, correcting the bimodule one projective module
at a time.

In a version over $\mathbb F_2$ written at 4:56 p.m., the model had
allowed a billion steps on the line in Section~\ref{sec:ordinary-algebra}
to be sure there was room for all the calculations with the relations. By 6:52 p.m., sixteen steps sufficed over any
field. At 7:17 p.m., the model found that all the intervals could
share the same auxiliary tensor factor $W'$. This brought the length
down to twelve. The thirteen vertices on the line and the four
outside it account for the seventeen vertices of the auxiliary
algebra $A$.

\subsection{Who wrote and checked the paper?}

Gemini~4 Neon wrote the first draft. Separate sessions of GPT-6.3
Astra checked the references and read the proof for errors. Gemini~4
Neon made corrections after each of the first two mathematical
reviews. On the third reading GPT-6.3 Astra reported no further
errors. I then asked GPT-6.3 Astra to revise the exposition and
fill in more details of the arguments. The models used my
paper-writing skills
(\url{https://github.com/haruhisa-enomoto/math-paper-skills}).

I make no claim to priority for the counterexample to the Gorenstein
symmetry conjecture or for any of the mathematical ideas in this paper.
I suspect that there is much more mathematics behind the arguments
found by AI than is apparent from the present proof. I would be very
happy to see other mathematicians write their own papers on the
Gorenstein symmetry conjecture, even if their main result is the same
as that of this paper. I hope to do so myself one day.

For now, I would like to understand the proof and the general theory
that may lie behind it. As my understanding improves, I may revise
this paper from time to time. We are also trying to formalize the proof of
Theorem~\ref{thm:intro-main} in Lean~4.

\end{document}